\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype,enumitem,booktabs}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\awn}{\mathrm{awn}}
\newcommand{\R}{\mathcal R}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\Gm}{\mathbf G_m}

\title{The étale topos reconstructs varieties over the fixed fields of almost every tuple of at least two Galois automorphisms and over maximal abelian extensions of $p$-adic fields, after Carlson, Haine, Wolf and Stix}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A field $k$ of characteristic zero satisfies pinned \'etale reconstruction if, for finite-type $k$-schemes $X,Y$ with $X$ seminormal, the $k$-morphisms $X\to Y$ correspond to the morphisms of \'etale topoi over $k$ that preserve closed points. Carlson, Haine and Wolf proved this over infinite finitely generated fields, and Carlson and Stix over sub-$p$-adic fields. Let $F_0$ be finitely generated over $\Q$ and $e\ge2$. For almost every $e$-tuple in the absolute Galois group of $F_0$, every finite extension $E$ of its fixed field is Kummer-faithful and satisfies reconstruction, and for nontorsion $a\in E^\times$ a relation $\kappa(b)=\alpha\kappa(a)$ of Kummer classes with $\alpha\in\widehat\Z$ forces $\alpha\in\Z$ and $b=a^\alpha$; with Jarden and Petersen's theorem this proves Asayama's Kummer-faithfulness conjecture for $e\ge2$. Reconstruction over $k$ forces every open subgroup of the absolute Galois group of $k$ to have trivial centre, and for almost every single element of the absolute Galois group of $F_0$ it fails over every finite extension of the fixed field. A field of characteristic zero with a nontrivial henselian valuation, and every subfield over which it is algebraic, satisfy reconstruction after every finite extension when, for a prime $p$ and an algebraic extension $L$ of the field, the rational $p$-adic Kummer kernel is the same over all finite extensions of $L$ and some element of the field with nonzero class over $L$ has only rational scalar relations over its finite extensions. Hence reconstruction holds over every finite extension of every field between a finite extension $F$ of $\Q_p$ and its maximal abelian extension $F^{\mathrm{ab}}$; the fields $F^{\mathrm{ab}}$ and $\Q_p(\mu_\infty)$ are not sub-$q$-adic for any prime $q$. It also holds over the fixed field in $\overline\Q$ of almost every pair in the wild inertia group of $\Q_p$ fixing the $p$-power roots of unity, and of almost every pair in each of several subgroups that prescribe the Kummer kernel; for one such family no finite extension of the field has a stable Kummer kernel. Over a noetherian Nagata geometrically unibranch base whose generic points have residue fields of characteristic zero satisfying reconstruction, the \'etale topos functor is fully faithful on componentwise universally open schemes of finite type, up to universal homeomorphisms. Over any field $k$ and for any prime $\ell$, two $k$-embeddings of a field into a finitely generated extension of $k$ are equal if they induce isomorphic maps of Galois groupoids over that of $k$ after the geometric kernels are replaced by their maximal elementary abelian $\ell$-quotients.
\end{abstract}

\section{The field and relative theorems}

Grothendieck's letter to Faltings asks whether the small \'etale topos, over the topos of the ground field, determines a finite-type scheme and its maps. See the formulation in \cite[Introduction, p.~1]{CHW}. Universal homeomorphisms induce equivalences of \'etale topoi. In characteristic zero, taking a seminormal source removes this ambiguity. On the topos side one specifies the isomorphism of the structural morphisms to the base and requires the underlying map to preserve closed points. Such a morphism is called \emph{pinned}. For fields, the same compatibility with the base detects distinct embeddings into a finitely generated extension in every characteristic (Theorem~\ref{thm-recon-fieldfaithful}), even after taking the maximal elementary abelian $\ell$-quotient of the geometric kernel.

\begin{definition}\label{def-recon-R}
A characteristic-zero field $k$ satisfies $\R(k)$ if for every finite-type pair $X,Y$ over $k$ with $X$ seminormal, the natural functor
\[
 \operatorname{Hom}_k(X,Y)\longrightarrow
 \operatorname{Hom}^{\mathrm{pin}}_k(X_{\et},Y_{\et})
\]
is an equivalence of groupoids. The source is a discrete groupoid, and arrows in the target are natural isomorphisms compatible with the specified structural isomorphisms. For the localization by universal homeomorphisms see \cite[Definition 2.29, Corollary 2.32]{CHW}.
\end{definition}

\begin{theorem}[Fixed fields and nontorsion Kummer classes]\label{thm-recon-jardenreconstructionintro}
Let $F_0$ be any finitely generated field over $\Q$ and $e\ge2$. For Haar-almost every $\sigma\in G_{F_0}^e$ let $K$ be the fixed field of the closed subgroup generated by the tuple. For every finite extension $E/K$, every nontorsion $a\in E^\times$, every $b\in E^\times$ and $\alpha\in\widehat\Z$,
\[
    \kappa_E(b)=\alpha\kappa_E(a)\quad\Longrightarrow\quad
          \alpha=m\in\Z,\quad b=a^m .
\]
Every such $E$ is Kummer-faithful and satisfies $\R(E)$. The range of elements $a$ is exact.
\end{theorem}

Theorem~\ref{thm-recon-two-line} proves the number-field case and Theorem~\ref{thm-recon-finitely-generated} treats every finitely generated sampling field. More generally the presence of a single class with this integrality property implies reconstruction over every finite extension of any Kummer-faithful field of characteristic zero (Theorem~\ref{thm-recon-oneclass}). The fixed fields above are almost surely outside the sub-$p$-adic class, by Asayama--Taguchi \cite[Proposition 5.1]{AT}: the fixed field of the closed normal subgroup generated by the pair already has this property, and it is contained in the common fixed field. Asayama's Theorem~1.4 supplies Kummer-faithfulness when $F_0$ is a number field, including for one random generator \cite{Asayama}. For arbitrary $F_0$ and $e\ge2$, Jarden--Petersen established the abelian-variety part \cite[Theorem 1.3(ii)]{JP}; the toral assertion over every finite extension follows from our Kummer calculation. Proposition~\ref{prop-recon-one-generator} explains why the integrality test needs two. Corollary~\ref{cor-recon-one-generator-negative} proves that one generator almost surely fails reconstruction itself, over every finite extension. Its proof constructs a nonalgebraic relative topos automorphism from the centre of the absolute Galois group; Proposition~\ref{prop-recon-central-obstruction} makes slimness a necessary condition for reconstruction.

For the local fields, fix $\overline\Q\hookrightarrow\overline\Q_p$. Write $\kappa_{p,F}^{\rm rat}:F^\times\to H^1(G_F,\Q_p(1))$ for the rational $p$-adic Kummer map. A stable kernel means literal equality of subgroups of $\overline\Q^\times$ over all finite extensions of the stated field.
\begin{theorem}[Henselian fields]\label{thm-recon-mixedintro}
Let $K\subset\overline\Q$ be henselian for the chosen valuation. Suppose $L/K$ is algebraic, $\mathcal D\subset L^\times$ is the kernel of $\kappa_{p,E}^{\rm rat}$ for every finite $E/L$, and $a\in K^\times$ has nonzero class over $L$. If, for every finite $K'/K$, $b\in K'^\times$ and $\alpha\in\Q_p$,
\[
 \kappa_{p,K'}^{\rm rat}(b)=\alpha\kappa_{p,K'}^{\rm rat}(a)
 \quad\Longrightarrow\quad \alpha\in\Q,
\]
then every finite extension of every subfield of $K$ satisfies $\R$.
\end{theorem}

Theorem~\ref{thm-recon-mixedbase} proves the result. The hypotheses separate the field over which one reads the scalar and the field in which the kernels agree. This distinction occurs for concrete fields. Let $D=G_{\Q_p}\subset G_\Q$ be a decomposition group, $P$ its wild inertia and $N=P\cap\ker\chi_p$, where $\chi_p$ is the cyclotomic character.
\begin{theorem}[Wild fixed fields]\label{thm-recon-wildintro}
For Haar-almost every pair in $N^2$, the subgroup $H$ it generates topologically is a rank-two free factor of $P$. Its open subgroups have trivial centre, and $H\cap D'$ has trivial normal core in $D'$ for every open $D'\subset D$. The field $K=\overline\Q^H$ is henselian, contains every root of unity, and satisfies $\R(E)$ for all finite extensions $E/K$.
\end{theorem}
Theorem~\ref{thm-recon-wildreconstruction} gives the proof. Theorems~\ref{thm-recon-radicalgeneric}, \ref{thm-recon-generalsubspace}, \ref{thm-recon-commutatorreconstruction} and \ref{thm-recon-intermediateunramified} treat respectively a prescribed divisible algebraic number, local Kummer subspaces, the wild commutator, and prescribed unramified radicals. The Haar measure belongs to each specified subgroup separately. Ozeki's criteria for Kummer-faithfulness in Galois extensions of $p$-adic fields use torsion and residue fields \cite[Theorem 1.3]{Ozeki}. Our fields containing every root of unity have nonzero divisible elements in their multiplicative groups.

If a nontrivially henselian valued field $K$ of characteristic zero satisfies the common-kernel, nonzero-anchor and scalar hypotheses of Theorem~\ref{thm-recon-mixedintro} for some algebraic $L/K$, then every finite extension of each $k_0\subset K$ with $K/k_0$ algebraic satisfies $\R$ (Theorem~\ref{thm-recon-orbitcriterion}), and the residue characteristic is $p$ (Proposition~\ref{prop-recon-residueprime}). If $F/\Q_p$ is finite and $T/F$ is Galois algebraic with $\chi_p(G_T)$ infinite, every finite extension of each intermediate field $F\subset C\subset F^{\rm ab}T$ satisfies $\R$ (Corollary~\ref{cor-recon-cyclotomiclocal}). Taking $T=F$ gives $F^{\rm ab}$, and taking the maximal tame extension gives its compositum with $F^{\rm ab}$. The intermediate fields for $F=\Q_p$ include $\Q_p(\mu_\infty)$. For the wild fixed fields above, put $M_0=\Q_p(\mu_p)$ for $p>2$ and $M_0=\Q_2$ for $p=2$. Let $R$ be the kernel of the maximal pro-$p$ quotient of $G_{M_0}$ and $J=R\cap P$. Fix $g_0\in N$ with nonzero value under the Kummer character of the number $p$. For almost every $(j,h)\in J^2$ the field fixed by $g_0j,h$ reconstructs after every finite extension. Yet above each finite extension $K'$ there is a cyclic extension of degree $p$ containing an element outside $K'$ and every $p$-power radical of that element (Theorem~\ref{thm-recon-persistentreconstruction}). Taking $L=K$ in Theorem~\ref{thm-recon-mixedintro} would miss the example even after a finite base change.

For a general base $S$, let $X^{\awn}$ denote the absolute weak normalization. An $S$-scheme is componentwise universally open if the morphism from each of its irreducible components to $S$ is universally open. A relative topos morphism is fibrewise pinned if it is pinned on each scheme fibre, and is chivalrous if it takes constructible subsets to constructible subsets \cite[\S2 and Definitions 5.2, 6.1]{CS}.
\begin{theorem}[Relative reconstruction, after Carlson--Stix]\label{thm-recon-relative}
Let $S$ be a noetherian Nagata geometrically unibranch scheme. Suppose that, for every generic point $\eta$ of $S$, the field $k(\eta)$ has characteristic zero and satisfies $\R(k(\eta))$. Let $X,Y$ be finite-type $S$-schemes, with $X$ componentwise universally open over $S$. Then
\[
 \begin{aligned}
 \Hom_S(X^{\awn},Y)&\simeq
 \Hom_S^{\mathrm{ch}}(X^{\awn}_{\et},Y_{\et}),\\
 \Hom_S^{\mathrm{ch}}(X^{\awn}_{\et},Y_{\et})&\simeq
 \Hom_S^{\mathrm{fpin}}(X^{\awn}_{\et},Y_{\et})
 \end{aligned}
 \tag{\thesection.1}\label{eq-recon-main}
\]
are equivalences of groupoids, the maps being the \'etale-topos functor and the natural inclusion. Consequently the \'etale-topos functor is fully faithful on componentwise universally open finite-type $S$-schemes after localization at universal homeomorphisms.
\end{theorem}

In words, once reconstruction is known over the function fields of the base, the relative theorem adds no further arithmetic condition. The Nagata and openness hypotheses provide finite normalizations and enough quasi-sections to extend maps out of the generic fibres. The assertion applies to every field class for which $\R$ has been proved. It does not prove $\R$ for an additional field merely by naming that field as a function field.

The theorem is a consequence of Carlson--Stix's method. Their Theorem A proves $\R(k)$ when $k$ is a sub-$p$-adic field, meaning a subfield of a finitely generated extension of $\Q_p$; their Theorem D gives the chivalrous part of \eqref{eq-recon-main} for those generic fields and componentwise universally open targets. The proof below replaces exactly that field input and observes that their argument allows arbitrary finite-type targets and fibrewise pinned maps. Its geometric ingredients are Carlson--Stix's quasi-section theorem, existence theorem for enough normal quasi-sections, and the descent theorems of Carlson--Haine--Wolf.

Holzschuh, Schmidt and Stix recently proved that geometric fibrations over arbitrary quasi-compact quasi-separated bases are universal $\Sigma$-quasifibrations when the orders in the full class $\Sigma$ are invertible on the base \cite[Theorem A and Definitions 1.1--1.2]{HSS}. Their conclusion compares completed \'etale homotopy types of geometric fibres and homotopy fibres. It applies to morphisms which \'etale locally admit a smooth proper compactification with the prescribed smooth transverse boundary. The relative reconstruction theorem here recovers all morphisms of small \'etale topoi; its proof still uses finite normalization, normal quasi-sections and reconstruction of the generic fields. The quasifibration theorem does not supply these inputs or remove the corresponding hypotheses.

\begin{corollary}\label{cor-recon-normal}
Under the hypotheses on $S$ in Theorem~\ref{thm-recon-relative}, if $X,Y$ are normal and componentwise universally open of finite type over $S$, then
\[
 \Hom_S(X,Y)\simeq\Hom_S^{\mathrm{ch}}(X_{\et},Y_{\et}),
 \qquad
 \operatorname{Isom}_S(X,Y)\simeq
 \operatorname{Eq}_S(X_{\et},Y_{\et}).
\]
\end{corollary}

The specialization $S=\Spec(k)$ gives precisely $\R(k)$: every finite-type scheme is componentwise universally open over a field, and fibrewise pinned means pinned. This example also shows why Theorem~\ref{thm-recon-relative} cannot decide its field input by itself.
\section{Proof overview}
Two arithmetic arguments enter at different places. Over a random global fixed field, adjoining prime radicals of two multiplicatively independent elements gives independent finite tests. With probability comparable to $1/\ell$, the two automorphisms fix a common $\ell$th root of the first element and none of the second. A commutator on the radical towers of all conjugates of a chosen element detects its full $\ell$-adic order, also after taking powers of both automorphisms. These facts force a profinite multiple of that class which comes from a field element to have integral coefficient. The powered automorphisms transfer the arithmetic calculation to elements first defined over a finite extension of the fixed field.

To use this calculation for a smooth affine source, pull back the compatible Kummer torsors of the coordinate on the multiplicative group. On a curve, a trace from a map to the projective line isolates a boundary residue. Two evaluations of the trace detect that residue against the class of $2$. The resulting integral residues form a divisor on a smooth compactification. Its class is divisible by every positive integer. Finite generation of the N\'eron--Severi group and Kummer-faithfulness of the Picard variety make this divisor principal. A second application of the same argument then recovers the regular unit. This proves exactly the point-function statement of Carlson--Haine--Wolf.

Henselian fields containing all roots of unity require a different last step. Rational $p$-adic residues determine powers of norm values up to a stable kernel. On passing to a finite extension of the completion, compare an unknown monic norm polynomial at a grid of constants and their conjugates. An injective Jacobian gives algebraic coefficient germs. The comparison with distinct embeddings eliminates derivatives in the conjugate coordinates. This forces descent to the original coordinates, and a second finite projection shows that the point function has a single rational graph. Local Kummer cohomology and Haar measure verify the field hypotheses for the specified subgroups.

Finally, over a relative base, normal quasi-sections extend the map on the generic fibres. The locus on which the comparison of \'etale objects fails on a geometric fibre is constructible. This suffices to test the comparison at points closed in their fibres, including when the target is nonseparated.
\section{A single Kummer class and the boundary of a compactification}
\label{sec-recon-arithmeticbridge}

Write $\widehat\Z=\prod_\ell\Z_\ell$. For a field $k$ of characteristic zero, $\kappa_k$ denotes the compatible Kummer map from $k^\times$ to $\varprojlim_n k^\times/(k^\times)^n$. Kummer classes are written additively. An element $a\in k^\times$ will be said to satisfy the following condition:
\begin{equation}
 b\in k^\times,\quad \alpha\in\widehat\Z,\quad
 \kappa_k(b)=\alpha\kappa_k(a)
 \quad\Longrightarrow\quad \alpha\in\Z .\tag{S}\label{eq-recon-oneclass}
\end{equation}
A perfect field is Kummer-faithful if $\bigcap_n nG(L)=0$ for every finite extension $L$ and every semiabelian variety $G/L$ \cite[Definition 1.1]{Asayama}. In particular the full Kummer map on $L^\times$ is injective.

\begin{theorem}[A one-element criterion]\label{thm-recon-oneclass}
If $k$ is Kummer-faithful of characteristic zero and an element $a\in k^\times$ satisfies \eqref{eq-recon-oneclass}, every finite extension of $k$ satisfies pinned \'etale reconstruction.
\end{theorem}

A useful feature of the condition is that it can be tested in $k$ itself. If $E/k$ is finite and $\kappa_E(b)=\alpha\kappa_E(a)$, the norm gives
$\kappa_k(N_{E/k}b)=[E:k]\alpha\kappa_k(a)$ at every finite level. Hence $[E:k]\alpha\in\Z$ and $\alpha\in\Q\cap\widehat\Z=\Z$. The same argument applies whenever the condition is used after a further finite extension.

\begin{lemma}[Integral residues]\label{lem-recon-whole-residues}
Let $k$ admit an element satisfying \eqref{eq-recon-oneclass}. Let $X$ be a smooth geometrically integral variety over $k$ and let $\xi\in\varprojlim_n H^1(X,\mu_n)$. Suppose that for every finite $E/k$ and $x\in X(E)$ its evaluation at $x$ is $\kappa_E(b_x)$ for a single $b_x\in E^\times$. In a smooth compactification of $X$ the residue of $\xi$ at each geometric boundary divisor belongs to the diagonal $\Z\subset\widehat\Z$.
\end{lemma}

\begin{proof}
At level $n$, the residue is the valuation modulo $n$ of a representative of the generic Kummer class. Passing to compatible residues gives an element of $\widehat\Z$. We may extend $k$ finitely to define any finite collection of geometric data.

First let $X$ be a curve. Split its boundary over a finite extension and fix a missing point $q$. There is a rational function $t$ having its only pole at $q$ and vanishing at all the other missing points. Indeed, Riemann--Roch applied to $mq$ minus the sum of these points gives a space of unbounded dimension as $m$ grows. Delete $0,\infty$ and the branch values of the induced finite map to $\mathbf P^1$. The trace of $\xi$ on the remaining open has residue at infinity equal to its residue $r$ at $q$. At each finite level this follows from the divisor-of-norm formula, which multiplies valuations by residue degrees. All points above the newly removed nonzero branch values belonged to $X$, so the residues there vanish. After adjoining the branch values the punctured line has a factorial coordinate ring, and its units are constants times products of its puncture equations. Hence at all levels the traced class has the form $\beta-r\kappa(t)$ for an arithmetic class $\beta$.

Choose $t_0\in k^\times$ so that $t_0,at_0$ are in this open, enlarging the finite ground field as above. The traces at these two points are compatible Kummer classes of actual elements, because the trace multiplies the norms of $b_x$ over the residue fields in each finite \'etale fibre. Taking their ratio gives a class $-r\kappa(a)$. The finite-extension form of \eqref{eq-recon-oneclass} makes $r$ an integer.

For a divisor in higher dimension choose a smooth geometric point on it away from the other boundary components, then choose a smooth curve transverse at that point. Such a curve is obtained locally by completing a local equation for the divisor to an \'etale coordinate system and pulling back the corresponding coordinate line. The data descend to a finite extension. The residue of the restricted class equals the original residue at every level. Indeed, in the regular local ring at the chosen point, a generic Kummer representative is a power of the boundary parameter times a unit times an $n$th power: the other height-one valuations are divisible by $n$, and the local ring is factorial. Restrict the unit and parameter to the curve. The curve calculation now gives the assertion.
\end{proof}

\begin{lemma}[Divisibility on a proper compactification]\label{lem-recon-proper-pic}
Suppose $k$ is Kummer-faithful of characteristic zero and $Y/k$ is smooth, projective and geometrically integral with a $k$-point. Then $\bigcap_{n\ge1}n\operatorname{Pic}(Y)=0$ and $\varprojlim_n\operatorname{Pic}(Y)[n]=0$, with the usual Tate-module transition maps.
\end{lemma}

\begin{proof}
Let $A=\operatorname{Pic}^0_{Y/k}$, the Picard variety. The rational point identifies line bundles with the $k$-rational points of the Picard scheme \cite[Theorem 2.5]{Kleiman}. Dividing $\operatorname{Pic}(Y)$ by $A(k)$ gives a subgroup of the geometric N\'eron--Severi group, which is finitely generated \cite[Theorem 7.4]{NS}. Denote this subgroup by $B$, and let $e$ annihilate its torsion. An element $x$ in every $n\operatorname{Pic}(Y)$ maps to zero in $B$. For each $n$ write $x=en y$. The image of $y$ in $B$ is torsion, so $ey\in A(k)$ and $x\in n A(k)$. Kummer-faithfulness gives $x=0$. For a compatible system $u_n\in\operatorname{Pic}(Y)[n]$, every $u_n$ belongs to all $m\operatorname{Pic}(Y)$ since $u_n=m u_{mn}$. The first assertion gives $u_n=0$ for every $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-oneclass}]
Use the criterion of Carlson--Haine--Wolf \cite[Theorem 4.18(5)]{CHW}. It suffices to algebraize the geometric-point function of a pinned morphism $\varphi:X_{\et}\to(\mathbf G_m)_{\et}$ with $X$ regular, affine, connected, of finite type, and $x_0\in X(k)$. In characteristic zero $X$ is smooth and geometrically integral: its geometric connected components are disjoint and transitively permuted, while the component of the rational point is fixed. Let $f$ be the point function. By \cite[Proposition 3.6 and Observation 6.11]{CHW} the pullback $\xi$ of the coordinate Kummer class evaluates at each $x\in X(E)$ as $\kappa_E(f(x))$. More explicitly, compose with the relative point $\Spec(E)_{\et}\to X_{\et}$. Its composite with $\varphi$ is the relative point associated with $f(x)\in E^\times$, so pullback of each coordinate torsor gives the asserted equality over $E$ itself.

Choose a smooth projective compactification $Y$ by resolving the projective closure, preserving its smooth open $X$ \cite[Theorems 1.0.2--3]{Wlodarczyk}. Over a finite Galois extension of $k$ all geometric boundary divisors are defined. Work there temporarily. Lemma~\ref{lem-recon-whole-residues} gives an integral divisor $D$ on $Y$ supported on the boundary, whose coefficients are the residues. At each $n$ choose a generic representative $F_n\in k(Y)^\times$ for $\xi_n$, writing $k$ for the enlarged field. Its unramifiedness on $X$ and the defining residues give
\[
 \operatorname{div}(F_n)=D+n B_n
\]
for an integral divisor $B_n$. Thus $[D]$ belongs to every $n\operatorname{Pic}(Y)$ and is zero by Lemma~\ref{lem-recon-proper-pic}. Choose $g$ with divisor $D$. This function is a unit throughout $X$.

The representatives $F_n/g$ have divisors $nB_n$. Their classes $[B_n]\in\operatorname{Pic}(Y)[n]$ are compatible: the representatives at $mn$ and $n$ differ by an $n$th power, giving $m[B_{mn}]=[B_n]$. Lemma~\ref{lem-recon-proper-pic} again shows $B_n$ is principal for all $n$. Hence $F_n/g$ is a constant times an $n$th power, using that global units on $Y$ are constants. This equality of generic classes holds on $X$ since a finite \'etale torsor over a normal integral scheme with a rational section has a section. Evaluation at $x_0$ fixes the constant class as that of $c=f(x_0)/g(x_0)$. Thus $\kappa_E(f(x))=\kappa_E(cg(x))$ at every algebraic point over every finite extension of the enlarged field. Kummer injectivity gives $f(x)=cg(x)$. Each conjugate of this regular unit has the same point function by equivariance, and closed geometric points are dense in the reduced source. Hence the unit descends to the original field. The point-function criterion proves reconstruction. All assumptions persist over finite extensions by the norm argument preceding Lemma~\ref{lem-recon-whole-residues}.
\end{proof}

\section{Kummer classes over fixed fields}
\label{sec-recon-twoaut}
We compare the finite prime separation of independent algebraic numbers with the infinite-order test on one fixed prime tower. For finite-level computations below a pair of elements is always sampled with product Haar measure.
\begin{lemma}[Infinite order on subgroups generated by powers]\label{lem-recon-two-commutator}
Outside one Haar-null subset of $G_\Q^2$ the following holds. Given a finite normal number field $F$, $a\in F^\times$ of infinite order, a prime $\ell$ and $d$ a positive multiple of $[F:\Q]$, put $K_{\sigma,d}=\overline\Q^{\langle\sigma_1^d,\sigma_2^d\rangle}$. Then $\kappa_{\ell,K_{\sigma,d}}(a)$ has infinite order.
\end{lemma}
\begin{proof}
Choose a finite set of places $S$ supporting $a$. If an $S$-unit of $F$ is an $\ell^n$th power in $F^\times$, its root is an $S$-unit. The finite generation of the $S$-units \cite[Theorem 5.11]{MilneANT} therefore gives $\kappa_{\ell,F}(a)\ne0$ in $H^1(G_F,\Q_\ell(1))$. Its restriction to $G_{F(\mu_{\ell^\infty})}$ is still nonzero. Indeed, on the abelian cyclotomic quotient $\Gamma$ a rational cocycle satisfies
\[
    (\chi(z)-1)c(g)=(\chi(g)-1)c(z).
\]
There is a $z\in\Gamma$ with $\chi(z)\ne1$, so such a cocycle is a coboundary. Inflation--restriction proves the assertion.

Let $I$ be the finite set of conjugates of $a$ over $\Q$. For each $t\in I$ choose compatible $\ell^n$th roots $t_n$ and choose compatible primitive roots of unity $\zeta_n$. Every $\sigma\in G_\Q$ acts on the disjoint union of the root systems by
\[
        \sigma(t_n\zeta_n^j)=(\sigma t)_n\zeta_n^{\,\chi(\sigma)j+v(\sigma)_{\sigma t}} .
\]
Thus $v$ is a crossed homomorphism with linear action $T_\sigma=\chi(\sigma)P_\sigma$ on $\Z_\ell^I$, where $P_\sigma$ permutes the coordinates. Write $W$ for the compact translation subgroup supplied by $G_{F(\mu_{\ell^\infty})}$. Its projection at $a$ is nonzero by the preceding restriction. It is a lattice in its own $\Q_\ell$-span $V$ and is preserved by every $T_\sigma$, since the corresponding field is normal over $\Q$. No linear independence of the conjugates of $a$ is required.

Condition on the restrictions of the two automorphisms to $F(\mu_{\ell^\infty})$. Their two translations are independent Haar variables in cosets of $W$. Put $c_i=\chi(\sigma_i)$. Almost surely $c_i^d\ne1$, because the roots of this equation are finite and the cyclotomic image is infinite. Since $P_{\sigma_i}^d=I$, the translation $w_i$ of $\sigma_i^d$ has distribution on a coset of $N_d(T_{\sigma_i})W$, with $N_d(T)=1+T+\cdots+T^{d-1}$. The identity
\[
       (T_{\sigma_i}-I)N_d(T_{\sigma_i})=(c_i^d-1)I
\]
shows this is again a full lattice in $V$. The commutator of the two powers has trivial linear part, and its translation is
\[
             (1-c_2^d)w_1+(c_1^d-1)w_2 .
\]
Its $a$-coordinate is nonzero almost surely: one summand already has atomless distribution on a coset of a nonzero $\ell$-adic lattice in that coordinate. The commutator belongs to $G_{K_{\sigma,d}}$ and fixes the cyclotomic tower. A coboundary vanishes there, while every nonzero $\Z_\ell$-multiple of the computed cocycle has nonzero value. Remove the countable union of exceptional sets for $F,a,d,\ell$.
\end{proof}
\begin{proposition}[Cyclic Kummer separation]\label{prop-recon-separation}
For almost every $\sigma\in G_{\Q}^2$, the following holds simultaneously for all $a,b\in K_\sigma^\times$ that are multiplicatively independent modulo roots of unity: infinitely many rational primes $\ell$ satisfy
\[
 a\in(K_\sigma^\times)^\ell,
 \qquad b\notin(K_\sigma^\times)^\ell.
\]
\end{proposition}
\begin{proof}
First fix a number field $F$ and such a pair $a,b\in F^\times$. Both are $S$-units for a finite set $S$ of primes of $F$. The $S$-unit theorem \cite[Theorem 5.11, p.~90]{MilneANT} implies that their classes are independent in $F^\times/(F^\times)^\ell$ for all sufficiently large $\ell$: a nonzero two-by-two minor of their coordinate matrix in the free $S$-unit lattice remains nonzero modulo those primes. A putative $\ell$th root of an $S$-unit has zero valuation outside $S$, so passing to $F^\times$ creates no further relation. Norm and restriction, whose composite is multiplication by $[F(\mu_\ell):F]$, show that independence persists over $F(\mu_\ell)$.

Exclude finitely many further primes so that the fields $F(\mu_\ell)$ are jointly linearly disjoint over $F$ and have degree $\ell-1$. This follows from the cyclotomic Galois group: the finite field $F\cap\Q^{\mathrm{ab}}$ lies in $\Q(\mu_N)$ for one $N$, and primes dividing $N$ can be discarded. Put
\[
 L_\ell=F(\mu_\ell,a^{1/\ell},b^{1/\ell}).
\]
Kummer theory identifies its Galois kernel over $F(\mu_\ell)$ with $\mathbf F_\ell^2$, on which the cyclotomic quotient acts by scalars. For $\ell>2$, the commutator subgroup is exactly this kernel. Thus the maximal subextension of $L_\ell/F$ abelian over $F$ is $F(\mu_\ell)$.

The extensions $L_\ell/F$ are jointly linearly disjoint. Inductively, a common quotient of $\Gal(L_\ell/F)$ and a product of the groups for different primes has commutator subgroup of order dividing both $\ell^2$ and the product of those other prime squares. It is therefore abelian. The common field is then contained in the respective cyclotomic subfields, whose intersection is $F$. This proves the induction; possible divisibilities $\ell\mid(q-1)$ cause no problem because the argument compares commutator subgroups.

For a uniform pair of elements in $\Gal(L_\ell/F)$, write $\chi_i\in\mathbf F_\ell^\times$ for its cyclotomic values, and $u_i,v_i\in\mathbf F_\ell$ for the translations of the chosen roots of $a,b$. Conditional on $\chi_1,\chi_2$, all four translations are independent and uniform. Put
\[
 d=(\chi_1-1,\chi_2-1),\quad u=(u_1,u_2),\quad v=(v_1,v_2).
\]
A root of $a$ is fixed by both elements precisely when $u\in\mathbf F_\ell d$; when $d=0$ this means $u=0$. The analogous condition holds for $b$. Hence the probability of a common fixed root of $a$ and no such root of $b$ is
\[
 p_\ell=
 \left(1-\frac1{(\ell-1)^2}\right)\frac1\ell\left(1-\frac1\ell\right)
 +\frac1{(\ell-1)^2}\frac1{\ell^2}\left(1-\frac1{\ell^2}\right).
\]
For $\ell\ge3$ this is at least $1/(2\ell)$. The events for different primes are independent by the preceding linear disjointness. Their probabilities have divergent sum, so almost every pair in $G_F^2$ satisfies infinitely many of them. Equivalently, the probability of avoiding all events beyond a fixed prime is bounded by a product $\prod(1-p_\ell)=0$.

There are only countably many number fields inside $\overline\Q$ and pairs $a,b$ in them. Each exceptional set is null in the open set $G_F^2$, hence null in $G_{\Q}^2$. Remove their countable union. For a pair $a,b$ in the resulting $K_\sigma$, take $F=\Q(a,b)$. Then both $\sigma_i$ fix $F$, and the common-root condition is exactly divisibility in $K_\sigma$. This proves all the quantifiers in the assertion.
\end{proof}

\begin{proposition}[Separation by power pairs]\label{prop-recon-powerseparation}
Fix a finite Galois number field $F/\Q$, elements $a,b\in F^\times$ independent modulo roots of unity, and $d\geq1$ divisible by $|\Gal(F/\Q)|$. For almost every $\sigma\in G_{\Q}^2$, infinitely many primes $\ell$ have the following property: an $\ell$th root of $a$ is fixed by both $\sigma_1^d,\sigma_2^d$, whereas no $\ell$th root of $b$ is fixed by both. This holds simultaneously for all such $F,a,b,d$.
\end{proposition}

\begin{proof}
Put $G=\Gal(F/\Q)$, and let $\Gamma\subset F^\times$ be generated by all conjugates of $a,b$. Its quotient by torsion is a lattice of rank $r$. The $S$-unit argument in Proposition~\ref{prop-recon-separation} shows that its image modulo $\ell$th powers has rank $r$ for all sufficiently large $\ell$, both over $F$ and over $F(\mu_\ell)$. Discard primes dividing $|G|$ and a conductor containing the finite field $F\cap\Q(\mu_\infty)$. The fields $F(\mu_\ell)$ are then jointly linearly disjoint over $F$, of degree $\ell-1$.

Set $L_\ell=F(\mu_\ell,\Gamma^{1/\ell})$. This field is Galois over $\Q$. Its group over $F$ has normal subgroup
\[
 V_\ell=\Hom(\Gamma/\Gamma_{\mathrm{tors}},\mathbf F_\ell)
\]
and scalar cyclotomic quotient $\mathbf F_\ell^\times$. For $\ell>2$ the derived subgroup is $V_\ell$. The same derived-subgroup argument used in Proposition~\ref{prop-recon-separation} proves joint linear disjointness of the $L_\ell/F$: a common quotient at a new prime and the product of previous primes is abelian, and cyclotomic disjointness then makes it trivial.

The quotient of $\Gal(L_\ell/\Q)$ by $V_\ell$ is $G\times\mathbf F_\ell^\times$, of order prime to $\ell$, so the extension splits. Here only the elementary abelian-kernel case of coprime splitting is needed. If a section defines a $2$-cocycle $z$ on a finite group $H$, averaging the cocycle identity gives
\[
 z=\delta b,\qquad b(h)=|H|^{-1}\sum_{x\in H}z(h,x),
\]
when $|H|$ is invertible on the coefficient module. Adjusting the section gives a complement.

In this complement write an element as $(v,g,c)$; its action on $V_\ell$ is $cD_g$, where $D_g$ is the action induced by $g$ on $\Gamma$. Conditional on $(g,c)$, the vector $v$ is uniform. Since $g^d=1$, the translation of its $d$th power is
\[
 N_d(cD_g)v,\qquad N_d(T)=1+T+\cdots+T^{d-1}.
\]
If $c^d\ne1$, this operator is invertible, because
\[
 N_d(cD_g)(cD_g-1)=(c^d-1)I.
\]
Thus the powered translation is still uniform. Its values on $a$ and $b$ are independent uniform coordinates.

Condition on the restrictions of the two random elements to $F$. At distinct primes, the cyclotomic heads and translations are independent by the proved disjointness. When both heads $c_i$ satisfy $c_i^d\ne1$, the two translation vectors for $a,b$ are independent and uniform in $\mathbf F_\ell^2$. Common fixed roots are detected by membership in the line spanned by $(c_1^d-1,c_2^d-1)$. The conditional separating probability on these heads is
\[
 \frac1\ell\left(1-\frac1\ell\right).
\]
The proportion of good heads is at least $(1-d/(\ell-1))^2$, bounded below away from zero for large $\ell$. The independent separating probabilities therefore have divergent sum. The product argument of Proposition~\ref{prop-recon-separation} gives infinitely many occurrences almost surely. There are only finitely many restrictions to $F$ and countably many $F,a,b,d$, proving the simultaneous assertion.
\end{proof}

\begin{lemma}[Roots of unity after powers]\label{lem-recon-powerroots}
For almost every $\sigma$, all fields
\[
 K_{\sigma,d}=\overline\Q^{\langle\sigma_1^d,\sigma_2^d\rangle},\qquad d\geq1,
\]
have finite groups of roots of unity. Consequently every finite extension of $K_\sigma$ does too.
\end{lemma}

\begin{proof}
For fixed $d$ and an odd prime $\ell$, the probability that both powers fix $\mu_\ell$ is at most $d^2/(\ell-1)^2$. This is summable. For each fixed $\ell$, the $d$-torsion subgroup of $\Z_\ell^\times$ is finite and has Haar measure zero, so the powers do not fix all $\ell$-power roots of unity almost surely. This also deals with $\ell=2$. Only finitely many prime orders occur, each to bounded exponent. Intersect over the countably many $d$.

If $E/K_\sigma$ is finite, choose a finite Galois number field $F$ with $E\subset K_\sigma F$. For $d$ divisible by $|\Gal(F/\Q)|$, both powers fix $K_\sigma F$, so $E\subset K_{\sigma,d}$.
\end{proof}
\begin{theorem}[Integral scalars on every nontorsion Kummer class]\label{thm-recon-two-line}
Fix a number field $F_0$ and $e\ge2$. For almost every tuple $\sigma\in G_{F_0}^e$ put $K=\overline\Q^{\langle\sigma_1,\ldots,\sigma_e\rangle}$. For every finite $E/K$, every nontorsion $a\in E^\times$, $b\in E^\times$ and $\alpha\in\widehat\Z$,
\[
  \kappa_E(b)=\alpha\kappa_E(a)\quad\Longrightarrow\quad
        \alpha=m\in\Z,\qquad b=a^m.
\]
No torsion element satisfies \eqref{eq-recon-oneclass}. Every such $E$ satisfies $\R(E)$.
\end{theorem}
\begin{proof}
First let $F_0=\Q$, $e=2$. Intersect the full-measure sets of Lemma~\ref{lem-recon-two-commutator}, Proposition~\ref{prop-recon-powerseparation} and Asayama's Theorem 1.4 \cite{Asayama}. After fixing any $E,a,b$ as above, take a finite normal number field $F$ containing $a,b$ and generators of $E/K$. For a positive multiple $d$ of $[F:\Q]$, both $\sigma_i^d$ fix $KF$, and hence $E\subset K_{\sigma,d}$. Restrict the given equality to this field. If $a,b$ were independent modulo torsion, Proposition~\ref{prop-recon-powerseparation} would furnish a prime for which $a$ is a power and $b$ is not. This contradicts the finite-level equality. Thus $b^n=a^s$ with $n>0$ and $s\in\Z$, after killing the single root of unity in a dependence. The lemma now gives $n\alpha_\ell=s$ at every prime, because a nonzero scalar in $\Z_\ell$ is an integer power of $\ell$ times a unit. Since $\Q\cap\widehat\Z=\Z$, $\alpha=m$ is an integer. Kummer-faithfulness gives $b=a^m$. Given a torsion element of order $h$, a nonzero scalar in $h\widehat\Z$ supported at a single prime kills its class. It is not an integer, so $b=1$ violates \eqref{eq-recon-oneclass}. Taking $a=2$ gives reconstruction by Theorem~\ref{thm-recon-oneclass}.

The exceptional set just removed has measure zero in each open subgroup $G_{F_0}^2$. For a longer tuple take its first pair and denote that pair's fixed field by $K'$. The compositum $EK'/K'$ is finite. A relation over $E$ remains one over $EK'$, where the result for the first pair determines the integer and the equality of field elements. Asayama's theorem supplies Kummer-faithfulness for almost every tuple of length $e$ over $F_0$, and the one-element criterion again gives reconstruction.
\end{proof}

\begin{proposition}[The procyclic obstruction]\label{prop-recon-one-generator}
For any finitely generated field $F_0$ over $\Q$ and almost every $\sigma\in G_{F_0}$, no element of $\overline F_0^{\langle\sigma\rangle}$ satisfies \eqref{eq-recon-oneclass}.
\end{proposition}
\begin{proof}
Fix a prime $\ell$. Almost surely $u=\chi_\ell(\sigma)\ne1$. Every cocycle of the procyclic group with values in $\mu_{\ell^r}$ is determined by its value $v$ at the generator. Multiplication by $u-1$ changes this value to that of the coboundary of $v$. Thus $u-1$ annihilates the entire $\ell$-primary Kummer module. Take the profinite scalar whose $\ell$-coordinate is $u-1$ and whose other coordinates are zero. It is a noninteger and it kills every full Kummer class. Taking $b=1$ violates \eqref{eq-recon-oneclass} for every $a$. For a number-field sampling base, Asayama's theorem still gives Kummer-faithfulness with one generator. The obstruction here is to the scalar criterion.
\end{proof}

The structural isomorphism in a relative topos morphism gives a stronger obstruction than this Kummer calculation. We first record its behaviour under finite extensions.

\begin{lemma}[Finite extensions]\label{lem-recon-finite-extension}
If $k$ has characteristic zero and satisfies $\R(k)$, every finite extension $E/k$ satisfies $\R(E)$.
\end{lemma}
\begin{proof}
Let $X,Y$ be finite-type $E$-schemes with $X$ seminormal, and let $\varphi:X_{\et}\to Y_{\et}$ be a pinned morphism over $E_{\et}$. They remain finite type over $k$, and seminormality is unchanged. Forgetting the $E$-structure gives a pinned morphism over $k_{\et}$. By $\R(k)$ there are a $k$-morphism $f:X\to Y$ and a $k$-relative natural isomorphism $\eta:f_{\et}\simeq\varphi$.

Write $p_X:X\to\Spec E$ and $p_Y:Y\to\Spec E$. Combining $\eta$ with the specified $E$-structural isomorphism of $\varphi$ gives a $k$-relative isomorphism between $(p_Yf)_{\et}$ and $(p_X)_{\et}$. Apply $\R(k)$ to the pair $X,\Spec E$. Its faithfulness implies $p_Yf=p_X$, so $f$ is an $E$-morphism. The discrepancy between the two $E$-structural comparisons for $\eta$ is now an automorphism of $(p_X)_{\et}$ in the relative Hom-groupoid over $k$. That automorphism is the identity, since $\R(k)$ identifies this groupoid with the discrete set $\Hom_k(X,\Spec E)$. Thus $\eta$ is $E$-relative. The same full faithfulness over $k$ gives uniqueness of $f$ and of every $E$-relative natural isomorphism. This proves $\R(E)$.
\end{proof}

\begin{proposition}[The central obstruction]\label{prop-recon-central-obstruction}
Let $k$ have characteristic zero. If $Z(G_k)\ne1$, the affine line over $k$ has a pinned relative \'etale-topos automorphism which is not induced by a $k$-scheme morphism. Consequently $\R(k)$ implies that $G_k$ is slim: every open subgroup has trivial centre.
\end{proposition}
\begin{proof}
Choose a separable algebraic closure $\Omega$ of $k$ and $1\ne z\in Z(G_k)$. The topos $k_{\et}$ is the category of discrete continuous $G_k$-sets. Acting by $z$ on every such set defines a natural automorphism $\alpha_z$ of its identity functor: centrality gives equivariance, and naturality follows from equivariance of every map of $G_k$-sets.

Put $X=\mathbf A^1_k$ and let $p:X_{\et}\to k_{\et}$ be structural. A relative geometric morphism includes its structural natural isomorphism, and a relative two-isomorphism must respect that isomorphism \cite[Notation 2.2]{CHW}. Keep the identity geometric morphism of $X_{\et}$ and change its structural comparison by $\alpha_z$. More precisely, in inverse-image form take the comparison $p^*\Rightarrow\mathrm{id}^*p^*$ to be $p^*(\alpha_{z^{-1}})$. Denote the resulting relative morphism by $\Phi_z$. Its inverse uses $z^{-1}$, and its underlying topological map is the identity, so $\Phi_z$ is pinned.

The point function of $\Phi_z$ on $X(\Omega)=\Omega$ is $a\mapsto z(a)$. Here the specified base comparison is essential. For a finite separable $k$-algebra $A$, its geometric fibre is $\Hom_k(A,\Omega)$, on which $\alpha_z$ acts by $\iota\mapsto z\circ\iota$. Transporting a geometric point by $z$ has exactly this action on all constant finite \'etale objects. Its natural comparison with the original point cancels the inverse action $\alpha_{z^{-1}}$ chosen above. This identifies the composite relative point with $z(a)$. The identification of relative pinned points with actual $\Omega$-points, and its invariance under relative natural isomorphisms, are \cite[Proposition 3.6 and its finite-\'etale-target argument]{CHW}.

If a $k$-morphism $X\to X$ induced $\Phi_z$, its polynomial $F(T)\in k[T]$ would satisfy $F(a)=a$ for every $a\in k$, since $z$ fixes $k$. The field $k$ is infinite, so $F(T)=T$. But $z$ moves some element of $\Omega$, whereas the identity polynomial fixes every element. Relative natural isomorphisms preserve the actual point function, so this is a contradiction. Finally, if $\R(k)$ holds, Lemma~\ref{lem-recon-finite-extension} gives $\R(E)$ for every finite $E/k$. Apply the obstruction to $G_E$, which ranges over the open subgroups of $G_k$, to obtain slimness.
\end{proof}

\begin{corollary}[Failure for one generator]\label{cor-recon-one-generator-negative}
Let $F_0$ be finitely generated over $\Q$. For Haar-almost every $\sigma\in G_{F_0}$, put $K=\overline F_0^{\overline{\langle\sigma\rangle}}$. Then $\R(E)$ fails for every finite extension $E/K$. If $F_0$ is a number field, these fields $E$ are nevertheless Kummer-faithful almost surely.
\end{corollary}
\begin{proof}
Fix a prime $\ell$. The algebraic closure of $\Q$ in $F_0$ is a number field, so the image of $\chi_\ell:G_{F_0}\to\Z_\ell^\times$ is open. Its torsion subgroup is finite and has Haar measure zero. Thus almost every $\sigma$ has infinite order, and $H=\overline{\langle\sigma\rangle}$ is infinite procyclic. Every open subgroup of $H$ is again infinite procyclic and has nontrivial centre. Since $G_K=H$, Proposition~\ref{prop-recon-central-obstruction} proves failure of $\R(E)$ for all finite $E/K$ simultaneously. This conclusion requires only the one full-measure condition on $\sigma$; no further intersection over extensions is needed. When $F_0$ is a number field, intersect with the full-measure set in Asayama's Theorem~1.4 \cite{Asayama}. His Remark~1.6 already distinguishes Kummer-faithfulness from slimness; the structural comparison above turns the nontrivial centre into an explicit obstruction to reconstruction.
\end{proof}

The characteristic-zero restriction matters to the obstruction: over $\mathbf F_q$ the central Frobenius point function $a\mapsto a^q$ is induced by the polynomial $T^q$. Centrality also matters, since a noncentral element need not act equivariantly on a finite $G_k$-set.

For instance a map from the split torus $\mathbf G_m^r$ to $\mathbf G_m$ supplied by reconstruction has point function $c\prod_i t_i^{m_i}$. This follows directly from the units of the Laurent polynomial ring. In dimension one a pinned map fixing $1$ is thus $t\mapsto t^m$, including the constant map $m=0$. For $e\ge2$ independent generators the conclusion for all finite extensions of their joint fixed field follows also by algebraic descent (Corollary~\ref{cor-recon-subfields}).

\begin{theorem}[Finitely generated sampling fields]\label{thm-recon-finitely-generated}
Let $F_0$ be any finitely generated field over $\Q$ and let $e\ge2$. For Haar-almost every tuple in $G_{F_0}^e$, its common fixed field $K\subset\overline F_0$ and every finite extension $E/K$ are Kummer-faithful and satisfy $\R(E)$. Moreover the elements of $E^\times$ satisfying \eqref{eq-recon-oneclass} are exactly its elements of infinite order; for each such $a$, the equality $\kappa_E(b)=\alpha\kappa_E(a)$ implies $b=a^\alpha$ with $\alpha\in\Z$.
\end{theorem}
\begin{proof}
We detail the changes to the arithmetic argument when the transcendence degree of $F_0$ is positive. For a finite extension $F/F_0$, its constant field $C$, the algebraic closure of $\Q$ in $F$, is a number field: the constants have bounded degree by taking a transcendence basis and comparing with the resulting finite extension of a rational function field. Take an integral normal projective model $Y$ of $F/C$. Its global functions are $C$. The divisor sequence makes $F^\times/C^\times$ a subgroup of the free abelian group of prime divisors on $Y$, hence free abelian. The ideal-valuation sequence and Dirichlet's unit theorem likewise make $C^\times/\mu(C)$ free: its quotient by the free group of units modulo torsion is a subgroup of the free abelian group of fractional ideals, and this extension splits. Thus
\[
                        F^\times/\mu(F)\quad\text{is free abelian.}
\]
Indeed, it extends the free quotient $F^\times/C^\times$ by $C^\times/\mu(C)$. This assertion is made over the finite model $F$, before taking its large fixed-field extension.

The finitely generated lattice spanned by a finite set of elements modulo torsion uses only finitely many coordinates of a free basis. Its saturation differs from it by finite index. It follows that the independent classes used in Propositions~\ref{prop-recon-separation} and~\ref{prop-recon-powerseparation} remain independent modulo all sufficiently large primes. It also follows that a nontorsion $a$ gives a nonzero rational $\ell$-adic Kummer class over $F$ at \emph{every} prime $\ell$, as used in Lemma~\ref{lem-recon-two-commutator}. The cyclotomic character has open image since $F\cap\Q(\mu_\infty)\subset C$. The disjointness of cyclotomic layers used in those propositions follows by discarding the primes of a conductor for $C\cap\Q(\mu_\infty)$. In fact, $F$ is regular over $C$, and the unseen tail of cyclotomic fields is disjoint from $C$ and therefore also from $F$. When $F/F_0$ is normal, $F(\mu_\ell)/F_0$ has product group $\operatorname{Gal}(F/F_0)\times\mathbf F_\ell^\times$ for these primes, by comparing degrees. The radical fields built from all conjugates are normal over $F_0$. The commutator-group induction for joint disjointness, and the conditional distributions of the powered translations, now apply unchanged with this finite group and base. The algebraic closure of a finitely generated field of characteristic zero is countable. Thus the countable intersection still gives both separation and infinite order over the subgroups generated by two powers. For $e>2$ use the compositum with the field fixed by the first pair as in Theorem~\ref{thm-recon-two-line}.

It remains to justify Kummer injectivity and reconstruction over all the random fields just obtained. Jarden's roots-of-unity theorem, as recalled in \cite[Theorem 3.1(2-ii)]{AT}, gives finiteness of $\mu(E)$ simultaneously for every finite $E/K$. A torsion element infinitely divisible in $E^\times$ would have roots of all orders in this same finite torsion group, and hence is one. A nontorsion element cannot be infinitely divisible because its class has infinite $\ell$-adic order by the powered commutator computation. This proves $\bigcap_n(E^\times)^n=\{1\}$ for all $E/K$ at once. Jarden--Petersen \cite[Theorem 1.3(ii); author version, Theorem C(b)]{JP} prove that also $\bigcap_n n A(E)=0$ for every abelian variety $A/E$, with precisely this finite-extension quantifier and $e\ge2$. The equivalence in \cite[Proposition 3.3]{AT} now proves Kummer-faithfulness. The integral-scalar calculation in Theorem~\ref{thm-recon-two-line} therefore gives the claimed equality $b=a^m$ over $E$ itself. Apply Theorem~\ref{thm-recon-oneclass} with $a=2$.
\end{proof}
Asayama's Conjecture 1.3 \cite{Asayama} includes one generator; the theorem proves its range $e\ge2$. Asayama's Theorem 1.4 covers number-field sampling bases for every $e$. Asayama--Taguchi's Theorem 5.3 over an arbitrary finitely generated sampling field concerns elements of the common fixed field itself. Their Theorem 4.1 on freeness treats finite extensions of its largest normal subfield. Here the powered automorphisms allow both the element and its scalar relation to be defined over a finite extension of the common fixed field.
\section{Scalar point functions and the Albanese}
A field may be tested by scalar functions on all of the multiplicative group. This extends the criterion of Theorem~\ref{thm-recon-oneclass} to a Kummer-faithful field in which no element satisfying \eqref{eq-recon-oneclass} has been specified.

\begin{theorem}[Scalar point functions]\label{thm-recon-scalarbridge}
Let $k$ be Kummer-faithful of characteristic zero. Suppose that for every finite $E/k$ and $G_E$-equivariant function $h:\overline k^\times\to\overline k^\times$ the following implication holds:
\[
 \left.\begin{array}{l}
 \alpha\in\widehat\Z,\\
 \kappa_L(h(t))=\alpha\kappa_L(t)\quad(t\in L^\times,\ L/E\text{ finite})
 \end{array}\right\}\quad\Longrightarrow\quad\alpha\in\Z.
\]
Then $\R(E)$ holds for every finite $E/k$. Under \eqref{eq-recon-oneclass} the implication holds, and $h(t)=t^\alpha$.
\end{theorem}
\begin{proof}
Use the curve trace in Lemma~\ref{lem-recon-whole-residues}. After a fixed finite extension $E/k$, there is an open $U$ of the multiplicative group on which the trace has the form $\beta-r\kappa(t)$ and its evaluations are classes of elements $y(t)$ in their respective fields of definition. Choose $t_0\in U(E)$. For $t\in L^\times$, $L/E$ finite, write $t=uv$ with $ut_0,vt_0\in U(L)$. This excludes only finitely many choices of $u\in L^\times$. The element
\[
                 y(ut_0)y(vt_0)/y(t_0)^2
\]
has Kummer class $-r\kappa_L(t)$. It is unique by Kummer-faithfulness, hence independent of the factorization and compatible with further field extension and Galois conjugation. These elements define a single $G_E$-equivariant function on $\overline k^\times$. The hypothesis makes $r$ integral. The transverse-curve and compactification arguments of Lemma~\ref{lem-recon-whole-residues} and Theorem~\ref{thm-recon-oneclass} now complete the proof. If \eqref{eq-recon-oneclass} holds, evaluate the displayed hypothesis at $a$, using norm transfer for $E$, then apply injectivity to $h(t)t^{-\alpha}$ over each finite $L$. 
\end{proof}

The same point functions carry more information when the source has a nontrivial Albanese. For a semiabelian variety $G$, write $TG=\varprojlim_nG[n](\overline k)$. The generalized Albanese $j:X\to G$ of a smooth geometrically integral pointed quasi-projective variety is universal for pointed maps to semiabelian varieties. Its image generates $G$. In characteristic zero the tame and full geometric fundamental groups agree. With a smooth projective compactification, Spie\ss--Szamuely's Proposition~4.3 gives a surjection from the geometric abelianized fundamental group onto $TG$ with finite kernel \cite{SS}. Hence
\begin{equation}\label{eq-recon-albcomparison}
        H^1(X_{\overline k},\widehat\Z(1))=
          \operatorname{Hom}_{\rm cts}(TG,\widehat\Z(1)).
\end{equation}
The following argument extends Carlson--Stix's use of the generalized Jacobian for curves \cite[Proposition 3.14]{CS}.
\begin{lemma}[Kummer restriction and abelian weights]\label{lem-recon-kummerrestriction}
Suppose every finite extension of a characteristic-zero field $k$ is Kummer-faithful. For finite $L/E/k$, restriction on $H^1(-,\widehat\Z(1))$ is injective. For any abelian variety $A/E$,
\[
 \Hom_{G_E}(TA,\widehat\Z(1))=0.
\]
\end{lemma}

\begin{proof}
For every prime $\ell$, a nonzero invariant vector in $T_\ell\mathbf G_m$ would give a nonzero divisible $\ell$-primary torsion subgroup of $E^\times$. It is divisible by every integer, since multiplication by primes other than $\ell$ is invertible. This contradicts Kummer-faithfulness. The same argument gives $(T_\ell A^\vee)^{G_E}=0$. Perfect Weil pairing identifies this last module with $\Hom_{G_E}(T_\ell A,\Z_\ell(1))$, proving the second assertion.

For restriction, replace $L$ by its finite Galois closure. A continuous cocycle which becomes a coboundary on $G_L$ may be modified to vanish there. If $c|_{G_L}=0$, normality and the cocycle identity imply $u c(g)=c(g)$ for every $u\in G_L$, $g\in G_E$. Hence $c(g)\in\widehat\Z(1)^{G_L}=0$. This proves the first assertion. It does not assert injectivity of finite-level Kummer restriction.
\end{proof}

\begin{lemma}[Extending the point function]\label{lem-recon-albpointfunction}
Under the hypotheses of Lemma~\ref{lem-recon-kummerrestriction}, let $X/k$ be smooth geometrically connected and quasi-projective with $x_0\in X(k)$, and let $j:X\to G$ be its generalized Albanese based at $x_0$. For a pinned relative morphism $\varphi:X_{\et}\to(\mathbf G_m)_{\et}$, put $c=\varphi(x_0)$ and $b(x)=\varphi(x)/c$. There are a $G_k$-equivariant homomorphism $\beta:TG\to\widehat\Z(1)$ and a unique $G_k$-equivariant group homomorphism
\[
 h:G(\overline k)\longrightarrow\overline k^\times
\]
with $h(j(x))=b(x)$. For every finite $E/k$ and $t\in G(E)$ they satisfy
\[
 \kappa_E(h(t))=\beta_*\kappa_{G,E}(t). \tag{\thesection.2}\label{eq-recon-albpointkummer}
\]
\end{lemma}

\begin{proof}
Pull back the universal Kummer system of $\mathbf G_m$, and subtract the constant class $\kappa(c)$. Its value at $x_0$ is zero. The geometric class factors through $TG$ by \eqref{eq-recon-albcomparison}. The base-point splitting of the arithmetic fundamental group, or the Hochschild--Serre edge sequence with evaluation at $x_0$, gives a unique $G_k$-equivariant map $\beta$ and the identity
\[
 \kappa_E(b(x))=\beta_*\kappa_{G,E}(j(x))
 \qquad(x\in X(E)). \tag{\thesection.3}\label{eq-recon-sourcepointkummer}
\]
All coefficient sheaves are identified by the structural isomorphism over $k_{\et}$.

The set $j(X(\overline k))$ generates $G(\overline k)$ as an abstract group. Its differences generate $G$ algebraically by the universal property. A sufficiently long sum of those differences is constructible and dense, so contains a nonempty open subset. A subgroup containing a nonempty open subset of a connected algebraic group contains every point, by intersecting that open subset with its translates.

If $\sum_i n_i j(x_i)=0$, choose a finite extension $L/k$ containing all $x_i$. Equation~\eqref{eq-recon-sourcepointkummer} gives
\[
 \kappa_L\!\left(\prod_i b(x_i)^{n_i}\right)=0.
\]
Kummer-faithfulness of $L$ makes the product equal to one. Thus the proposed values define a unique homomorphism $h$ on $G(\overline k)$. It is Galois-equivariant, and so takes $G(E)$ into $E^\times$ for every finite $E/k$.

For $t\in G(E)$ choose an expression in the generators over some finite $L/E$. Equation~\eqref{eq-recon-sourcepointkummer} proves \eqref{eq-recon-albpointkummer} after restriction to $L$. Lemma~\ref{lem-recon-kummerrestriction} descends it to $E$. We have not assumed that $X(E)$ generates $G(E)$.
\end{proof}
\section{Geometric inputs and extension from the generic fibre}

This section records the precise geometric results used in the argument. They hold independently of the field reconstruction hypothesis.

A \emph{normal quasi-section} of $X\to S$ is a map $q:W\to X$ such that $W$ is normal and $W\to S$ is quasi-finite, with every irreducible component of $W$ dominant over an irreducible component of $S$. The source has \emph{enough normal quasi-sections} if every point closed in a fibre over $S$ lies in the image of one. In the following four statements we work in the relative category of coherent étale topoi of the noetherian finite-type schemes under consideration. All morphisms and all pullbacks obey the specified structural isomorphism. Statements and proofs are in \cite[\S\S2,5,6]{CS}; the site and descent results originate in \cite{CHW}.

\begin{enumerate}[label=(G\arabic*),leftmargin=*]
\item\label{G1} A chivalrous morphism is fibrewise pinned. A fibrewise pinned morphism remains so after restriction along a quasi-compact separated \'etale object of the target. For every geometric morphism here, inverse images of these objects are represented by quasi-compact separated \'etale schemes. See \cite[Remarks 2.1, 5.3 and Recollection 2.3]{CS} and \cite[Theorem A.8 and Corollary A.9]{CHW}.
\item\label{G2} If $W$ is normal and quasi-finite over a noetherian base $S$, its component function fields are perfect, and $Y$ is of finite type over $S$, then every fibrewise pinned morphism $W_{\et}\to Y_{\et}$ over the base is induced by a unique scheme morphism. See \cite[Corollary 5.7]{CS}.
\item\label{G3} A componentwise universally open finite-type scheme over a noetherian Nagata geometrically unibranch base has a finite normalization; that normalization and its quasi-compact \'etale opens are componentwise universally open and have enough normal quasi-sections. See \cite[Propositions 6.4 and 6.8]{CS}.
\item\label{G4} If $S$ is quasi-compact and quasi-separated, $X,Y$ are of finite presentation over $S$, and $X$ is reduced, then scheme maps $X\to Y$ are distinguished by their relative \'etale-topos maps. Relative pinned or fibrewise pinned Hom-groupoids in the noetherian setting here have no nonidentity automorphisms. See \cite[Lemma 5.4, Remark 2.2 and \S5]{CS}.
\end{enumerate}

For the normal quasi-sections in our application of \ref{G2}, the generic fibres of $W$ are finite extensions of perfect fields. A pinned topos point gives a scheme point there. Its graph extends across codimension one because a valuation ring admits no proper local overring in its fraction field dominating it, and normality then extends affine coordinates across the remaining codimension-two set. That proof does not assume reconstruction of arbitrary positive-dimensional varieties over the function field. This is the reason \ref{G2} can be used without circularity here.

\begin{proposition}\label{prop-recon-extend}
Assume the hypotheses on $S$ in Theorem~\ref{thm-recon-relative}. Let $X$ be normal, componentwise universally open and of finite type over $S$, and let $Y$ be any finite-type $S$-scheme. Every fibrewise pinned geometric morphism
\[
 \varphi:X_{\et}\longrightarrow Y_{\et}
\]
over $S_{\et}$ determines a unique scheme map $f:X\to Y$ whose restriction along every normal quasi-section $q:W\to X$ induces $\varphi q_{\et}$.
\end{proposition}

\begin{proof}
Let $S_0$ be the disjoint union of the generic points of $S$. A subscript $0$ denotes its pullback. Pullback of \'etale topoi along a point agrees with taking the fibre \cite[Lemma 2.9]{CHW}. Since $X_0$ is normal and each $k(\eta)$ satisfies $\R$, the fibrewise pinned map $\varphi_0$ is induced by a unique $S_0$-morphism $f_0:X_0\to Y_0$.

For a normal quasi-section $q:W\to X$, input~\ref{G2} gives a unique map $f_q:W\to Y$ inducing $\varphi q_{\et}$. Its component function fields have characteristic zero, since the components dominate components of $S$. On the generic fibre, faithfulness of scheme maps, or \ref{G4}, gives
\[
 f_q|_{W_0}=f_0q_0. \tag{\thesection.1}\label{eq-recon-qs}
\]

First assume $S$ and $Y$ affine. We may work component by component on the normal source $X$, so suppose it integral. Each component dominates a component of $S$, and $X_0$ is schematically dense in $X$. Let $\Gamma$ be the reduced closure of the graph of $f_0$ in $X\times_S Y$. Its projection $\pi:\Gamma\to X$ is birational. For every quasi-section, the map $(q,f_q):W\to X\times_S Y$ lands in $\Gamma$: this holds on the dense generic fibre by \eqref{eq-recon-qs}, hence on $W$. Thus the image of $\pi$ contains every fibrewise closed point of $X$ by \ref{G3}.

The image of $\pi$ is constructible. Its complement, if nonempty, meets a fibre in a nonempty constructible subset of a scheme of finite type over a field. Such a subset contains a closed point of that fibre, a contradiction. Hence $\pi$ is surjective.

Let $x\in X$ have codimension one and choose $z\in\Gamma$ above it. Birationality gives local inclusions
\[
 \mathcal O_{X,x}\ \subseteq\ \mathcal O_{\Gamma,z}\ \subseteq\ K(X).
\]
The first is local. The normal noetherian local ring $\mathcal O_{X,x}$ is a discrete valuation ring. If an element of the larger local ring had negative valuation, its inverse would belong to the maximal ideal of $\mathcal O_{X,x}$ and hence to the maximal ideal of $\mathcal O_{\Gamma,z}$, which is impossible for an inverse of an element of that ring. The local rings are therefore equal.

Every affine coordinate of $Y$ pulled back by $f_0$ is consequently regular at every codimension-one point of $X$. On a normal noetherian integral scheme, a rational function regular at all codimension-one points is regular on every affine open. The coordinate functions give $f:X\to Y$. The relations defining $Y$ hold because they hold on the dense generic fibre. The maps $fq$ and $f_q$ agree by \eqref{eq-recon-qs} and separatedness of the affine target. Uniqueness follows in the same way.

For arbitrary $S,Y$, cover the base by affine opens and the target over each such open by affine opens $V_i$. Put $U_i=\varphi^*V_i$, a Zariski open of $X$. These opens cover $X$, and the preceding argument constructs $f_i:U_i\to V_i$.

On $U_i\cap U_j$, the maps $f_i,f_j$ agree with $\varphi$ at every fibrewise closed point: choose a normal quasi-section through that point and use their defining property. It follows that $f_i$ maps the intersection into $V_i\cap V_j$, and likewise for $f_j$. Indeed, a nonempty inverse image of the closed complement would meet some fibre in a nonempty closed subset, hence would contain a fibrewise closed point. The target $V_i\cap V_j$ is separated over the relevant affine base, since it is open in the affine scheme $V_i$. Equality on the dense generic fibre now gives equality on $U_i\cap U_j$. Thus the $f_i$ glue to $f$.

Its required property on quasi-sections holds locally on their sources, so holds globally. For uniqueness, any two candidate maps agree on all fibrewise closed points by \ref{G4} applied to the quasi-sections. They therefore have the same inverse images of affine target opens; on each such open they agree on the schematically dense generic fibre and hence agree. This proves uniqueness without imposing separatedness on $Y$.
\end{proof}

\section{Recovering the topos morphism and descent}

We now check that the map constructed above induces the whole geometric morphism. We will use the following elementary fact to detect a comparison of \'etale objects on sufficiently many fibres.

\begin{lemma}\label{lem-recon-constructible}
Let $X$ be noetherian, and let $a:U\to V$ be a morphism between quasi-compact separated \'etale $X$-schemes. The set of points $x\in X$ where $a$ fails to give a bijection on the geometric fibre is constructible. If this set is empty, $a$ is an isomorphism.
\end{lemma}

\begin{proof}
The morphism $a$ is \'etale. Its image is open in $V$, so the points where a geometric fibre is not surjective form the image in $X$ of the closed complement $V\setminus a(U)$. The points where a geometric fibre is not injective form the image in $X$ of
\[
 (U\times_V U)\setminus\Delta_U.
\]
The diagonal is open and closed, since $a$ is separated and \'etale. Both displayed sources are of finite type over the noetherian scheme $X$. Chevalley's theorem makes their images constructible, and their union is the required set. If it is empty, $a$ is surjective and universally injective. An \'etale universally injective map is an open immersion; surjectivity makes it an isomorphism.
\end{proof}

\begin{remark}\label{rem-recon-nonclosed}
The exceptional set need not be closed. For $X=\mathbb A^1_k$, let $U=X$, let $V=X\amalg D(t)$, where $D(t)$ is the complement of the origin, and embed $U$ as the first summand. The geometric fibre map is bijective at the origin and fails to be surjective everywhere else. Thus its exceptional set is $D(t)$. Constructibility, which is all that is needed below, replaces the closedness assertion in the proof of \cite[Proposition 6.16]{CS}.
\end{remark}

\begin{lemma}\label{lem-recon-topos}
In Proposition~\ref{prop-recon-extend}, the map $f$ satisfies $f_{\et}\simeq\varphi$ over $S_{\et}$.
\end{lemma}

\begin{proof}
The assertion is local on the target and source through corresponding Zariski open subtopoi. We may assume $S,Y$ affine. For every quasi-compact separated \'etale $V\to Y$, put $U=\varphi^*V$. The induced map $\varphi_V:U_{\et}\to V_{\et}$ is fibrewise pinned by \ref{G1}. The source $U$ is normal and componentwise universally open, so Proposition~\ref{prop-recon-extend} gives a scheme map $f_V:U\to V$ agreeing with $\varphi_V$ on normal quasi-sections.

The two maps $U\to Y$, given by $f$ after $U\to X$ and by $f_V$ after $V\to Y$, agree on the generic fibre by reconstruction over the fields $k(\eta)$. Since $Y$ is separated and that fibre is schematically dense, the maps agree. Hence there is a natural candidate
\[
 \gamma_V:U\longrightarrow X\times_Y V. \tag{\thesection.1}\label{eq-recon-gamma}
\]
It is a morphism of \'etale $X$-schemes.

For every normal quasi-section $q:W\to X$, the equality $(fq)_{\et}\simeq\varphi q_{\et}$ identifies their inverse images of $V$:
\[
 W\times_X U\simeq W\times_Y V. \tag{\thesection.2}\label{eq-recon-pullback}
\]
The map to $U$ from the left side is again a normal quasi-section. Its maps to $V$ coming from $f_V$ and from \eqref{eq-recon-pullback} induce the same relative topos morphism; input~\ref{G4} makes them equal. Consequently \eqref{eq-recon-pullback} is precisely the base change of $\gamma_V$.

Enough quasi-sections show that $\gamma_V$ is an isomorphism on every geometric fibre above a fibrewise closed point of $X\to S$. By Lemma~\ref{lem-recon-constructible}, the exceptional set is constructible. If it were nonempty, its intersection with an appropriate fibre of $X\to S$ would contain a closed point. This contradicts the preceding paragraph. The same lemma therefore makes $\gamma_V$ an isomorphism.

For a morphism $V\to V'$ of such target objects, the two resulting maps $U\to V'$ agree after restriction to every normal quasi-section, by the same argument and \ref{G4}. Their equalizer is closed because $V'$ is separated over the affine base. It contains all fibrewise closed points, hence is all of the reduced scheme $U$. Thus the maps $\gamma_V$ commute with morphisms in the site. They also commute with the objects pulled back from $S$, because the structural isomorphism has been kept throughout. They define a natural isomorphism $\varphi^*\simeq f^*$ on a basis of the \'etale site, hence on all \'etale sheaves. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-relative}]
First let the source be normal. Proposition~\ref{prop-recon-extend} and Lemma~\ref{lem-recon-topos} give the unique scheme map inducing any fibrewise pinned morphism. Faithfulness and the absence of nontrivial automorphisms of these morphisms are \ref{G4}.

For a general source, put $A=X^{\awn}$ and $N=X^\nu$, the normalization. Since all generic characteristics are zero, $A\to X$ is finite and birational, and $N\to X$ factors through $A$. These facts and the identification of localization by universal homeomorphisms are \cite[Lemma 6.10 and Proposition 6.11]{CS}. The scheme $N$ is finite over $X$, normal, and componentwise universally open by \ref{G3}.

Given a fibrewise pinned $\varphi:A_{\et}\to Y_{\et}$, pull it back to $N$. Since $N\to A$ is finite, its restriction to every fibre sends closed points to closed points, so the composite is fibrewise pinned. The normal-source case gives $g:N\to Y$. Let $W=(N\times_A N)_{\mathrm{red}}$. The two maps $W\to Y$ induced by $g$ have equal relative \'etale-topos maps, because both come from $\varphi$. Input~\ref{G4} applies to the reduced finite-type scheme $W$ and makes these maps equal. Pulling back then gives equality of the two maps $W^{\awn}\to Y$. This argument does not require $W^{\awn}$ to be of finite type: $W$ may have vertical components of positive characteristic.

The functor $T\mapsto\Hom_S(T^{\awn},Y)$ is an $h$-sheaf, and the \'etale topos satisfies $h$-descent; these are the descent inputs of \cite[Theorem 4.1 and Proposition 4.8]{CHW}. Since $N\to A$ is finite surjective, they descend $g$ to a unique $f:A\to Y$ and descend the equality $g_{\et}\simeq\varphi|_N$ to $f_{\et}\simeq\varphi$. Every such $S$-morphism is of finite type and has constructible images by Chevalley's theorem. Thus every fibrewise pinned map here is chivalrous, proving both equivalences in \eqref{eq-recon-main}. The final assertion follows from the localization equivalence in \cite[Proposition 6.11]{CS}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-recon-normal}]
Normality and generic characteristic zero give $X^{\awn}=X$ by \cite[Lemma 6.10]{CS}. Apply Theorem~\ref{thm-recon-relative}. A topos equivalence and its inverse give scheme maps whose composites are identities by faithfulness, proving the assertion about isomorphisms.
\end{proof}

\section{What is still required over core-free fields}

The relative theorem leaves a field-theoretic reconstruction problem. Two features of that problem are distinct, even though both concern closed subgroups of absolute Galois groups.

\subsection{The rank-two wild test}

Fix a prime $p$, a number field $D$ with a chosen $p$-adic place, and let $M$ be its completion. Fix an algebraic closure $\Omega$ of $D$ and a prolongation of the place, identifying $G_M$ with its decomposition subgroup in $G_D$. Let $P$ be wild inertia, and let $P_0=P\cap\ker\chi_p$, where $\chi_p$ is the $p$-adic cyclotomic character. Consider a closed subgroup $H\subset P_0$ which is a free pro-$p$ group of rank two and is core-free in every open local group containing it. The associated test field is $K=\Omega^H$. It is algebraic over the henselization of $D$ at the chosen place and hence henselian. Wild inertia fixes the prime-to-$p$ roots of unity, and $\ker\chi_p$ fixes the $p$-power roots of unity, so $\mu_\infty\subset K$.

Here \emph{core-free} means that the largest closed normal subgroup of the ambient group contained in $H$ is trivial. A group is \emph{slim} if the centre of every open subgroup is trivial. The residual field test requires slimness as well. Slimness rules out a nontrivial centre in any open subgroup; core-freeness rules out a nontrivial normal core for an arithmetic descent argument. Neither condition establishes $\R(K)$.

There is a particularly concrete limitation on an attempt to reuse normal-subgroup arguments. If $H$ is normal in a local group $G$, conjugation gives an action of $G/H$ on $H$-cohomology. If $H$ is not normal, an element $g\in G$ instead transports cohomology of $H$ to cohomology of $gHg^{-1}$. The expression
\[
 c(ghg^{-1})\qquad(h\in H)
\]
for a cocycle defined only on $H$ is not even defined unless $g$ normalizes $H$. Passing from $H$ to its normal closure changes the fixed field in the wrong direction for a descent argument; passing to its core gives the trivial group in this test.

The free-group structure does give
\[
 H^1(H,\Fp)\simeq\Fp^2,
 \qquad H^2(H,\Fp)=0. \tag{\thesection.1}\label{eq-recon-freecoho}
\]
The first equality follows from $H^{\mathrm{ab}}\simeq\Z_p^2$. For the second, a continuous central extension of $H$ by $\Fp$ is a pro-$p$ group, and the universal lifting property of a free pro-$p$ group splits its epimorphism to $H$. These are statements about a group and its abelian torsors. They do not say that every point-preserving morphism of \'etale topoi is algebraic. In particular, vanishing of $H^2$ is not a replacement for a conjugation action which is absent.

The field $K$ is not Hilbertian. Indeed, every finite extension of $K$ has $p$-power degree because its absolute Galois group is pro-$p$. Choose a prime $\ell\ne p$. The polynomial $Z^\ell-T$ is separable and irreducible over $K(T)$; if $K$ were Hilbertian, it would have an irreducible specialization of degree $\ell$ over $K$, a contradiction. Thus an argument that detects all arithmetic finite quotients by Hilbert specialization cannot be transferred to this field with its hypotheses unchanged.

\begin{question}\label{q-recon-wild}
For the fields $K=\Omega^H$ just described, does every pinned relative \'etale-topos morphism from a smooth connected affine $K$-scheme with a $K$-point to $\mathbf G_{m,K}$ have a point function induced by a regular unit, also after every finite extension of $K$?
\end{question}

This is the point-function problem in the Carlson--Haine--Wolf reconstruction criterion \cite[Theorem 4.18(5)]{CHW}. For an arbitrary specified subgroup it remains open. Theorems~\ref{thm-recon-wildreconstruction}, \ref{thm-recon-radicalgeneric}
and~\ref{thm-recon-generalsubspace} settle the stated conditional Haar-full
families in wild cyclotomic inertia. The relative equivalence \eqref{eq-recon-main} takes field reconstruction as an input.

The following elementary example explains why replacing a pinned morphism by its most accessible point data does not settle the remaining question. The \'etale-open topology on $X(E)$ is the ordinary topology generated by images $V(E)\to X(E)$ of \'etale morphisms. It is not the \'etale site; see \cite[Remark 1.1]{JTWY}.

\begin{lemma}[Pointwise Kummer data and continuity]\label{lem-recon-pointdata}
Let $(K,v)$ be a nontrivially henselian valued field of characteristic zero containing $\mu_\infty$. There is a $G_K$-equivariant permutation $h$ of $\overline K^\times$ which is not induced by a regular map $\mathbf G_{m,K}\to\mathbf G_{m,K}$ and has the following properties. For every finite extension $E/K$, it preserves $E^\times$, is a homeomorphism for both the valuation and \'etale-open topologies, and satisfies
\[
 v(h(x))=v(x),\qquad h(x)/x\in(E^\times)^n
 \quad(x\in E^\times,\ n\ge1).
\]
Thus the Kummer classes of its coordinate values agree with those of the identity at every finite level.
\end{lemma}
\begin{proof}
Extend $v$ uniquely to $\overline K$. Choose $r\in v(K^\times)$ greater than both $0$ and $v(2)$, and put
\[
 B_+=\{x:v(x-1)>r\},\qquad B_-=\{x:v(x+1)>r\}.
\]
These disjoint clopen balls avoid zero and are exchanged by negation. Set $h(x)=-x$ on their union and $h(x)=x$ elsewhere. The unique valuation extension is $G_K$-invariant, so $h$ is equivariant, preserves every $E^\times$, and is an involutive valuation homeomorphism. It preserves valuations. Its ratio to $x$ is $1$ or $-1$, both $n$th powers in $K$ because $\mu_{2n}\subset K$.

If $E$ is not separably closed, its \'etale-open topology equals its henselian valuation topology by \cite[Corollary 6.13, p.~4055]{JTWY}. If $E$ is separably closed, that topology on $\mathbf G_m(E)$ is cofinite, so every permutation is a homeomorphism. Finally the complement of the two balls contains infinitely many elements of $K^\times$ (take positive powers of an element of positive value). A regular map agreeing with the identity there would agree with it everywhere. This contradicts $h(1)=-1$.
\end{proof}

The rank-two wild test has value group $\Q$ and residue field $\overline{\Fp}$: it contains the maximal tame extension and the $p$-power cyclotomic tower, whose ramification denominators together give every rational value. Kummer theory and \eqref{eq-recon-freecoho} give $K^\times/(K^\times)^p\ne0$. For these fields one can rule out a lift of the preceding point permutation by one specific translated torsor.

\begin{lemma}[A translated torsor prevents the lift]\label{lem-recon-translated}
Keep the construction of $h$ in Lemma~\ref{lem-recon-pointdata}. Suppose in addition that $v(K^\times)=\Q$, the residue field is algebraically closed of characteristic $p$, and $K^\times/(K^\times)^p\ne0$. There is $b\in K^\times\setminus(B_+\cup B_-)$ such that the $\mu_p$-torsor
\[
 Z^p=T-b\quad\hbox{over }\mathbf G_{m,K}\setminus\{b\}
\]
has no pullback $\mu_p$-torsor on the source open whose fibres agree with evaluation along $h$. In particular, $h$ is not induced by a pinned relative geometric endomorphism of $\mathbf G_{m,K,\et}$.
\end{lemma}
\begin{proof}
Write $\kappa:K^\times\to W=K^\times/(K^\times)^p$ additively. Choose a nonzero class, represented by a unit $q$ whose residue differs from both $1$ and $-1$. Such a representative exists: multiply first by a $p$th power to make its value zero, using divisibility of the value group, and then by a unit $p$th power to change its residue. Put
\[
 b=\frac{q+1}{q-1}.
\]
Since $-1$ is a $p$th power, $q\ne-1$, so $b\ne0$. We have $b\ne\pm1$ and
$v(b-1)=v(b+1)=v(2)<r$. Thus $h(b)=b$, whereas $h(1)=-1$, and
\[
 \frac{h(1)-b}{1-b}=q. \tag{\thesection.2}\label{eq-recon-legacy-5-2}
\]

Suppose a geometric morphism inducing $h$ existed. Its inverse image of the punctured target is the source open $U=\mathbf G_m\setminus\{b\}$. A relative geometric morphism preserves the constant group $\mu_p$ and its torsors. Since $\operatorname{Pic}(U)=0$, any putative pullback torsor is represented by
$A T^m(T-b)^n$, for $A\in K^\times$ and $m,n\in\Z$. Relative point evaluation would give
\[
 \kappa(h(t)-b)=\kappa(A)+m\kappa(t)+n\kappa(t-b)
 \quad(t\in K^\times\setminus\{b\}). \tag{\thesection.3}\label{eq-recon-legacy-5-3}
\]

Every class of $W$ has representatives of arbitrarily large value, by multiplication by $p$th powers. Moreover $1+\epsilon$ is a $p$th power whenever $v(\epsilon)>2v(p)$, by Hensel's lemma. For $t$ sufficiently close to zero we have $h(t)=t$ and $\kappa(t-b)=\kappa(-b)$. Varying $\kappa(t)$ through $W$ in \eqref{eq-recon-legacy-5-3} forces $m=0$ modulo $p$. For $t=b+\delta$ sufficiently close to $b$, we again have $h(t)=t$; varying $\kappa(\delta)$ through $W$ then forces $n=1$ modulo $p$ and $\kappa(A)=0$. The pullback class is therefore forced to be $T-b$ itself. At $t=1$, equation \eqref{eq-recon-legacy-5-3} contradicts \eqref{eq-recon-legacy-5-2} and $\kappa(q)\ne0$.
\end{proof}

This is a failure of a specific candidate inverse-image functor on an actual finite \'etale cover. It does not establish algebraicity for an arbitrary pinned morphism over the rank-two field.

\section{A norm transfer for scalar point functions}

The following observation gives another way to pass from a base-field
scalar statement to all finite extensions. It does not require a
point function to be multiplicative or continuous. The Kummer coefficients
in the lemma are $R(1)$.

\begin{lemma}\label{lem-recon-normtransfer}
Let $E/k$ be finite of degree $d$, let $R=\widehat\Z$ or $\Z_p$, and
let $h:\overline k^\times\to\overline k^\times$ be $G_E$-equivariant.
Suppose that $\kappa_M(h(t))=\alpha\kappa_M(t)$ for every finite
$M/E$ and every $t\in M^\times$, where $\alpha\in R$. Then
\[
 H(t)=\prod_{g\in G_k/G_E}g h(g^{-1}t)
\]
is $G_k$-equivariant and satisfies
$\kappa_L(H(t))=d\alpha\kappa_L(t)$ for every finite $L/k$ and
$t\in L^\times$.
\end{lemma}
\begin{proof}
Replacing $g$ by $ge$, with $e\in G_E$, leaves its factor unchanged.
Left multiplication permutes the factors, proving equivariance. Fix
$t\in L^\times$ and decompose $G_k/G_E$ into $G_L$-orbits. The orbit
of $gG_E$ has stabilizer $G_L\cap gG_Eg^{-1}=G_M$, where
$M=L g(E)$. Its product is
$\operatorname{Norm}_{M/L}(g h(g^{-1}t))$. Apply the assumed relation
over $g^{-1}M/E$, conjugate it by $g$, and corestrict to $L$.
Compatibility of Kummer classes with field norms gives the orbit's
class as $[M:L]\alpha\kappa_L(t)$. The orbit sizes sum to $d$.
\end{proof}

For full Tate coefficients, if scalar rigidity over $k$ makes $d\alpha$
an integer, then $\alpha\in\Q\cap\widehat\Z=\Z$. Kummer-faithfulness
over finite extensions then recovers $h(t)=t^\alpha$. With $\Z_p$
coefficients the corresponding conclusion is only
$\alpha\in\Q\cap\Z_p$. We keep the independent power-pair argument
above, which proves a more explicit arithmetic separation statement.

\section{A henselian reconstruction criterion}

Fix an embedding $\overline\Q\hookrightarrow\overline{\Q}_p$.
In this and the next section, $\kappa_L$ denotes the rational
$p$-Kummer map to $H^1(G_L,\Q_p(1))$. The following criterion uses
torsion-only Kummer kernels, and does not assume Kummer-faithfulness.

\begin{theorem}\label{thm-recon-henseliancriterion}
Let $K\subset\overline\Q$ contain all roots of unity and be henselian
for the chosen nontrivial $p$-adic valuation. Suppose every finite
extension $E/K$ satisfies
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\ker(\kappa_E:E^\times\to H^1(G_E,\Q_p(1)))=\mu_\infty$;
\item if $b\in E^\times$ and $\alpha\in\Q_p$ satisfy
      $\kappa_E(b)=\alpha\kappa_E(p)$, then $\alpha\in\Q$.
\end{enumerate}
Then $\R(E)$ holds for every finite extension $E/K$.
\end{theorem}

For the rest of this section, assume the hypotheses of the criterion
and let $E/K$ be finite. We prove the criterion in several steps, including
the passage from analytic germs to rational functions. The only analytic topology used
is the chosen nonarchimedean topology. A norm polynomial records the
unordered list of function values in a finite fibre. Varying the projection
will force these lists to arise from one regular function.

\begin{lemma}\label{lem-recon-henseliancontinuity}
A pinned relative morphism $X_{\et}\to\mathbf A^1_{E,\et}$ induces a
$G_E$-equivariant function $f:X(\overline\Q)\to\overline\Q$, whose
restriction to $X(L)$ takes values in $L$ and is valuation-continuous
for every finite $L/E$. Its fibres over algebraic constants are
Zariski closed after adjoining those constants.
\end{lemma}
\begin{proof}
Actual point evaluation is \cite[Proposition 3.6]{CHW}. A geometric
morphism in this finite-type setting pulls back each representable
quasi-compact separated \'etale object to another such object, by
\cite[Theorem A.8 and Corollary A.9]{CHW}. Evaluating its fibres shows
that the inverse image of an \'etale image on $L$-points is again an
\'etale image. Thus $f$ is continuous for the \'etale-open topology.
The field $L$ is henselian and is not separably closed: condition (a)
makes $\kappa_L(p)$ nonzero. Corollary 6.13 of \cite{JTWY} identifies
its \'etale-open and valuation topologies. Finally the complement of
$f^{-1}(a)$ is the open subterminal obtained by pulling back
$\mathbf A^1\setminus\{a\}$.
\end{proof}

\begin{lemma}\label{lem-recon-rationalresidues}
Let $C/E$ be a smooth curve and $\xi\in H^1(C,\Z_p(1))$ a class
whose evaluation at every point over every finite extension is the
Kummer class of an actual field element. Every geometric boundary
residue of $\xi$ is rational. Consequently, on a principal open
$V\subset\mathbf A^n_E$, any such class can, after finite extension,
be written
\[
 \xi=\beta+\sum_j q_j\kappa(h_j),\qquad q_j\in\Q\cap\Z_p,
 \tag{$\ast$}\label{eq-recon-residueexpansion}
\]
where $h_j$ are the irreducible boundary equations and $\beta$ is an
arithmetic cohomology class.
\end{lemma}
\begin{proof}
Compactify $C$ smoothly and split its finite boundary by a finite
extension. Given a boundary point $q$, Riemann--Roch supplies a
function $T$ with its sole pole at $q$ and zeros at every other boundary
point. Delete zero, infinity and the branch values from its target.
The resulting finite \'etale map has source contained in $C$.
Corestrict $\xi$. Newly removed branch points have zero residues.
The residue at infinity is the original residue at $q$, because the
residue formula for corestriction uses residue-field degrees, which
are one here, and not ramification indices. The class therefore has
the form $\alpha\kappa(T)+\beta$, with $\alpha$ the negative of that
infinity residue. This follows first from the Kummer norm formula at
finite levels and then by passage to the inverse limit; a class with
zero geometric residues on the punctured projective line is arithmetic.

Choose $t_0,p^m t_0$ in the remaining open line, with $m>0$.
Evaluations of corestriction are norms of the actual fibre values.
Their ratio is an element $b$ of a finite extension with
$\kappa(b)=m\alpha\kappa(p)$. Condition (b) makes $\alpha$ rational.
This proves the curve assertion. A transverse smooth curve through a
smooth point of a higher-dimensional boundary divisor, avoiding the
other divisors, detects its residue with intersection multiplicity
one. Such curves and points are defined over finite extensions, so the
same argument applies there.

The coordinate ring of a principal open of affine space is a localization
of a polynomial UFD. Its geometric Picard group is zero and its units
modulo constants are freely generated by the $h_j$. The Kummer sequence
and Hochschild--Serre give \eqref{eq-recon-residueexpansion}, with residues as
coefficients. A rational point, after finite extension if needed,
identifies the remaining class as arithmetic.
\end{proof}

\begin{lemma}\label{lem-recon-powerdescent}
Let $F$ be algebraically closed of characteristic zero, $L/F(t_1,\ldots,t_n)$
finite algebraic, and $P(Z)\in L[Z]$ monic. Suppose that for every
$a\in F$ outside a finite set there is a positive integer $m_a$ such
that $P(a)^{m_a}\in F(t_1,\ldots,t_n)$. Then
$P\in F(t_1,\ldots,t_n)[Z]$.
\end{lemma}
\begin{proof}
Pass to a finite normal closure and fix a Galois automorphism $\sigma$.
The rational function $R=\sigma P/P$ has $R(a)\in\mu_\infty\subset F$
at every good constant. Choose an $F$-linear map $\lambda:L\to F$
with $\lambda(1)=1$. From $\sigma P(a)=R(a)P(a)$ we obtain
$R(a)=\lambda(\sigma P)(a)/\lambda(P)(a)$ whenever the denominator is
nonzero. The latter polynomial is monic, so this excludes only finitely
many constants. Infinitely many evaluations identify the two rational
functions, and hence $R\in F(Z)$. It is fixed by $\sigma$. If
$\sigma$ has order $e$, telescoping gives $R^e=1$. Thus $R$ is a
constant root of unity, and monicity gives $R=1$. Do this for every
$\sigma$.
\end{proof}

\begin{lemma}\label{lem-recon-normpolynomials}
Let $X/E$ be smooth integral affine and let $f$ be as in
Lemma~\ref{lem-recon-henseliancontinuity}. For every finite generically
\'etale map $g:X\to\mathbf A^n$ of degree $d$, there is a monic
$P_g(t,Z)\in\overline\Q(t)[Z]$ of degree $d$ such that, over every
good geometric fibre,
\[
 P_g(t,Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
\]
The coefficients are regular at every point of the finite \'etale locus.
\end{lemma}
\begin{proof}
Write $B$ for the finite \'etale locus. For a constant $a$, remove from
$B$ the finite-map image of the closed set $f^{-1}(a)$ and call the
result $U_a$. Pull back $\kappa(Z-a)$ and corestrict along $g$.
The resulting class $\xi_a$ on $U_a$ evaluates to the Kummer class
of the actual norm, up to the harmless fixed sign $(-1)^d$.

Choose a good $t_0$, split its fibre over a finite extension, and choose
$d+1$ distinct constants $a_i$ avoiding its actual values. For each
$a_i$, choose a principal open $V_i\subset U_{a_i}$ containing $t_0$.
Apply Lemma~\ref{lem-recon-rationalresidues} and clear denominators by a
positive integer $m_i$. Subtract evaluation at $t_0$. If
$N_i(t)=\prod_{g(x)=t}(a_i-f(x))$, condition (a) says
\[
 \left(\frac{N_i(t)}{N_i(t_0)}\right)^{m_i}
 \prod_j\left(\frac{h_j(t_0)}{h_j(t)}\right)^{m_iq_j}
 \in\mu_\infty.                                      \tag{$\dagger$}
\]
The finite \'etale branches near $t_0$ and
Lemma~\ref{lem-recon-henseliancontinuity} make this expression continuous.
The roots of unity are uniformly discrete in $\overline\Q_p$:
$|\zeta-1|_p\geq p^{-1/(p-1)}$ for $\zeta\ne1$. For prime-to-$p$
order this follows by reduction; for $p$-power order it is the usual
cyclotomic valuation formula. Thus \((\dagger)\) equals one on a
small neighbourhood of $t_0$.

Each $N_i$ there is the unique analytic branch of an equation
$N_i^{m_i}=R_i(t)$ through its nonzero initial value. All data lie in
a finite extension of $\Q_p$, and these germs are algebraic over
$\overline\Q(t)$. Interpolation in the $d+1$ values gives a monic
degree-$d$ polynomial $P(t,Z)$ with algebraic analytic coefficient
germs, matching the actual norm polynomial near $t_0$. For any other
algebraic $a$ outside the initial value set, repeat the argument after
finite extension. Compatibility of the actual point map makes the
germs agree after shrinking, and yields $P(t,a)^{m_a}\in\overline\Q(t)$.
All coefficient germs lie in one finite algebraic extension of this
rational function field. Lemma~\ref{lem-recon-powerdescent} gives
$P\in\overline\Q(t)[Z]$. Analytic identities used here are detected
on products of small rational-coordinate neighbourhoods: no density
of a finite extension of $E$ in $\mathbf C_p$ is assumed.

We now globalize the identity, so it is not merely a germ statement.
For each good $a$, the equality of germs and the rational boundary
expansion imply that $P(t,a)$ has exactly the geometric Kummer
coefficients of $\xi_a$ on a principal open containing $t_0$.
Their difference is arithmetic and its evaluation at $t_0$ is zero.
It is therefore zero. At every codimension-one point of $U_a$,
unramifiedness of $\xi_a$ forces the divisor order of $P(t,a)$ to be
zero. Normality makes $P(t,a)$ a unit on $U_a$. Restriction of $H^1$
to a dense open of a normal scheme is injective, by surjectivity on
fundamental groups, so $\xi_a=\kappa(P(t,a))$ throughout $U_a$.

For any good fibre $t$, use $d+1$ constants avoiding both its actual
values and those at $t_0$. Interpolation makes every coefficient of
$P$ regular at $t$. For all but finitely many algebraic $a$, the
ratio of its actual norm value to $P(t,a)$ is a root of unity, by (a).
Embed the finitely many coefficients in $\mathbf C$. The two monic
polynomials thus have equal absolute values on all but finitely many
algebraic constants. Density gives equality of their squared absolute
values everywhere. Regard this as an identity in $Z,\overline Z$;
the coefficient of $Z^j\overline Z^d$ recovers each coefficient of
the monic polynomial. The polynomials are equal. This complex argument
compares two finite polynomials and uses no complex continuation or
condition on complex conjugation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-henseliancriterion}]
By \cite[Theorem 4.18(4)]{CHW}, it suffices to realize the actual
point function of a pinned map $X_{\et}\to\mathbf A^1_{E,\et}$,
where $X$ is regular connected affine and has an $E$-point. In
characteristic zero it is smooth and geometrically connected. A finite
Noether normalization and Lemma~\ref{lem-recon-normpolynomials} put its graph,
over a dense open, in a monic equation. The reduced closure of the
graph is therefore finite over a dense open of $X$. Keep its dominating
irreducible components $Z_i$, of degrees $e_i$ over $X$. The actual
graph is dense in each retained component. If its vertical coordinate
$y$ is constant on one of them, a closed fibre of $f$ is dense in $X$,
so $f$ is that constant everywhere. Otherwise $y$ is nonconstant on
every retained component.

Choose a second finite projection $g':X\to\mathbf A^n$ such that
$(g',y)$ is birational onto its image on each $Z_i$, and these images
are distinct. Here is the generic-projection justification. Over the
field $\overline\Q(y)$ the components have dimension $n-1$. Projection
by $n$ generic linear combinations of the affine source coordinates
separates their general points and the different components: the
double-point incidence has dimension $2(n-1)-n=n-2$. The source
coordinates together with $y$ generate the function field of each
$Z_i$, so no extra coordinate is needed. Clearing the finitely many
denominators shows that the required nonempty open conditions admit
constant coefficients in $\overline\Q$. Intersect them with the
nonempty open condition for a finite Noether normalization.

Put $d'=\deg g'$. The minimal polynomials of $y$ on the $Z_i$ over
$\overline\Q(g')$ are distinct and have degrees $e_i d'$. The
degree-$d'$ norm polynomial supplied by Lemma~\ref{lem-recon-normpolynomials}
vanishes on the dense actual graph in every $Z_i$, and hence is divisible
by their product. Thus $d'\sum_i e_i\leq d'$. There is exactly one
component and its degree is one. The graph therefore gives a rational
function $h$ agreeing with $f$ on a Zariski dense open. Equivariance
descends $h$ to $E$.

If $h$ had a pole along a prime divisor, choose a smooth point of that
divisor and a transverse smooth curve, over a finite extension, avoiding
the remaining exceptional sets. A local \'etale parameter and henselian
lifting give points approaching it with parameter $p^r$. Along these
points $|h|_p$ tends to infinity, while $h=f$ and continuity makes $f$
tend to its finite value at the limiting point. This is impossible.
Normality now makes $h$ regular. At an arbitrary remaining point choose
a smooth curve through it meeting the equality open; the same parameter
and continuity give $f=h$ there too. The CHW criterion proves $\R(E)$.
Every finite extension again satisfies the hypotheses, completing the
proof.
\end{proof}

\section{Almost every pair in wild cyclotomic inertia}

Let $D=G_{\Q_p}\subset G_\Q$ be the chosen decomposition group,
$P$ its wild inertia, and $N=P\cap\ker\chi_p$. All measures in this
section are normalized Haar measures. Set
$H=\overline{\langle\sigma_1,\sigma_2\rangle}$ and
$K=\overline\Q^H$ for a pair in $N^2$.

\begin{lemma}\label{lem-recon-localkummer}
For a finite $p$-adic field $M$, write $N_M=P_M\cap\ker\chi_p$.
Restriction $H^1(G_M,\Q_p(1))\to\Hom_{\rm cont}(N_M,\Q_p(1))$
is injective. The Kummer kernel on $M^\times$ is its roots of unity,
and a $\Q_p$-linear valuation functional sends $\kappa_M(b)$ to
$v_p(b)$, normalized by $v_p(p)=1$.
\end{lemma}
\begin{proof}
A class restricting to zero descends to $G_M/N_M$. The subgroup
$P_M/N_M$ is central there: its commutators with $G_M$ lie in $N_M$.
Its cyclotomic image is infinite, since the local $p$-power cyclotomic
tower is infinitely wildly ramified. Choose a central element $z$ with
$\chi_p(z)\ne1$. For a cocycle $c$, commutation gives
$(\chi_p(z)-1)c(g)=(\chi_p(g)-1)c(z)$, so $c$ is a coboundary.
The remaining statements follow from the uniformizer, finite torsion
and principal-unit decomposition of $M^\times$, using the $p$-adic
logarithm on a sufficiently small principal-unit subgroup.
\end{proof}

\begin{lemma}\label{lem-recon-affinecomplements}
Let $N_0$ be open normal in a compact pro-$p$ group $N$, and let
$\eta:N_0\to\Q_p$ be a nonzero continuous homomorphism. For almost
every pair in $N^2$, $\eta$ does not vanish on $H\cap N_0$.
\end{lemma}
\begin{proof}
Condition on the two heads in $N/N_0$, and let $J$ be the finite subgroup
they generate. Let $W$ be the span of the $J$-conjugates of $\eta$,
$r=\dim W>0$, and $A$ their common kernel. The image
$\Lambda=N_0/A$ is a full lattice in $W^*$, because the characters of
$W$ are linearly independent. The corresponding extension of $J$ by
$\Lambda$ embeds in $V\rtimes J$, where $V=\Lambda\otimes\Q_p$:
push out its cocycle and use $H^2(J,V)=0$ by finite-group averaging.
Conditional translations of the two random elements are independent
Haar points of full lattice cosets in $V$.

If $\eta$ vanished on $H\cap N_0$, normality would make every
$J$-conjugate vanish there. The image of $H$ in the extension would
therefore be a finite complement of $J$. Since $H^1(J,V)=0$, every
such complement is conjugate by one $w\in V$ to the zero complement.
Its two translations belong to the image of
$w\mapsto((1-q_1)w,(1-q_2)w)$, a subspace of dimension at most $r$
in $V^2$ of dimension $2r$. It has measure zero in each product of
full lattice cosets. There are finitely many head pairs.
\end{proof}

\begin{proposition}\label{prop-recon-wildarithmetic}
For almost every pair in $N^2$, conditions (a) and (b) of
Theorem~\ref{thm-recon-henseliancriterion} hold simultaneously for every
finite extension $E/K$.
\end{proposition}
\begin{proof}
For a finite Galois number field $F$ and a non-torsion $b\in F^\times$,
the local Kummer character on $N\cap G_F=N_{F_v}$ is nonzero by
Lemma~\ref{lem-recon-localkummer}. Apply Lemma~\ref{lem-recon-affinecomplements}
and intersect over countably many $F,b$. If $b\in E$ for finite $E/K$,
choose $F$ containing $b$ and algebraic generators of $E/K$. Then
$H\cap G_F\subset G_E$, so a vanishing Kummer class over $E$ would
contradict this simultaneous conclusion. Conversely $N$ fixes all
roots of unity: prime-to-$p$ roots are unramified, and $p$-power roots
are fixed by its definition. They have all compatible $p$-power roots
in $E$, proving (a).

For each number field $F$ and pair $a,b\in F^\times$ with independent
local rational Kummer classes, their restrictions to $N\cap G_F$
are independent. The resulting homomorphism to $\Q_p^2$ has full
lattice image. Two Haar evaluations have nonzero determinant almost
surely, since a nonzero polynomial has zero set of measure zero in a
full $p$-adic lattice. Apply this on the positive-measure event that
both random elements lie in $N\cap G_F$, and intersect over the
countably many choices.

Now suppose $b\in K^\times$ and $\kappa_K(b)=\alpha\kappa_K(p)$.
Choose $F=\Q(b)\subset K$, so both generators lie in $N\cap G_F$.
The determinant assertion forces the two local classes to be dependent.
Write $\kappa_{F_v}(b)=\beta\kappa_{F_v}(p)$. The class of $p$ is
nonzero on $H$ by (a), so restriction gives $\beta=\alpha$.
Valuation gives $\alpha=v_p(b)\in\Q$. For finite $E/K$, corestriction
of the same relation gives
$\kappa_K(\operatorname{Norm}_{E/K}b)=[E:K]\alpha\kappa_K(p)$.
The base case makes $\alpha$ rational, proving (b).
\end{proof}

\begin{proposition}\label{prop-recon-wildfreefactor}
For almost every pair in $N^2$, $H$ is a rank-two free factor of $P$,
is slim, and has trivial core in every ambient open subgroup: for every
open $D'\subset D$, $\operatorname{Core}_{D'}(H\cap D')=1$.
\end{proposition}
\begin{proof}
Iwasawa's Theorem 2(ii) and its preceding paragraph identify $P$ as
free pro-$p$ of countably infinite rank \cite[p.~463]{Iwasawa}.
The image of $N$ in $P/\Phi(P)$ has finite codimension, since its
quotient is $\chi_p(P)/\chi_p(P)^p$. It is an infinite compact
$\Fp$-vector space. Haar pairs are independent almost surely: in
finite quotients of dimension $r$, the probabilities are
$(1-p^{-r})(1-p^{1-r})$, tending to one.

Choose a convergent free basis of $P$. A finite two-by-two minor
detects the independence of the two Frattini vectors. Reorder these
coordinates first and replace those two basis elements by the pair,
leaving the tail fixed. The resulting sequence still converges to one
and defines a continuous endomorphism $\phi$ of $P$. Its Frattini
matrix has blocks $[A\ 0;B\ I]$, with $A$ invertible, so the Frattini
criterion makes $\phi$ surjective. Projectivity of the free target
provides a section $j$. Its Frattini map is the inverse, so $j(P)$
also surjects onto $P/\Phi(P)$ and the Frattini criterion makes
$j(P)=P$. Hence $\phi$ is an automorphism. The pair extends a free
basis and generates a rank-two free factor.

Free factors are malnormal \cite[Theorem 5, p.~4]{HerfortZalesskii}.
For open $D'$, the subgroup $P\cap D'$ is open in the infinite-rank
$P$ and cannot be contained in the finite-rank factor $H$. Choose
$u\in(P\cap D')\setminus H$. The asserted core is contained in
$H\cap uHu^{-1}=1$. Every open subgroup of $H$ is nonabelian free
pro-$p$ by the Schreier formula. A central element normalizes each of
two distinct cyclic basis factors, and malnormality puts it in their
trivial intersection. This is slimness.
\end{proof}

\begin{theorem}\label{thm-recon-wildreconstruction}
For almost every pair in $N^2$, the field $K=\overline\Q^H$ is
henselian, contains $\mu_\infty$, has the slim core-free rank-two
group described in Proposition~\ref{prop-recon-wildfreefactor}, and satisfies
$\R(E)$ for every finite extension $E/K$.
\end{theorem}
\begin{proof}
The fixed field of $D$ is henselian for the chosen valuation; every
algebraic extension of a henselian field is henselian. Thus $K$ is
henselian. The roots-of-unity assertion was proved above. Intersect
the Haar-full sets in Propositions~\ref{prop-recon-wildarithmetic} and
\ref{prop-recon-wildfreefactor}, and apply
Theorem~\ref{thm-recon-henseliancriterion}.
\end{proof}

\begin{corollary}\label{cor-recon-wildscalarpoints}
For the same pairs and finite $E/K$, a $G_E$-equivariant function
$h:\overline\Q^\times\to\overline\Q^\times$ satisfying
$\kappa_L(h(t))=\alpha\kappa_L(t)$ for all finite $L/E$ and
$\alpha\in\Z_p$ has $\alpha=m/n\in\Q\cap\Z_p$ and
$h(t)^n/t^m\in\mu_\infty$. Every actual pinned automorphism of
$\mathbf A^1_{E,\et}$ has point function $t\mapsto ut+v$ with
$u\in E^\times$, $v\in E$.
\end{corollary}
\begin{proof}
Apply condition (b) to $h(p)\in E^\times$, then condition (a) to
$h(t)^n/t^m$ over a field containing $t$. The second assertion follows
from $\R(E)$ and the elementary classification of $E$-automorphisms
of the affine line.
\end{proof}

The relative theorem applies equally to bases whose generic fields are
finite extensions of these generic wild fixed fields. This wild family is Haar-null in $G_\Q^2$, since $N$ lies in the
infinite-index subgroup $\ker\chi_p$. Its fields fail Kummer-faithfulness,
so it also supplies a class of globally exceptional fixed-field pairs
outside the first arithmetic argument. The conclusions
are almost-everywhere statements within $N^2$. They do not decide reconstruction
for every specified exceptional core-free pair.

\section{A divisible algebraic radical}

We now allow a specified nonunit algebraic number to be infinitely divisible.
This changes the Kummer kernel, so Theorem~\ref{thm-recon-henseliancriterion} does
not apply directly. Lang's $p$-adic six-exponentials theorem supplies the
replacement for its uniformizer-line condition.

Fix $a\in\overline\Q^\times$ with $v_p(a)\ne0$, and write
\[
 D_a=\mu_\infty a^\Q
 =\{b\in\overline\Q^\times:b^n/a^m\in\mu_\infty
       \text{ for some }n\ge1,\ m\in\Z\}.
\]
The choice of compatible radicals does not affect this group.

\begin{theorem}[Radical-kernel criterion]\label{thm-recon-radicalcriterion}
Let $K\subset\overline\Q$ be henselian for the chosen nontrivial $p$-adic
valuation and contain $D_a$. Suppose:
\begin{enumerate}[label=(\alph*)]
\item For every finite $E/K$, the kernel of
 $\kappa_E:E^\times\to H^1(G_E,\Q_p(1))$ is $D_a$.
\item If $b,c\in K^\times$ and
 $\kappa_K(b)=\alpha\kappa_K(c)$, $\alpha\in\Q_p$, then, in a number
 field $F\subset K$ containing $a,b,c$, the local classes satisfy
 \[
 \kappa_{F_v}(b)-\alpha\kappa_{F_v}(c)
       \in\Q_p\kappa_{F_v}(a).
 \]
\end{enumerate}
Then $\mathcal R(E)$ holds for every finite extension $E/K$.
\end{theorem}

The local relation in (b) is unchanged by finite enlargement of $F$;
restriction on rational local Kummer cohomology is injective by
restriction--corestriction. Condition (b) is imposed only at $K$.
In particular it does not assert that a scalar relation with
$\kappa_K(a)=0$ has rational coefficient.

\begin{lemma}\label{lem-recon-radicalresidues}
Assume the hypotheses of Theorem~\ref{thm-recon-radicalcriterion}.
Let $E/K$ be finite, $U\subset\mathbf G_{m,E}$ cofinite, and
$\xi=\beta+\rho\kappa(T)\in H^1(U,\Q_p(1))$.
If every specialization at $t\in U(E)$ equals
$\kappa_E(F(t))$ for an actual $F(t)\in E^\times$, then $\rho\in\Q$.
Consequently every boundary residue of a translated Kummer class
pulled back by an actual pinned morphism is rational.
\end{lemma}

\begin{proof}
Choose $t_0\in\Q^\times\cap U(E)$ and put $d=[E:K]$.
For each admissible rational $t$, corestriction gives
\[
 \kappa_K\!\left(N_{E/K}\frac{F(t)}{F(t_0)}\right)
       =d\rho\,\kappa_K(t/t_0).
\]
Choose three multiplicatively independent positive rational $p$-adic
units $r_i$ sufficiently close to $1$ that both $\log r_i$ and
$d\rho\log r_i$ lie in the exponential convergence ball, and with
$t_0r_i\in U(E)$. Large powers of three distinct primes other than
$p$ give such units and avoid the finitely many forbidden values.
Their logarithms are $\Q$-linearly independent: an integral relation
would make a positive rational product of the $r_i$ a root of unity,
hence $1$, contrary to their disjoint prime supports.

Set $b_i=N_{E/K}(F(t_0r_i)/F(t_0))$. Hypothesis (b) gives
\[
 \kappa(b_i)=d\rho\kappa(r_i)+\delta_i\kappa(a)
\]
in a common finite local model. The valuation functional gives
$\delta_i=v_p(b_i)/v_p(a)\in\Q$.
After adjoining the necessary radical, the algebraic unit
$c_i=b_i a^{-\delta_i}$ satisfies
$\log c_i=d\rho\log r_i$.
Moreover $\exp(d\rho\log r_i)$ is algebraic. Indeed, a positive
power of $c_i$ lies in a sufficiently small principal-unit group,
where exponential and logarithm are inverse; the same power of
$\exp(\log c_i)$ therefore equals that power of $c_i$.

Apply Lang's theorem as stated in Serre's $p$-adic exposition
\cite[Theorem~1, p.~15-02]{LangSerre}. For the rank-three lattice
$A=\sum_i\Z\log r_i$, the exponentials with exponents $1,d\rho$
converge and are algebraic at every element of $A$.
The inequality $2>3/(3-1)$ makes $1,d\rho$ linearly dependent over
$\Q$. Thus $\rho\in\Q$; the case $\rho=0$ is immediate.

For the last assertion, use the curve trace in
Lemma~\ref{lem-recon-rationalresidues}. A Riemann--Roch function has the
chosen boundary point as sole pole and places the other boundary
points over $0$. The corestricted class has zero residues at the
deleted branch points and is $\beta+\rho\kappa(T)$.
Its actual values are products over the finite fibres. The residue
at infinity is the original residue multiplied by its residue-field
degree, with sign opposite $\rho$; no ramification factor is added.
The assertion just proved makes that residue rational.
Transverse curves give the same conclusion in higher dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-radicalcriterion}]
We verify the two places where the proof of
Theorem~\ref{thm-recon-henseliancriterion} uses its torsion-only kernel.
This also specifies why no additional arithmetic hypothesis is hidden
in the norm-polynomial argument.

First, $D_a$ is uniformly isolated at $1$ in the $p$-adic topology.
For $q\ne0$ one has $v_p(\zeta a^q)=qv_p(a)\ne0$, so
$|\zeta a^q-1|_p\ge1$. For $q=0$, a nonidentity root of unity has
distance at least $p^{-1/(p-1)}$ from $1$.
Consequently a continuous $D_a$-valued function is locally constant.
The proof of Lemma~\ref{lem-recon-henseliancontinuity} applies over every
finite extension $E/K$ with the same published inputs. Such an $E$
is not separably closed: a rational prime $\ell\ne p$ has valuation
zero, is not a root of unity, and so is outside $D_a$ and has
nonzero Kummer class by (a). Thus the cited identification of the
\'etale-open and henselian valuation topologies still applies.

Fix a finite $E/K$, a smooth connected affine $E$-variety $X$ with
an $E$-point, and the actual point function $f$ of a pinned map to
$\Gm$. For a finite projection $g:X\to\mathbb A^n$ of degree $d$,
the norm of $f-c$ on its finite \'etale fibres has the corestricted
translated Kummer class. By Lemma~\ref{lem-recon-radicalresidues}, its
boundary exponents on a principal affine open are rational.
The open has Picard group zero, so the class is an arithmetic
constant plus a rational linear combination of the Kummer classes
of its boundary equations. Clear denominators and subtract a fixed
point value. Hypothesis (a) puts the quotient of the actual
normalized norm and the corresponding rational expression in $D_a$.
Continuity and the preceding isolation make this quotient locally
constant. Thus the actual norm is an algebraic analytic root germ.

Interpolate at $d+1$ constants exactly as in
Lemma~\ref{lem-recon-normpolynomials}. This gives a monic degree-$d$
polynomial $P_g(t,Z)$ with algebraic coefficient germs, whose
specializations at all but finitely many constants have a positive
power in $\overline\Q(t)$. Lemma~\ref{lem-recon-powerdescent} gives
$P_g\in\overline\Q(t)[Z]$. That lemma is unchanged: the ratios of
Galois conjugates of a fixed algebraic power are roots of unity,
irrespective of the larger arithmetic Kummer kernel.
The equality of geometric classes and equality at the normalizing
point give the full class equality on the relevant open.
As in Lemma~\ref{lem-recon-normpolynomials}, unramifiedness forces zero
divisor orders, and injectivity from the normal source to a dense
open extends this equality. Interpolation shows that the coefficients
are regular at any fixed good fibre under consideration.

Here is the second replacement. For such a fibre $t$, set
\[
 P_t(Z)=\prod_{g(x)=t}(Z-f(x)).
\]
The class equality and (a) imply
$P_t(c)/P_g(t,c)\in D_a$ for every algebraic constant $c$ outside a
finite set. Both polynomials are monic of degree $d$.
At $c=p^{-m}$ their ratio tends to $1$ $p$-adically as $m\to\infty$.
Uniform isolation of $D_a$ makes the ratio exactly $1$ for all
sufficiently large $m$. Therefore $P_t=P_g(t,Z)$.
Thus the rationally descended polynomial gives every actual norm,
not only its Kummer class or a local germ.

The remaining graph and extension argument in the proof of
Theorem~\ref{thm-recon-henseliancriterion} now applies verbatim.
For clarity, its hypotheses have all been established: the graph is
finite over a dense source open, and each finite projection has the
correct monic norm polynomial on all good fibres. A second generic
finite projection, together with the last graph coordinate, is
generically injective on each dominating graph component and
separates those components. Their distinct minimal polynomials all
divide the degree-$d'$ norm polynomial. Hence the sum of their
degrees over $X$ is at most one. This gives one rational graph.
Galois equivariance descends the function to $E$; continuity along
transverse henselian curves excludes poles and recovers the values
at the remaining points. Normality makes the function regular,
and the target $\Gm$ makes it a unit. The point-function criterion
\cite[Theorem~4.18(4),(5)]{CHW} gives $\mathcal R(E)$.
The proof applies to every finite $E/K$: residue evaluations are
always normed back to $K$ before (b) is used.
\end{proof}

\begin{theorem}[Generic pairs fixing a radical]\label{thm-recon-radicalgeneric}
Let $F\subset\overline\Q$ be a number field containing $a$, and put
\[
 N_a=\ker\bigl(\kappa_a|_{N\cap G_F}\bigr),
 \qquad N=P\cap\ker\chi_p.
\]
For Haar-almost every pair $(\sigma_1,\sigma_2)\in N_a^2$, put
$H=\overline{\langle\sigma_1,\sigma_2\rangle}$ and
$K=\overline\Q^H$. Then $H$ is a rank-two free factor of $P$, is
slim, and satisfies $\operatorname{core}_{D'}(H\cap D')=1$ for
every open subgroup $D'$ of the ambient decomposition group.
Moreover $K$ satisfies both hypotheses of
Theorem~\ref{thm-recon-radicalcriterion}, and $\mathcal R(E)$ holds for
every finite extension $E/K$.
\end{theorem}

\begin{proof}
For a finite local field $M$ containing $F_v$, put $N_M=N\cap G_M$.
Lemma~\ref{lem-recon-localkummer} makes the restriction of
$\kappa_M(a)$ to $N_M$ nonzero, since $v_p(a)\ne0$.
Its image is a rank-one $\Z_p$ lattice, so
$N_M/(N_a\cap G_M)$ is that lattice. Subtracting a multiple of
$\kappa_M(a)$ and applying the same lemma gives
\[
 \ker\!\left(H^1(G_M,\Q_p(1))\longrightarrow
       \operatorname{Hom}(N_a\cap G_M,\Q_p(1))\right)
       =\Q_p\kappa_M(a).
\]
For algebraic $b$, membership in this line gives
$\kappa_M(b)=\delta\kappa_M(a)$ with
$\delta=v_p(b)/v_p(a)\in\Q$. Clearing denominators shows
$b^n/a^m\in\mu_\infty$. Thus the local kernel on algebraic
elements is precisely $D_a$.

The subgroup $N_a$ is normal in the local decomposition group over
$F_v$: the Kummer cocycle conjugation identity multiplies its
character by $\chi_p$. It fixes every radical of $a$.
The $p$-part follows from its definition; the prime-to-$p$ part
follows because wild inertia, after fixing roots of unity, cannot
map nontrivially to a finite group of order prime to $p$.
Hence $D_a\subset K$.

Apply Lemma~\ref{lem-recon-affinecomplements} inside $N_a$ to the
nonzero local characters of every algebraic $b\notin D_a$.
Their conjugacy spans are finite dimensional in finite Galois
number-field models. There are only countably many such models
and elements. Outside their union of null sets, none of these
characters vanishes on $H$ intersected with its defining open
subgroup. If its restriction vanished after a finite extension
of $K$, it would vanish on an open subgroup of that intersection,
and hence everywhere, because $\Q_p$ is torsion-free.
This proves (a) at every finite extension.

For (b), two independent local classes modulo $\Q_p\kappa(a)$
give two independent characters on $N_a\cap G_L$, for a number
field $L$ containing their defining elements. Their image in
$\Q_p^2$ is a full lattice. Conditional on both generators being
in this open subgroup, their two evaluation columns have independent
Haar distribution, and the determinant-zero locus has measure zero.
Remove the countably many such loci. If $b,c\in K^\times$, take
$L\subset K$ containing $a,b,c$, so both generators lie in this
open subgroup. A global scalar relation forces local dependence
modulo $\kappa(a)$. If $c\notin D_a$, condition (a) makes its
global class nonzero and identifies the local coefficient with
the given $\alpha$. If $c\in D_a$, then $b\in D_a$ by (a) and
the conclusion is immediate. This proves (b) with its exact scalar.

It remains to check that these pairs are factors of the original
$P$, although $N_a$ need not be normal in $P$.
Put $P_F=P\cap G_F$, an open subgroup of $P$.
The quotient $P_F/N_a$ is an extension of the finitely generated
cyclotomic group $\chi_p(P_F)$ by the rank-one lattice
$(N\cap G_F)/N_a$. Thus it is finitely generated.
The image of $N_a$ in $P_F/\Phi(P_F)$ has finite codimension,
and consequently so does its image in $P/\Phi(P)$: the image of
the open group $P_F$ already has finite codimension there.
The primitive-pair and projective-section argument of
Proposition~\ref{prop-recon-wildfreefactor} now makes almost every pair
a free factor of $P$. The same malnormality argument proves
slimness and every asserted trivial core.
Finally $K$ is algebraic over the henselian fixed field of the local
decomposition group over $F_v$, so is henselian. Intersect the
full-measure sets and apply Theorem~\ref{thm-recon-radicalcriterion}.
\end{proof}

For $a=p$ this gives pairs in $\ker(\kappa_p|_N)$.
This subgroup is Haar-null in $N$, since its defining character has
nonzero infinite image. More generally each $N_a$ is Haar-null in
$N\cap G_F$. These are additional almost-everywhere families inside
the exceptional set of Theorem~\ref{thm-recon-wildreconstruction}.
They do not assert reconstruction for every specified exceptional pair.

\section{Algebraic descent and subfields}

We record an algebraic descent argument, with its finite-presentation
interface explicit. It needs no
transcendental base-change formula for \'etale topoi.

\begin{lemma}\label{lem-recon-algebraicdescent}
Let $L/k$ be algebraic in characteristic zero. If $\R(L)$ holds,
then $\R(k)$ holds.
\end{lemma}

\begin{proof}
By \cite[Theorem~4.18(5)]{CHW}, it suffices to realize the point
function of a pinned map from a regular connected affine finite-type
$k$-scheme $X$ with a rational point to $\Gm$.
For each finite subextension $k'/k$ of $L/k$, slice the given map
at the finite \'etale constant object defined by $k'$.
Its structural isomorphism over $k_{\et}$ identifies the inverse
image of that object with the corresponding constant object of $X$.
This gives compatible geometric morphisms over all finite $k'$.

These maps pass to $L$ on the small \'etale sites. Every
quasi-compact separated \'etale chart, every morphism between
finitely many such charts, and every finite covering family descends
to a finite stage. The finite-presentation limit results are
\cite[Tags~0EYL and~01ZM]{StacksLimits}; preservation of the
representable charts is \cite[Theorem~A.8 and Corollary~A.9]{CHW}.
The finite-stage functors therefore define a continuous left-exact
inverse-image functor at the limit. Its point function on a common
algebraic closure $\bar k$ is the original point function.

The resulting map is pinned. A closed point of $X_L$ projects to
a point of $X$ with algebraic residue field over $k$; that residue
field is finitely generated, so finite, and the point is closed.
Its image in the target over $k$ is closed. The fibre of its scalar
extension to $L$ is zero dimensional, so its resulting image is
closed over $L$.

Since characteristic zero makes the regular source smooth,
$X_L$ is regular. Reconstruction over $L$ gives a unit
$u_L\in\mathcal O(X_L)^\times$ with the given point function.
After extension to $\bar k$, this function is $G_k$-equivariant.
For every $\sigma\in G_k$, the regular functions $\sigma u_L$
and $u_L$ agree at every geometric point. Reducedness makes them
equal. Writing the element of $\mathcal O(X)\otimes_k\bar k$
in a finite $k$-linearly independent set of coefficients shows
that these coefficients belong to $k$. The same holds for its
inverse, so it descends to a unit of $\mathcal O(X)$.
The CHW point-function criterion proves $\R(k)$.
\end{proof}

\begin{corollary}\label{cor-recon-subfields}
Let $K$ be any of the fixed fields in
Theorems~\ref{thm-recon-two-line}, \ref{thm-recon-wildreconstruction},
\ref{thm-recon-radicalgeneric} or~\ref{thm-recon-generalsubspace}. Every finite extension of every
subfield of $K$ satisfies $\R$.
For every integer $e\ge2$, Haar-almost every tuple
$(\sigma_1,\ldots,\sigma_e)\in G_\Q^e$ has the property that
every finite extension of $\overline\Q^{\langle\sigma_1,\ldots,
\sigma_e\rangle}$ satisfies $\R$.
\end{corollary}

\begin{proof}
If $k\subset K$ and $E/k$ is finite, embed $E$ into $\overline\Q$.
Then $EK/K$ is finite and satisfies $\R$ by the relevant theorem.
The algebraic extension $EK/E$ and
Lemma~\ref{lem-recon-algebraicdescent} give $\R(E)$.
For the second assertion, the fixed field of all $e$ elements is
a subfield of the fixed field of the first two. The full-measure
set of good pairs times $G_\Q^{e-2}$ has full product Haar measure.
\end{proof}

\section{A rational unit and its nondiscrete Kummer kernel}

The nonzero-valuation hypothesis in Theorem~\ref{thm-recon-radicalgeneric}
has a concrete boundary. Fix a rational $p$-adic unit
$u\in\Q^\times\setminus\{1,-1\}$ and put
\[
 F_0=\overline\Q\cap\Q_p,\qquad
 N_u=\ker(\kappa_u|_N),\qquad
 W=\{b\in\overline\Q^\times:
       v_p(b)=0,\ b^n\in F_0\text{ for some }n\ge1\}.
\]
The intersection uses the fixed embedding into $\overline\Q_p$.
Write $\log_p$ for the $p$-adic logarithm on algebraic units.

\begin{proposition}[The unit kernel]\label{prop-recon-unitkernel}
The group $N_u$ does not depend on the choice of $u$. Moreover
\[
 W=\{b\in\overline\Q^\times:
             v_p(b)=0,\ \log_p(b)\in\Q_p\}.
 \tag{U1}\label{eq-recon-unitkernel}
\]
For Haar-almost every pair in $N_u^2$, its closed generated subgroup
$H$ is a rank-two free factor of the original wild inertia $P$,
is slim, and has trivial core in every open subgroup of the ambient
local decomposition group. For $K=\overline\Q^H$ and every finite
$E/K$,
\[
 W\subset K^\times,\qquad
 \ker\bigl(E^\times\longrightarrow H^1(G_E,\Q_p(1))\bigr)=W.
 \tag{U2}\label{eq-recon-unitstable}
\]
Every relation $\kappa_K(b)=\alpha\kappa_K(c)$ gives, over any
number field $F\subset K$ containing $b,c$,
\[
 \kappa_{F_v}(b)-\alpha\kappa_{F_v}(c)
                \in\Q_p\kappa_{F_v}(u).
\]
\end{proposition}
\begin{proof}
The rationalized local Kummer space over $\Q_p$ is the direct sum
of its valuation line and its one-dimensional principal-unit line.
Every rational non-torsion $p$-adic unit spans the latter, so their
Kummer homomorphisms on $N$ are nonzero scalar multiples of one
another. Their kernels are therefore equal.

For a finite local field $M/\Q_p$, Lemma~\ref{lem-recon-localkummer}
and factorization through the nonzero lattice $\kappa_u(N\cap G_M)$
give
\[
 \ker\bigl(H^1(G_M,\Q_p(1))\to
       \Hom(N_u\cap G_M,\Q_p)\bigr)=\Q_p\kappa_M(u).
\]
The decomposition by valuation and logarithm says that an algebraic
$b\in M^\times$ lies on this line precisely when $v_p(b)=0$ and
$\log_p(b)\in\Q_p$. For completeness, the latter two conditions
are equivalent to the power condition defining $W$. Enlarge $M$
to a finite Galois local field. Every Galois ratio $g(b)/b$ then
has valuation and logarithm zero, so belongs to the finite group
$\mu(M)$. A common exponent makes $b^n$ fixed by $G_{\Q_p}$,
and hence places it in $F_0$. The converse follows by taking logs.

Every element of $F_0$ is fixed by the ambient local group.
For a unit $a\in F_0$, its Kummer class lies on the same local
unit line, so $N_u$ fixes its compatible $p$-power roots. It fixes
prime-to-$p$ roots as well: it fixes roots of unity, and its action
on such a root defines a homomorphism from a pro-$p$ group to a
finite prime-to-$p$ group. Thus $W$ is fixed by $N_u$ and is divisible.

Apply Lemma~\ref{lem-recon-affinecomplements} to the finite conjugacy
span of the Kummer character of each algebraic $b\notin W$.
The exact local kernel makes this character nonzero. Countably
many finite Galois number fields and algebraic elements give one
Haar-full set. If the character vanished over a finite $E/K$,
it would vanish on an open subgroup of the relevant intersection
with $H$ and therefore everywhere on that intersection, since
$\Q_p$ is torsion-free. This proves \eqref{eq-recon-unitstable}.

The two-character evaluation argument used in
Theorem~\ref{thm-recon-radicalgeneric} applies to the exact local kernel
just computed and gives the scalar comparison, including its
specified coefficient $\alpha$. Finally $P/N_u$ is an extension
of a finitely generated cyclotomic group by a rank-one lattice.
The finite-codimension Frattini and projective-section argument of
Proposition~\ref{prop-recon-wildfreefactor} therefore gives a free factor
of $P$, and its malnormality gives slimness and all the stated cores.
\end{proof}

\begin{proposition}[Translated values and an additive intersection]
\label{prop-recon-unittranslated}
If $a,b\in\overline\Q$ satisfy
\[
 \frac{a-c}{b-c}\in W
 \quad\text{for every }c\in\Q\text{ with }a,b\ne c,
 \tag{U3}\label{eq-recon-unittranslated}
\]
then $a=b$. Consequently all rational translates of the rational
$p$-Kummer class separate every value over each field in
\eqref{eq-recon-unitstable}.

For any integer $m>1/(p-1)$,
\[
 W\cap(1-p^mW)
   =\{1-p^m t:t\in F_0^\times,\ v_p(t)=0\}.
 \tag{U4}\label{eq-recon-unitscaled}
\]
In particular this intersection recovers $\mathcal O_{F_0}^\times$
by subtracting from $1$ and dividing by $p^m$; its $p^{\Z}$-multiples,
together with zero, recover $F_0$.
\end{proposition}
\begin{proof}
Assume $a\ne b$ and choose a finite Galois local field $M$
containing them. For $g\in\Gal(M/\Q_p)$, each admissible rational
$c$ gives a root of unity in $M$ as the value of
\[
 R_g(T)=\frac{(g(a)-T)(b-T)}{(g(b)-T)(a-T)}.
\]
Indeed a power of $(a-c)/(b-c)$ lies in $\Q_p$. Since $\mu(M)$
is finite, $R_g$ takes one value infinitely often and is constant.
Its value at infinity is $1$. Comparing its two coefficients gives
$g(a)-a=g(b)-b=\delta$ and $\delta(b-a)=0$. Thus every $g$ fixes
both $a,b$, placing them in $F_0$. Choose a rational $c$ with
$v_p(a-c)>v_p(a-b)$, possible because $\Q$ is dense in $\Q_p$.
Then $v_p(b-c)=v_p(a-b)$, contrary to the unit condition in
\eqref{eq-recon-unittranslated}. Hence $a=b$.

For \eqref{eq-recon-unitscaled}, write $x=1-p^m t\in W$ with $t\in W$.
Then $v_p(x-1)=m>1/(p-1)$. Its logarithm belongs to $\Q_p$ by
\eqref{eq-recon-unitkernel} and lies in the exponential convergence disk.
Consequently $x=\exp(\log_p x)\in\Q_p$, so $x\in F_0$ and
$t=(1-x)/p^m\in F_0^\times$ is a unit. The converse is immediate.
The same argument proves the useful local identity
\[
 W\cap\{x:v_p(x-1)>1/(p-1)\}
 =F_0\cap\{x:v_p(x-1)>1/(p-1)\}.
 \tag{U5}\label{eq-recon-unitgerm}
\]
\end{proof}

In the preceding proof the valuation-zero condition removes the
remaining constant-field ambiguity. The unscaled intersection
need not recover $F_0$: if $x,1-x\in W$ and some local automorphism
moves $x$, then $g(x)=\zeta x$ and $g(1-x)=\eta(1-x)$ give
$x=(1-\eta)/(\zeta-\eta)\in\Q(\mu_\infty)$. Thus
\[
 W\cap(1-W)\subset F_0\cup\Q(\mu_\infty).
\]
For $p\equiv2\pmod3$, a primitive cube root $\zeta_3\notin F_0$
is an example: $\zeta_3^3=1$ and $(1-\zeta_3)^6=-27$, and both
are $p$-adic units.

These arithmetic statements alone do not prove $\R(K)$. The group $W$
contains $1+p^n$ and is not discrete at $1$, so a continuous
$W$-valued quotient need not be locally constant. The scalar comparison
still makes a relation with the uniformizer rational, since $v_p(u)=0$.
Lemma~\ref{lem-recon-unitnorm} supplies the additional finite-grid argument needed to
algebraize the actual norm polynomials.

\begin{proposition}[Affine point functions for the unit kernel]
\label{prop-recon-unitaffine}
Let $E\subset\overline\Q$ be henselian for the chosen valuation,
contain $W$, and have rational $p$-Kummer kernel $W$ over every
finite extension. Every pinned relative automorphism of
$\mathbb A^1_{E,\et}$ then has actual geometric point function
$x\mapsto ax+b$, with $a\in E^\times$ and $b\in E$.
This applies to every finite extension of each generic field in
Proposition~\ref{prop-recon-unitkernel}.
\end{proposition}
\begin{proof}
Normalize its equivariant bijective point function $f$ by an
$E$-affine postcomposition so that $f(0)=0,f(1)=1$.
The actual puncture-cohomology calculation gives units
$\alpha_a\in\Z_p^\times$ and, over every finite $L/E$ containing
the points in question,
\[
 \kappa_L\left(\frac{f(x)-f(a)}{f(b)-f(a)}\right)
 =\alpha_a\kappa_L\left(\frac{x-a}{b-a}\right).
 \tag{U6}\label{eq-recon-unitpuncture}
\]
This follows by subtracting evaluation at $b$ from the pullback
of the Kummer class of the puncture; the arithmetic base class
cancels. Both $f$ and its inverse are valuation-continuous on
finite extensions by Lemma~\ref{lem-recon-henseliancontinuity}.

We show that $f$ preserves affine lines in the vector space
$\overline\Q$ over $F_0$. First $F_0\subset E$, since its units
belong to $W$ and its value group is $\Z$. Let $a,b,c$ be three
distinct points on one such line and put $d_n=b+p^n(b-a)$.
The ratios $(d_n-a)/(b-a)$ and $(d_n-c)/(b-c)$ are in $F_0$ and
tend to $1$. They are eventually units, so their Kummer classes
vanish. Formula~\eqref{eq-recon-unitpuncture} puts the two image ratios
in $W$; continuity makes them tend to $1$. The local identity
\eqref{eq-recon-unitgerm} therefore puts them in $F_0$ for large $n$.
Thus $f(d_n)\ne f(b)$ lies on both lines $f(a)f(b)$ and
$f(c)f(b)$, forcing those lines to coincide. Applying the same
argument to the inverse shows that lines map onto lines.

Here the needed affine-geometry conclusion is elementary. Such
a bijection preserves planes, as a plane is the union of the
joining lines between two intersecting lines; its inverse gives
equality. It preserves parallel lines within a plane because
they are disjoint. Parallelograms give
$f(x+y)=f(x)+f(y)$ for linearly independent $x,y$.
Choose $z$ independent of $x$ and compare the sums
$x+(z-x)$ and $z+(-x)$ to obtain $f(-x)=-f(x)$.
For dependent $x,y$, comparison after adding an independent
$z$ proves the same additivity, with $x+y=0$ already covered.
Hence $f$ is additive and therefore $\Q$-linear; in particular
it fixes every rational number.

Taking $a=0,b=1,x=p$ in \eqref{eq-recon-unitpuncture} now gives
$\alpha_0=1$, because $\kappa_E(p)\ne0$.
For every algebraic $x$ and every admissible rational $c$,
\eqref{eq-recon-unitpuncture} and $\Q$-linearity imply
\[
 \kappa_L(f(x)-c)=\kappa_L(f(x-c))=\kappa_L(x-c).
\]
Proposition~\ref{prop-recon-unittranslated} forces $f(x)=x$.
Undoing the normalization proves the assertion.
\end{proof}

The proposition identifies actual point functions of
automorphisms. Its proof alone does not identify the entire inverse-image
functor or treat arbitrary noninvertible pinned morphisms.
The following section proves full reconstruction under the additional
uniformizer-line condition, which the generic fields satisfy.

\section{Reconstruction from a finite local kernel germ}

The group $W$ of Proposition~\ref{prop-recon-unitkernel} is not discrete, so one continuous
$W$-valued error does not determine an algebraic germ. A finite
collection of translated norm equations supplies the missing rigidity.
The argument below uses three local embeddings: after one source
coordinate is differentiated, two distinct embeddings remain available
to compare the output. It also explains why algebraicity in the
coordinates of a restriction of scalars is not the final assertion.

\begin{theorem}[Finite local kernel criterion]\label{thm-recon-unitcriterion}
Let $K\subset\overline\Q$ be henselian for the chosen $p$-adic
valuation, and let $\mathcal D\subset K^\times$ be a subgroup.
Suppose $v_p(\mathcal D)=0$ and that there are a finite extension
$M_0/\Q_p$ in $\overline\Q_p$ and a real $r_0$ such that
\[
 \mathcal D\cap\{z:v_p(z-1)>r_0\}\subset M_0.
 \tag{\thesection.1}\label{eq-recon-unitlocalgerm}
\]
Suppose also that every finite $E/K$ satisfies
\[
 \ker\kappa_E=\mathcal D,
 \qquad
 \kappa_E(b)=\alpha\kappa_E(p)\Longrightarrow\alpha\in\Q
 \quad(b\in E^\times,\ \alpha\in\Q_p).
 \tag{\thesection.2}\label{eq-recon-unitcriterion}
\]
Then $\R(E)$ holds for every finite extension $E/K$.
\end{theorem}

\begin{corollary}[The rational-unit criterion]\label{cor-recon-rationalunitcriterion}
The conclusion holds when $\mathcal D=W$ and the stable-kernel
and uniformizer-line conditions in \eqref{eq-recon-unitcriterion} hold.
\end{corollary}
\begin{proof}
Use $M_0=\Q_p$ and the local identity \eqref{eq-recon-unitgerm}.
\end{proof}

\subsection{A finite interpolation test}

\begin{lemma}\label{lem-recon-unitgrid}
Fix $d\ge1$, a finite $M_0/\Q_p$, and a cyclic unramified
cubic extension $L_0/M_0$ with an algebraic basis $1,\theta_2,\theta_3$. There is a finite
set $C\subset\overline\Q\cap L_0$, avoiding any prescribed finite
set, with the following property. Let $\sigma$ fix $M_0$ and act nontrivially
on $L_0$. If $P,Q$ are monic polynomials of degree $d$, $U,V$
have degree less than $d$, and all denominators are nonzero on
$C$, then
\[
 \frac{U(c)}{P(c)}=\frac{V(\sigma c)}{Q(\sigma c)}
 \quad(c\in C)
 \quad\Longrightarrow\quad U=V=0.
 \tag{\thesection.3}\label{eq-recon-unitgrid}
\]
The coefficient field may be any characteristic-zero field containing
the displayed constants. Finite local fields admit bases algebraic
over $\Q$: approximate an Eisenstein polynomial and apply Hensel's lemma to a nearby uniformizer.
\end{lemma}
\begin{proof}
Take $B\ge2d$ and
\[
 C=\{s+n_1+n_2\theta_2+n_3\theta_3:0\le n_i\le B\},
\]
where a rational shift $s$ avoids the finitely many forbidden values.
The grid points are distinct. Cross multiplication in
\eqref{eq-recon-unitgrid} gives a polynomial of degree at most $2d-1$
in each of the three variables $n_i$. Repeated one-variable
interpolation makes it zero identically. The linear parts of $c$
and $\sigma c$ are independent: proportionality would have factor
$1$ by their first coordinates and would make $\sigma$ fix the
whole basis. Hence
$U(X)Q(Y)=V(Y)P(X)$ in two independent variables. The two proper
rational functions are therefore equal to a constant, which is
zero by their values at infinity.
\end{proof}

\subsection{Algebraic germs in the original coordinates}

For this lemma, let $\mathcal D\subset\overline\Q^\times$ be any
subgroup satisfying the finite-local-germ condition
\eqref{eq-recon-unitlocalgerm}. The valuation-zero restriction is not
needed in this norm-algebraization step.
We use the notation of the norm construction in
Lemma~\ref{lem-recon-normpolynomials}. Thus $g:X\to\mathbb A^r$ is finite
and generically \'etale of degree $d$, $f$ is the actual point
function of a pinned morphism, and on an \'etale fibre
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
 \tag{\thesection.4}\label{eq-recon-unitactualnorm}
\]
Fix an algebraic basepoint $t_0$ with split fibre after a finite
extension. The coefficients of $P_t$ are valuation-continuous near
$t_0$ by the henselian inverse branches and
Lemma~\ref{lem-recon-henseliancontinuity}.

\begin{lemma}[Algebraization of the actual norm]\label{lem-recon-unitnorm}
Suppose that for every algebraic $c$ outside the finite set of
actual values on the fibre over $t_0$ there are $N_c>0$ and
$R_c(T)\in\overline\Q(T)^\times$, regular and nonzero near $t_0$,
such that
\[
 \frac{P_t(c)^{N_c}}{R_c(t)}\in\mathcal D.
 \tag{\thesection.5}\label{eq-recon-unitpowers}
\]
Assume these are actual identities over every finite extension,
with the continuity just stated. Then the coefficients of $P_t$
near $t_0$ are algebraic analytic germs over $\overline\Q(T)$
in the original $r$ coordinates $T$. Moreover, for every such $c$,
the resulting monic polynomial germ $P(T,Z)$ satisfies
\[
 P(T,c)^{N_c}\in\overline\Q(T)^\times.
 \tag{\thesection.6}\label{eq-recon-unitexactpowers}
\]
A neighbourhood may be shrunk separately after each finite extension.
\end{lemma}
\begin{proof}
Multiply each $R_c$ by the algebraic value of the quotient at $t_0$,
so that the quotient in \eqref{eq-recon-unitpowers} is $1$ there. Choose
the grid $C$ of Lemma~\ref{lem-recon-unitgrid}, avoiding the roots of
$P_{t_0}$. Choose a finite Galois local field $M/M_0$ containing
the cubic field, all coefficients and initial values for these
finitely many equations, and $t_0$. All its generators can be
chosen algebraic over $\Q$. A finite extension $E/K$ contains
these finitely many elements, and $E\cap M$ contains a number
field dense in $M$. Hensel's lemma then gives $\overline\Q\cap M\subset E$:
approximate an algebraic root by that number field and use the unique
root in its sufficiently small Hensel ball.

For algebraic $t$ in a sufficiently small $M$-ball, continuity and
\eqref{eq-recon-unitlocalgerm} put every normalized quotient
\eqref{eq-recon-unitpowers} in $M_0$. Thus
$P_t(c)^{N_c}\in M$. The power map has a unique nearby inverse
branch through the nonzero value $P_{t_0}(c)\in M$, defined over
$M$, so $P_t(c)\in M$. This remains true when $p\mid N_c$:
the characteristic-zero derivative is nonzero and the ball is
made smaller. Interpolation at $d+1$ grid points now puts all
coefficients of the actual $P_t$ in $M$. No preservation of an
arbitrarily chosen finite local field was assumed.

Write an unknown monic polynomial as
$P(Z)=Z^d+\sum_{j<d}p_jZ^j$. Express in an algebraic $M_0$-basis
of $M$ the equations
\[
 P(c)^{N_c}/R_c(T)\in M_0\qquad(c\in C).
 \tag{\thesection.7}\label{eq-recon-unitweilsystem}
\]
The non-scalar coordinates vanish. After denominators are cleared,
these are polynomial equations over $F_*:=\overline\Q\cap M_0$ in the scalar coordinates
of $T$ and the $d$ unknown $M$-coefficients. The scalar coordinates
of the original algebraic constants are still algebraic, and lie
in $M_0$, which explains the coefficient field $F_*$.

The vertical Jacobian at the basepoint is injective. A tangent
polynomial $U$, of degree less than $d$, in its kernel would satisfy
$U(c)/P_{t_0}(c)\in M_0$ for all $c\in C$. Conjugate by an element
$\sigma\in\Gal(M/M_0)$ nontrivial on the cubic field and apply
Lemma~\ref{lem-recon-unitgrid}, with $V=\sigma U$ and $Q=\sigma P_{t_0}$.
It gives $U=0$.

Select $d[M:M_0]$ equations with a nonsingular square Jacobian.
The polynomial implicit-function theorem gives a unique
$M_0$-analytic coefficient vector $p=\Phi(T)$ near the basepoint.
In the form used here, the theorem follows by translating the
basepoint, multiplying by the inverse Jacobian, and rescaling the
ball until the nonlinear remainder is a strict contraction.
Iteration converges to the unique branch. Its coordinate germs
are algebraic: the same polynomial system with invertible vertical
Jacobian is \'etale, of relative dimension zero, over the parameter
coordinates near this point.

The actual coefficients are in $M$, are close to their initial
values and satisfy these equations on a dense set of algebraic
points. Uniqueness identifies them with $\Phi$. Every remaining
equation in \eqref{eq-recon-unitweilsystem} vanishes on this dense set,
and hence identically. At this stage we have algebraicity in
$M_0$-coordinates; the following argument is necessary to recover
the original coordinates.

Over $\mathbf C_p$, split the scalar coordinates into independent
blocks $T_\tau$, indexed by $\tau\in\Gal(M/M_0)$. Denote the
output polynomial in the $\sigma$ block by $P_\sigma$.
Equation~\eqref{eq-recon-unitweilsystem} means that one common analytic
function $q_c$ occurs in all identities
\[
 P_\sigma(\sigma c)^{N_c}
       =\sigma(R_c)(T_\sigma)q_c\qquad(c\in C).
 \tag{\thesection.8}\label{eq-recon-unitsplit}
\]
Fix $\tau\ne1$ and differentiate with respect to one coordinate
of $T_\tau$. Choose $\sigma\ne1,\tau$ nontrivial on the cubic
field. Such a choice exists because that field has two distinct
nonidentity embeddings, and at most one is excluded by $\tau$.
The rational terms in the identity and $\sigma$ equations have
zero derivative. Logarithmic differentiation cancels the common
$q_c$ and the nonzero integer $N_c$, yielding
\[
 \frac{(\partial_\tau P_1)(c)}{P_1(c)}
   =\frac{(\partial_\tau P_\sigma)(\sigma c)}
           {P_\sigma(\sigma c)}\qquad(c\in C).
\]
Both numerators have degree less than $d$. The finite-grid lemma,
valid at every nearby coefficient value, gives
$\partial_\tau P_1=0$.

This holds for every off-diagonal block and every source coordinate.
Characteristic zero therefore makes the output independent of all
those blocks. Its Taylor coefficients in the original $T_1$
coordinates belong to $M$, since they are directional derivatives
of its $M$-valued restriction along $M$-directions. It is thus an
$M$-analytic germ in the original coordinates. It is algebraic over
$\overline\Q(T_1)$: expand a nonzero polynomial relation over all
the split variables in the other variables; a nonzero coefficient
supplies the required relation in $T_1$ alone. No equivariance
under $G_M$ was used.

For any further algebraic constant $c$, enlarge $M$ and the finite
base field to include its data. The same construction gives a germ
matching the actual norm near $t_0$. It agrees with the first germ
on a product of infinite subsets of the first field accumulating
at $t_0$, hence agrees identically by successive one-variable
power-series identity theorems. The radius is allowed to shrink.
Now $P(T,c)^{N_c}/R_c(T)$ is analytic in the original $M$-coordinates
and has values in $M_0$ on dense algebraic points, and therefore
on the whole small $M$-ball. Its directional differential lies in $M_0$: take difference
quotients along increments $sv$ for fixed $v\in M$ and
$s\in\Q_p$ tending to zero. An $M$-linear differential with image
in $M_0$ is zero because $[M:M_0]>1$. Every partial derivative
vanishes, so the quotient is constantly its value $1$ at $t_0$.
This proves \eqref{eq-recon-unitexactpowers}.
\end{proof}

\subsection{The complete criterion and its fixed fields}

\begin{proof}[Proof of Theorem~\ref{thm-recon-unitcriterion}]
Fix a finite $E/K$ and a pinned morphism from a regular connected
affine pointed $E$-scheme to $\Gm$, with actual point function $f$.
We explain every replacement needed in the proof of
Theorem~\ref{thm-recon-henseliancriterion}. The stable kernel condition forces $\mu_\infty\subset\mathcal D\subset K$
by applying it over finite extensions containing each root of unity.
Since $p\notin\mathcal D$, every
finite extension is not separably closed, and the same CHW and
JTWY continuity inputs apply. Condition~\eqref{eq-recon-unitcriterion}
gives rational residues exactly by Lemma~\ref{lem-recon-rationalresidues}:
the curve norm evaluation at $t_0$ and $p^mt_0$ produces a relation
with $\kappa(p)$. On a principal open in affine space the Picard
group is zero. Clearing those rational residues and evaluating at
a basepoint gives \eqref{eq-recon-unitpowers} for every translated norm.

Lemma~\ref{lem-recon-unitnorm} supplies algebraic coefficient germs with
all the exact power relations \eqref{eq-recon-unitexactpowers}.
Lemma~\ref{lem-recon-powerdescent} makes the monic polynomial rational:
$P_g(T,Z)\in\overline\Q(T)[Z]$. On each principal open, its
translated Kummer class and the actual norm class have the same
geometric residues, and their arithmetic difference vanishes at
the normalizing basepoint. They are equal. As in
Lemma~\ref{lem-recon-normpolynomials}, unramifiedness removes codimension-one
zeros and poles, normality extends the unit, and injectivity of
cohomology from a dense open extends the class equality.
Consequently, at every good algebraic fibre $t$ and every algebraic
$c$ outside the finite exceptional sets,
\[
 P_t(c)/P_g(t,c)\in\mathcal D.
 \tag{\thesection.9}\label{eq-recon-unitglobalnorm}
\]
Interpolation makes the coefficients of $P_g$ regular at $t$.

All elements of $\mathcal D$ have valuation zero. If two monic polynomials
in \eqref{eq-recon-unitglobalnorm} differed, their quotient would have
a nonzero order at some algebraic finite point $z$. Evaluate at
$c=z+p^m$ as $m\to\infty$, avoiding the finitely many excluded
values. The quotient's valuation tends to plus or minus infinity,
contradicting \eqref{eq-recon-unitglobalnorm}. Thus the rational norm
polynomial gives every actual geometric fibre, with its
multiplicities. It is essential here that all algebraic target
constants are available.

The complete second-projection argument in the proof of
Theorem~\ref{thm-recon-henseliancriterion} now applies. The graph is
finite over a dense source open; a simultaneous generic projection
and its degree-$d$ norm bound the sum of the dominating component
degrees by $1$. The graph is therefore rational and single valued.
Galois equivariance descends its function; continuity along
henselian curves removes poles and recovers every remaining point
value. Normality gives a regular function, and the target
$\Gm$ makes it a unit. The CHW criterion on every regular connected
affine source identifies the full pinned morphism. All hypotheses
are stable under finite extension, proving the theorem.
\end{proof}

\begin{theorem}[Generic rational-unit fields]\label{thm-recon-unitgeneric}
For Haar-almost every pair in $N_u^2$, with the notation of
Proposition~\ref{prop-recon-unitkernel}, the fixed field $K=\overline\Q^H$
satisfies $\R(E)$ for every finite extension $E/K$. The rank-two
free-factor, slimness and ambient-core assertions of that proposition
hold simultaneously. Every finite extension of every subfield of
such a $K$ also satisfies $\R$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm-recon-unitcriterion} with $\mathcal D=W$ and
$M_0=\Q_p$, using \eqref{eq-recon-unitgerm}. The stable kernel is
Proposition~\ref{prop-recon-unitkernel}. Suppose
$\kappa_E(b)=\alpha\kappa_E(p)$ over a finite $E/K$ of degree $e$.
Norm and corestriction give
$\kappa_K(N_{E/K}b)=e\alpha\kappa_K(p)$.
The local scalar comparison of that proposition turns this into
\[
 \kappa_{F_v}(N_{E/K}b)-e\alpha\kappa_{F_v}(p)
                      \in\Q_p\kappa_{F_v}(u)
\]
for a finite number field $F\subset K$ containing the elements.
Apply the valuation normalized by $v_p(p)=1$. Since $u$ is a unit,
$e\alpha=v_p(N_{E/K}b)\in\Q$, so $\alpha\in\Q$.
Theorem~\ref{thm-recon-unitcriterion} applies. The subfield assertion
follows by the already proved algebraic descent,
Lemma~\ref{lem-recon-algebraicdescent}, and compositum with each finite
extension.
\end{proof}

This is another conditional full-measure family inside the exceptional
set of the torsion-kernel theorem: $N_u$ has infinite index and Haar
measure zero in $N$. It does not assert reconstruction for every
specified pair in $N_u^2$, nor for all remaining rank-two core-free
henselian fields. The finite-grid step above resolves the nondiscrete
norm-germ obstruction for this exact kernel; a kernel whose small germ is not contained in any finite local
field remains outside this criterion.

\section{A prescribed local subspace of unit classes}

Fix a number field $F\subset\overline\Q$ with chosen completion
$M_0$. The unit part of local rational Kummer cohomology is identified
by the logarithm with $M_0$, as a $\Q_p$-vector space. For any
$\Q_p$-linear subspace $U\subset M_0$, write $V_U$ for the subspace
of $H^1(G_{M_0},\Q_p(1))$ with valuation zero and logarithmic
coordinate in $U$. Put
\[
 \begin{split}
 N_F&=P\cap\ker\chi_p\cap G_F,\qquad P_F=P\cap G_F,\\
 N_U&=\bigcap_{\xi\in V_U}\ker(\xi|_{N_F}),\\
 \mathcal D_U&=\{b\in\overline\Q^\times:
              v_p(b)=0,\ \log_p(b)\in U\}.
 \end{split}
 \tag{\thesection.1}\label{eq-recon-localsubspace}
\]
The restriction in this definition is a well-defined homomorphism:
$N_F$ acts trivially on the Tate twist, so changing a cocycle by a
coboundary does not change its restriction. No basis of $U$ is part
of the definition.

\begin{theorem}[A fixed local unit subspace]\label{thm-recon-unitsubspace}
For each fixed $F,U$, Haar-almost every pair in $N_U^2$ generates
a closed subgroup $H$ which is a rank-two free factor of the original
wild inertia $P$, is slim, and satisfies
$\operatorname{Core}_{D'}(H\cap D')=1$ for every open subgroup
$D'$ of the ambient local decomposition group. Its fixed field
$K=\overline\Q^H$ is henselian and, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D_U,\qquad
 \kappa_E(b)=\alpha\kappa_E(p)\Longrightarrow\alpha\in\Q.
 \tag{\thesection.2}\label{eq-recon-subspacearithmetic}
\]
Moreover $\mathcal D_U$ is fixed pointwise by $N_U$ and contains
all radicals of its elements, and its sufficiently small germ at
$1$ is contained in $M_0$. Consequently $\R(E)$ holds over every
finite extension of every algebraic subfield of $K$.
\end{theorem}

The measure-one set is selected for each fixed $F,U$. No simultaneous
intersection over all uncountably many subspaces $U$ is asserted.
The theorem permits subspaces not generated by logarithms of
algebraic units.

\begin{proof}
Choose a $\Q_p$-basis of $V_U$, of dimension $r$. By
Lemma~\ref{lem-recon-localkummer}, its restrictions to $N_F$ are linearly
independent continuous characters. Their joint image is a compact
full lattice $\Lambda_U\subset\Q_p^r$, and
$N_F/N_U\simeq\Lambda_U$. Indeed a compact additive subgroup is a
$\Z_p$-lattice in its span, and a smaller span would give a linear
relation among the characters. For $g\in G_{M_0}$ and $n\in N_F$,
the cocycle identity gives
\[
 \xi(gng^{-1})=\chi_p(g)\xi(n).
\]
Thus $N_U$ is normal in $G_{M_0}$ and in $P_F$; normality in all
of $P$ is not required.

For a finite local extension $M/M_0$, the image of
$N_F\cap G_M$ in $\Lambda_U$ still has full rank. A character
vanishing on $N_U\cap G_M$ factors through this lattice and is a
$\Q_p$-linear combination of the chosen characters. The injective
local restriction lemma therefore gives the exact kernel
\[
 \ker\bigl(H^1(G_M,\Q_p(1))\to
       \Hom(N_U\cap G_M,\Q_p(1))\bigr)
       =\operatorname{res}_{M/M_0}(V_U).
 \tag{\thesection.3}\label{eq-recon-subspacelocalkernel}
\]
Its algebraic Kummer elements are exactly those with valuation zero
and logarithm in $U$.

We verify pointwise fixedness, which does not follow merely from
rational vanishing on an open subgroup. If $b\in\mathcal D_U$,
choose finite Galois $M/M_0$ containing $b$. Since
$\log_p b\in M_0$, every ratio $\sigma(b)/b$ is a root of unity
in $M$. A common exponent gives $\beta=b^m\in M_0\cap\overline\Q$.
Its local Kummer class belongs to $V_U$, so its restriction to
$N_U$ is zero. That integral restriction is a homomorphism into the
torsion-free module $\Z_p(1)$, hence rational vanishing makes it
zero integrally. Therefore $N_U$ fixes all compatible $p$-power
roots of $\beta$. It fixes prime-to-$p$ roots as well: it is pro-$p$,
fixes all roots of unity, and its action on such a root is a
homomorphism to a finite prime-to-$p$ group. Thus it fixes $b$ and
all its radicals. The logarithmic definition also directly shows
that $\mathcal D_U$ is divisible.

For each algebraic $b\notin\mathcal D_U$, choose a finite Galois
number field over $F$ containing $b$ and its conjugates.
Equation~\eqref{eq-recon-subspacelocalkernel} makes the Kummer character
nonzero on the corresponding open normal subgroup of $N_U$.
Lemma~\ref{lem-recon-affinecomplements} shows that it remains nonzero on
its intersection with $H$ for almost every pair. Countably many
number fields and algebraic elements give one full-measure set.
If a class vanished over a finite $E/K$, the character would vanish
on a finite-index subgroup of that intersection, hence everywhere
because $\Q_p$ is torsion-free. This proves the stable kernel in
\eqref{eq-recon-subspacearithmetic}; the reverse inclusion follows from
the fixed divisibility just proved.

Condition now on both generators fixing a number field $L$ containing
$F$ and the elements in a proposed scalar relation. Two independent
local characters modulo $\operatorname{res}(V_U)$ have full lattice
image in $\Q_p^2$. Their two Haar evaluations have nonzero determinant
almost surely, as in Proposition~\ref{prop-recon-wildarithmetic}.
Countably many algebraic pairs and fields give simultaneous rank
preservation, without enumerating scalar coefficients. Since
$\kappa(p)$ has nonzero valuation, a global relation
$\kappa_K(b)=\alpha\kappa_K(p)$ forces
\[
 \kappa_{L_v}(b)-\alpha\kappa_{L_v}(p)
                  \in\operatorname{res}(V_U)
\]
with the specified $\alpha$. Valuation gives $\alpha=v_p(b)\in\Q$.
For finite $E/K$, norm and corestriction first multiply the coefficient
by $[E:K]$, so it is again rational.

The quotient $P_F/N_U$ is an extension of the finitely generated
cyclotomic image by the rank-$r$ lattice $\Lambda_U$. Its finite
generation makes the image of $N_U$ have finite codimension in
$P_F/\Phi(P_F)$, and then in $P/\Phi(P)$ because $P_F$ is open.
The primitive-pair and projective-section proof of
Proposition~\ref{prop-recon-wildfreefactor} therefore gives a rank-two
free factor of the original $P$ almost surely. The same malnormality
argument gives every ambient-open core and slimness. The fixed field
is algebraic over the henselian field fixed by $G_{M_0}$, so it is
henselian.

Finally, if $b\in\mathcal D_U$ and $v_p(b-1)>1/(p-1)$, then
\[
 b=\exp(\log_p b)\in M_0,
\]
since $\log_p b\in U\subset M_0$ and the exponential converges
there. Theorem~\ref{thm-recon-unitcriterion} applies with
$\mathcal D=\mathcal D_U$. Algebraic descent and compositum with a
finite extension give the asserted subfield conclusion.
\end{proof}

\begin{corollary}[An arbitrary algebraic unit]\label{cor-recon-algebraicunit}
Let $a\in\overline\Q^\times$ have $v_p(a)=0$ and not be a root of
unity. Choose a number field $F$ containing $a$ and put
\[
 N_a=\ker(\kappa_a|_{N\cap G_F}),\qquad
 W_a=\{b\in\overline\Q^\times:v_p(b)=0,
                   \log_p(b)\in\Q_p\log_p(a)\}.
\]
For Haar-almost every pair in $N_a^2$, its generated subgroup and
fixed field have all the group and reconstruction properties of
Theorem~\ref{thm-recon-unitsubspace}, and the stable rational Kummer kernel
is $W_a$.
\end{corollary}
\begin{proof}
Take $U=\Q_p\log_p(a)\subset F_v$. The local Kummer coordinates
identify $V_U=\Q_p\kappa_{F_v}(a)$, so the two definitions of the
common kernel agree.
\end{proof}

For $U=0$ the theorem recovers the roots-of-unity kernel.
For $U=M_0$, it gives the kernel of all algebraic units whose suitable
power belongs to $M_0\cap\overline\Q$: this is the same finite
root-of-unity-ratio argument used in the proof. Spans of finitely
many algebraic unit logarithms give their simultaneous radical
families. In particular $W_a$ need not equal $\mu_\infty a^\Q$.
Together with Theorem~\ref{thm-recon-radicalgeneric}, the corollary supplies
a conditional Haar-generic reconstruction family attached to every
fixed nonzero algebraic parameter; torsion parameters give the
cyclotomic-wild case of Theorem~\ref{thm-recon-wildreconstruction}. Every specified pair outside the full-measure
sets remains open.

\subsection{Why Picard--Tate vanishing is not assumed}

The criterion concerns classes pulled back by actual pinned morphisms.
It does not assert that all cohomology of an arbitrary affine source
comes from units. The following example makes that distinction concrete.

\begin{proposition}[A Picard--Tate caution]\label{prop-recon-picardcaution}
There is a henselian field $K\subset\overline\Q$ satisfying all
hypotheses of Theorem~\ref{thm-recon-unitcriterion} for $p=5$ and
$\mathcal D=\mu_\infty$, and a smooth connected affine pointed
$K$-curve $C$ with $T_5\operatorname{Pic}(C)\simeq\Z_5^2$.
\end{proposition}
\begin{proof}
Use the chosen local decomposition group $D=G_{\Q_5}$, let
$N=\overline{[D,D]}$, and put $K=\overline\Q^N$.
It is henselian and contains all roots of unity. For every open
$H\subset N$ there is an open $J\subset D$ with $J\cap N=H$:
choose open normal $V\subset D$ with $V\cap N\subset H$ and
take $J=HV$. One may then intersect $J$ with the stabilizers of
any finitely many elements fixed by $H$.

The quotient $J/H$ is abelian and its cyclotomic character is
nontrivial. Therefore $H^1(J/H,\Q_5(1))=0$. Indeed, for a
cocycle $z$ on an abelian group and an element $a$ with
$\chi(a)\ne1$, commutativity gives
\[
 z(b)=(\chi(b)-1)\frac{z(a)}{\chi(a)-1},
\]
a coboundary. Inflation--restriction makes
$H^1(J,\Q_5(1))\to H^1(H,\Q_5(1))$ injective.
Given a finite $E/K$ and $b\in E^\times$, choose $J$ as above
for $H=G_E$, also fixing $b$. It is the Galois group of a finite
local field containing $b$. Local Kummer theory now shows
$\ker\kappa_E=\mu_\infty$ and that
$\kappa_E(b)=\alpha\kappa_E(5)$ forces
$\alpha=v_5(b)\in\Q$. The roots of unity are uniformly isolated
at $1$, so the finite-local-germ condition holds as well.

Let $F_0=\overline\Q\cap\Q_5$. On
$A:y^2=x^3-x$ over $F_0$, the endomorphism
$[i](x,y)=(-x,iy)$ is defined over $F_0$, since $i\in\Q_5$.
The Galois action on $V_5A$ commutes with $[i]$. Its two distinct
eigenvalues $i,-i$ have abelian centralizer, so the image of $D$
on $T_5A$ is abelian. Thus $N$ acts trivially and
$A[5^\infty]\subset A(K)$.
For $C=A_K\setminus\{O\}$, divisor localization and the rational
origin give
\[
 \operatorname{Pic}(C)
 =\operatorname{Pic}(A_K)/\Z[O]
 \simeq\operatorname{Pic}^0(A_K)\simeq A(K).
\]
Hence $T_5\operatorname{Pic}(C)\simeq\Z_5^2$.
The point $(0,0)$ lies on $C$. Every regular unit on $C$ is
constant, since its divisor is supported at $O$ and has degree zero.
\end{proof}

The proposition rules out only a shortcut through Picard--Tate
vanishing. It does
not assert that an arbitrary class is the pullback of the coordinate
class under a pinned morphism, and gives no counterexample to
reconstruction. In the proof above, the Picard group is made zero
only on principal affine opens of the target of a finite projection.

\section{Arbitrary local Kummer constraints}

The finite-grid argument only uses the small local germ of the
Kummer kernel. We now remove the valuation-zero condition on the
whole kernel. A single nonzero Kummer class whose scalar relations
are rational replaces the uniformizer. An unramified unit supplies
such a class for every fixed local cohomology subspace.

\begin{theorem}[A finite local germ with a scalar test]
\label{thm-recon-generalgermcriterion}
Let $K\subset\overline\Q$ be henselian for the chosen valuation.
Let $\mathcal D\subset K^\times$ be a subgroup, and suppose
\[
 \mathcal D\cap\{z:v_p(z-1)>r_0\}\subset M_0
\]
for some finite local $M_0/\Q_p$ and real $r_0$.
Assume there is $a\in K^\times$ such that every finite $E/K$
satisfies
\begin{equation}\label{eq-recon-generalcriterion}
 \ker\kappa_E=\mathcal D,\qquad \kappa_E(a)\ne0,\qquad
 \kappa_E(b)=\alpha\kappa_E(a)\Longrightarrow\alpha\in\Q
 \quad(b\in E^\times,\ \alpha\in\Q_p).
\end{equation}
Then $\R(E)$ holds for every finite extension $E/K$.
No valuation restriction on $\mathcal D$ or $a$ is required.
\end{theorem}
\begin{proof}
Fix a finite $E/K$ and a pinned morphism from a regular connected
affine pointed $E$-scheme to $\Gm$, with actual point function $f$.
The stable kernel again forces $\mu_\infty\subset\mathcal D$
and makes every radical of each element of $\mathcal D$ belong
to $\mathcal D$. Nonzero $\kappa_E(a)$ excludes a separably
closed field, so Lemma~\ref{lem-recon-henseliancontinuity} applies.

We verify the two changes in the proof of
Theorem~\ref{thm-recon-unitcriterion}. First, in the boundary-residue
argument of Lemma~\ref{lem-recon-rationalresidues}, the class on the
punctured parameter line has form $\beta+\rho\kappa(T)$.
Choose a good nonzero value $t_0$ and $n>0$ such that
$t_0a^n$ is also good. Such $n$ exists: $a$ is not torsion,
and only finitely many values are excluded. The quotient of
actual norm values at these two fibres has Kummer class
$n\rho\kappa_E(a)$. The scalar test gives $n\rho\in\Q$,
hence $\rho\in\Q$. The curve trace isolates each boundary
residue, and transverse curves give the same result in every
dimension. No convergence of $a^n$ is needed.

On a principal open of the affine parameter space the Picard group is zero. The residue
calculation, subtraction of an actual basepoint value and clearing
of denominators therefore give the translated identities of
Lemma~\ref{lem-recon-unitnorm}. That lemma uses only the finite local
germ of $\mathcal D$, so it gives algebraic norm germs in the
original coordinates and all their exact power relations.
Lemma~\ref{lem-recon-powerdescent} gives a rational monic polynomial
$P_g(T,Z)$. The residue and basepoint comparison in
Lemma~\ref{lem-recon-normpolynomials} gives the global cohomology
identity on each principal open. Vanishing of the residue at a
codimension-one point of the larger normal open removes any zero
or pole there, and injectivity under restriction to a dense open
extends the identity. Thus at each good geometric fibre $t$,
\begin{equation}\label{eq-recon-generalactualratio}
 R(c):=\frac{P_t(c)}{P_g(t,c)}\in\mathcal D
\end{equation}
for every algebraic $c$ outside a finite set. Interpolation makes
the coefficients of $P_g$ regular at $t$.

The second change identifies these two actual polynomials without
using valuations of elements of $\mathcal D$. They are monic of
the same degree, so $R(Z)\to1$ as $Z$ tends $p$-adically to
infinity. Choose a finite local $M$ containing $M_0$ and all
coefficients, and enlarge it so that $[M:M_0]>1$.
On a sufficiently small $M$-disk about $w=0$, $R(1/w)$ is
analytic, with value $1$ at zero. For every nonzero algebraic
$w$ there, \eqref{eq-recon-generalactualratio} and the small-germ
condition put its value in $M_0$. Such $w$ are dense in $M$,
and $M_0$ is closed, so the whole disk maps into $M_0$.
Its differential in any direction $v\in M$ lies in $M_0$:
take the difference quotient along increments $sv$ with
$s\in\Q_p$ tending to zero. But the differential is $M$-linear,
and a nonzero such map has image all of $M$. It is therefore
zero everywhere. Characteristic zero makes the power series
constant, with value $1$. Consequently $R=1$ as a rational
function, proving equality of the actual norm polynomials.

The complete second-projection argument in the proof of
Theorem~\ref{thm-recon-henseliancriterion} now gives a single graph
of degree one. Equivariance descends the function; continuity
along henselian curves removes poles and recovers every remaining
point value. Its actual values in $\mathbb G_m$ make the regular
function a unit. The exact point-function criterion
\cite[Theorem~4.18(5)]{CHW} gives $\R(E)$. All hypotheses and
arguments persist over every finite extension, as required.
\end{proof}

\begin{lemma}[An unramified scalar-testing unit]
\label{lem-recon-unramifiedanchor}
For every finite local $M_0/\Q_p$ there are a cyclic unramified
extension $L/M_0$ of degree $5$, a generator $\sigma$, and an
algebraic unit $a\in L\cap\overline\Q$ fixed by the original $P$
such that the three numbers
\[
 \log_p\frac{\sigma^i(a)}a,\qquad i=1,2,3,
\]
are linearly independent over $\Q$.
If $M/M_0$ is finite Galois and contains $L$ and an algebraic
$b$, and
\[
 \kappa_M(b)-\alpha\kappa_M(a)
       \in\operatorname{res}_{M/M_0}H^1(G_{M_0},\Q_p(1)),
 \qquad\alpha\in\Q_p,
\]
then $\alpha\in\Q$.
\end{lemma}
\begin{proof}
Let $f$ be the residue degree of $M_0/\Q_p$. Choose the algebraic
$\theta$ in the unramified extension of $\Q_p$ of degree $5f$,
with residue not in its degree-$f$ subfield, and let $L$ be its
compositum with $M_0$. Then $L/M_0$ has degree $5$, and both
$\theta$ and its $\sigma$-conjugates are fixed by the original $P$.
For large $m$, set $b_0=1+p^m\theta$ and
$a=b_0/\sigma(b_0)$. It is a nonidentity element of the
logarithm--exponential inverse disk and has norm one. Thus
$x=\log_p(a)$ is nonzero and has trace zero. The minimal
polynomial of $\sigma$ on the cyclic $\Q$-span of $x$ is
$\Phi_5$: it divides this polynomial, which is irreducible over
$\Q$. The vectors $(\sigma^i-1)x$, $i=1,2,3$, are independent,
since a nonzero polynomial of degree at most three cannot be
divisible by $\Phi_5$. No irreducibility over $\Q_p$ is used.

Lift the first three powers of $\sigma$ to $\operatorname{Gal}(M/M_0)$
and subtract the conjugate local Kummer relations. The class
restricted from $M_0$ cancels, giving
\[
 \log_p\frac{\sigma^i(b)}b
       =\alpha\log_p\frac{\sigma^i(a)}a\qquad(i=1,2,3).
\]
Every displayed ratio is a unit. Raise them to one common integer
power whose prime-to-$p$ part kills their residue roots of unity,
and then to a sufficiently large $p$-power. All logarithms and
their $\alpha$-multiples are now in the exponential convergence
disk, with algebraic exponentials. If $\alpha\notin\Q$, the
three independent logarithms and the two independent multipliers
$1,\alpha$ contradict Lang's $p$-adic six-exponentials theorem,
in the precise form recorded in \cite[Theorem~1, p.~15-02]{LangSerre}.
Thus $\alpha\in\Q$.
\end{proof}

Fix a number field $F$ with chosen completion $M_0$, and let
$V\subset H^1(G_{M_0},\Q_p(1))$ be any $\Q_p$-linear subspace.
It need not lie in the unit subspace or be spanned by classes of
algebraic elements. With $N_F=N\cap G_F$, define
\begin{equation}\label{eq-recon-generalsubspace}
 N_V=\bigcap_{\xi\in V}\ker(\xi|_{N_F}).
\end{equation}
For algebraic $b$, put $b\in\mathcal D_V$ when
$\kappa_M(b)\in\operatorname{res}_{M/M_0}V$ in some finite local
$M/M_0$ containing $b$. This is independent of the finite
extension chosen, by restriction--corestriction injectivity.

\begin{theorem}[Any fixed local Kummer subspace]
\label{thm-recon-generalsubspace}
For each fixed $F,V$, Haar-almost every pair in $N_V^2$ generates
a closed subgroup $H$ which is a rank-two free factor of the
original $P$, is slim, and satisfies
$\operatorname{Core}_{D'}(H\cap D')=1$ for every open ambient
local subgroup $D'$. Its fixed field $K=\overline\Q^H$ is
henselian, and for every finite $E/K$ its rational Kummer kernel
is exactly $\mathcal D_V$.
This subgroup is fixed pointwise by $N_V$, contains every radical
of each of its elements, and has a sufficiently small germ at
$1$ contained in $M_0$. The unit $a$ in
Lemma~\ref{lem-recon-unramifiedanchor} lies in $K$ and satisfies all
the scalar conditions of Theorem~\ref{thm-recon-generalgermcriterion}.
Consequently every finite extension of every subfield of $K$
satisfies $\R$.
\end{theorem}
\begin{proof}
Choose a basis $\xi_1,\ldots,\xi_s$ of $V$.
Lemma~\ref{lem-recon-localkummer} makes its restriction to $N_F$
linearly independent. Its joint image is a full compact
$\Z_p$-lattice $\Lambda\subset\Q_p^s$, and
$N_F/N_V\simeq\Lambda$. On every open subgroup $N_F\cap G_M$
the image has finite index in $\Lambda$. A character vanishing
on $N_V\cap G_M$ factors through this lattice, hence is a
$\Q_p$-linear combination of the basis characters. Therefore
\begin{equation}\label{eq-recon-generalrestrictionkernel}
 \ker\bigl(H^1(G_M,\Q_p(1))\longrightarrow
       \Hom(N_V\cap G_M,\Q_p)\bigr)
       =\operatorname{res}_{M/M_0}V.
\end{equation}
The cocycle formula
$\xi(gng^{-1})=\chi_p(g)\xi(n)$, for $g\in G_{M_0}$ and
$n\in N_F$, makes $N_V$ normal in $G_{M_0}$ and in $P_F$.
No normality in all of $P$ is required.

We check actual fixedness of $\mathcal D_V$.
For $b\in\mathcal D_V$, enlarge $M/M_0$ to be Galois and
contain $b$. Its local class is invariant under
$\operatorname{Gal}(M/M_0)$, so every ratio $\tau(b)/b$ has
zero local Kummer class and is a root of unity. A common exponent
makes $\beta=b^n$ belong to $M_0\cap\overline\Q$.
Its class belongs to $V$ by injectivity of local restriction.
On $N_V$ its integral Kummer homomorphism has values in the
torsion-free group $\Z_p(1)$; rational vanishing therefore
makes it zero. All $p$-power roots of $\beta$ are fixed.
Pro-$p$ness and fixed roots of unity give all prime-to-$p$ roots
as well. Hence $b$ and every radical of $b$ are fixed.
The same invariant-class calculation gives
$\log_p(b)\in M_0$, with the branch $\log_p(p)=0$.
If $b$ is sufficiently close to $1$, then
$b=\exp(\log_p b)\in M_0$, proving the small-germ assertion.

For every algebraic $b\notin\mathcal D_V$,
\eqref{eq-recon-generalrestrictionkernel} gives a nonzero character
on the appropriate open normal subgroup of $N_V$.
Lemma~\ref{lem-recon-affinecomplements} makes it nonzero on the
intersection with $H$ for almost every pair. Countably many
finite Galois number fields and elements give one Haar-full
set. If its restriction vanished over a finite $E/K$, it would
vanish on an open subgroup of that intersection and hence
everywhere, since $\Q_p$ is torsion-free. This contradiction
proves the stable kernel assertion; the reverse inclusion follows
from the fixed divisibility just proved.

The two-character determinant argument of
Proposition~\ref{prop-recon-wildarithmetic} also applies modulo $V$.
Condition on both generators fixing a number field containing
$F,b,c$. Evaluation on their two-dimensional character span
is injective almost surely. Thus every global scalar relation
$\kappa_K(b)=\alpha\kappa_K(c)$ gives
\[
 \kappa_M(b)-\alpha\kappa_M(c)
              \in\operatorname{res}_{M/M_0}V
\]
with the same scalar. The exceptional union is countable over
fields and element pairs; scalars are not enumerated.

Wild inertia fixes the unramified unit $a$ of
Lemma~\ref{lem-recon-unramifiedanchor}, so $a\in K$.
Its local class cannot be restricted from $M_0$: its nonzero
logarithm has trace zero and is not fixed by the cyclic
unramified group. Hence $a\notin\mathcal D_V$.
Apply that lemma to the displayed scalar comparison with $c=a$;
it gives $\alpha\in\Q$. For finite $E/K$, norm and corestriction
multiply the scalar by $[E:K]$, so it is again rational.
The stable kernel also makes $\kappa_E(a)\ne0$.

Finally $P_F/N_V$ is an extension of the finitely generated
cyclotomic image by $\Lambda$. Its finite generation makes
the image of $N_V$ have finite codimension in
$P_F/\Phi(P_F)$ and hence in $P/\Phi(P)$.
The primitive-pair and projective-section proof of
Proposition~\ref{prop-recon-wildfreefactor} gives a rank-two free
factor of $P$ almost surely. Malnormality gives every ambient
core and slimness. The fixed field is algebraic over a
henselian local fixed field, hence is henselian.
Theorem~\ref{thm-recon-generalgermcriterion} now proves reconstruction,
and Lemma~\ref{lem-recon-algebraicdescent} supplies the subfield claim.
\end{proof}

For the valuation-zero subspace with logarithmic coordinate $U$,
this is Theorem~\ref{thm-recon-unitsubspace}. Taking
$V=\Q_p\kappa_{M_0}(a)$ for an algebraic $a$ of nonzero valuation
gives $\mathcal D_V=\mu_\infty a^\Q$: valuation makes the
proportionality coefficient rational, and the remaining local
Kummer class is torsion. Thus the prescribed-radical families
are included as well. The full local cohomology subspace is
also allowed. All measure-one assertions are for each fixed
$F,V$; no simultaneous assertion over uncountably many subspaces
or every specified pair follows.

\section{Pairs in the wild commutator subgroup}

This section treats a family whose generators have zero image in the
Frattini quotient of wild inertia. Thus its free-factor assertion takes
place in a smaller group. Put $S=\overline{[P,P]}$, the closed
commutator subgroup of $P$, and give $S$ its normalized Haar measure.

\begin{lemma}\label{lem-recon-commutatorrestriction}
For every finite local field $M/\Q_p$, restriction is injective:
\[
 H^1(G_M,\Q_p(1))\longrightarrow
 \operatorname{Hom}_{\rm cont}(S\cap G_M,\Q_p(1)).
\]
\end{lemma}
\begin{proof}
Write $P_M=P\cap G_M$ and $S_M=S\cap G_M$.
The quotient $P_M/S_M$ embeds in the abelian group $P/S$,
and its cyclotomic character is nontrivial. Indeed,
$\chi_p(P_M)$ is infinite because the local cyclotomic
$p$-power tower is infinitely wildly ramified.

A cocycle whose restriction to $S_M$ vanishes descends on $P_M$
to that abelian quotient. Commuting two elements gives
\[
 (\chi_p(z)-1)c(g)=(\chi_p(g)-1)c(z).
\]
Choosing $z$ with $\chi_p(z)\ne1$ makes the cocycle a coboundary
on $P_M$. Subtract it, so that $c$ vanishes on $P_M$.
Normality and the two expressions for $c(zg)$ now give
$(\chi_p(z)-1)c(g)=0$ for every $g\in G_M$.
Thus $c=0$. Since $S_M$ acts trivially on the coefficient,
zero restriction in cohomology is precisely zero restriction
of this cocycle, which proves the assertion.
\end{proof}

\begin{proposition}\label{prop-recon-commutatorarithmetic}
For Haar-almost every $(\sigma_1,\sigma_2)\in S^2$, put
$H=\overline{\langle\sigma_1,\sigma_2\rangle}$ and
$K=\overline\Q^H$. Every finite extension $E/K$ satisfies
\[
 \ker\kappa_E=\mu_\infty,
 \qquad
 \kappa_E(b)=\alpha\kappa_E(p)\Longrightarrow\alpha\in\Q.
\]
\end{proposition}
\begin{proof}
For each finite Galois number field $F$ and nontorsion
$b\in F^\times$, Lemma~\ref{lem-recon-commutatorrestriction} gives
a nonzero Kummer character on the open normal subgroup
$S\cap G_F$. Lemma~\ref{lem-recon-affinecomplements}, applied to $S$,
makes this character nonzero on $H\cap G_F$ almost surely.
There are countably many $F,b$, so the assertions hold
simultaneously. If $E/K$ is finite, choose $F$ containing
$b$ and algebraic generators of $E/K$. Then $H\cap G_F\subset G_E$,
so a zero class over $E$ would contradict that assertion.
Conversely, $S$ fixes all roots of unity: $P$ fixes those of
order prime to $p$, and $\chi_p$ kills $S$.
Their compatible $p$-power roots belong to $K$, proving the
kernel equality.

For the scalar assertion, fix a number field $F$ and two
independent local Kummer classes. Their restrictions to
$S\cap G_F$ are independent by the lemma, with joint image
a full lattice in $\Q_p^2$. Conditional on both generators
belonging to this open subgroup, their two evaluations have
nonzero determinant almost surely. A nonzero polynomial has
a null zero set in a full $p$-adic lattice. Intersect these
assertions over the countably many fields and element pairs.

If $b\in K^\times$ and $\kappa_K(b)=\alpha\kappa_K(p)$,
take $F=\Q(b)\subset K$. Both generators fix $F$.
The determinant assertion makes the local classes dependent:
$\kappa_{F_v}(b)=\beta\kappa_{F_v}(p)$.
The kernel equality shows that $\kappa_K(p)\ne0$, so
$\beta=\alpha$. Local valuation gives
$\alpha=v_p(b)\in\Q$. Finally corestriction of a relation
over a finite $E/K$ gives
\[
 \kappa_K(\operatorname{Norm}_{E/K}b)
 =[E:K]\alpha\kappa_K(p).
\]
The base-field conclusion makes $\alpha$ rational.
\end{proof}

\begin{proposition}\label{prop-recon-commutatorgroup}
For Haar-almost every pair in $S^2$, its generated closed
subgroup $H$ is a rank-two free factor of $S$, is slim, and
satisfies $\operatorname{Core}_{D'}(H\cap D')=1$ for every
open $D'\subset D$. It is contained in $\Phi(P)$ and is not
a nontrivial free factor of $P$. Moreover $[N:S]=\infty$.
\end{proposition}
\begin{proof}
The closed-subgroup theorem makes $S$ free pro-$p$
\cite[Corollary 3.12.5, p.~13]{Ribes}.
We verify its infinite rank explicitly. Choose a convergent
free basis $x_0,x_1,\ldots$ of $P$.
For each $i\ge1$, map $x_0$ to $1+E_{12}$,
$x_i$ to $1+E_{23}$, and the other basis elements to $1$
in the upper-unitriangular group $\operatorname{UT}_3(\Fp)$.
The map is continuous, and its restriction to $S$ is a
character $\eta_i:S\to\Fp$, since the target commutator
group is $\{1+tE_{13}:t\in\Fp\}$. With
$[x,y]=xyx^{-1}y^{-1}$ one has
\[
 \eta_i([x_0,x_j])=\delta_{ij}.
\]
Thus $S$ has infinite rank, also when $p=2$.
It is countably based as a closed subgroup of $P$.

Two Haar elements have independent Frattini images almost
surely. Indeed, in dimension $r$ their probability of
independence is $(1-p^{-r})(1-p^{1-r})$, tending to one.
The convergent-basis and projective-section argument in
Proposition~\ref{prop-recon-wildfreefactor} applies to this free
group $S$ and extends the pair to a free basis. Hence $H$
is a rank-two free factor of $S$.

For open $D'\subset D$, the group $S\cap D'$ is open in
$S$ and cannot be contained in $H$. Otherwise $H$ would be
open in $S$ and its finite generating set, together with
finitely many coset representatives, would generate $S$.
Choose $u\in(S\cap D')\setminus H$. Free-factor
malnormality \cite[Theorem 5, p.~4]{HerfortZalesskii} gives
\[
 \operatorname{Core}_{D'}(H\cap D')
 \subset H\cap uHu^{-1}=1.
\]
The same nonabelian free-group argument as in
Proposition~\ref{prop-recon-wildfreefactor} makes every open
subgroup of $H$ center-free, proving slimness.

Finally $S\subset\Phi(P)$, whereas a nontrivial free factor
of $P$ has nonzero injective Frattini image. Thus $H$ is not
such a factor. The image of $N$ in $P/\Phi(P)$ has finite
codimension and is infinite-dimensional, while $S$ has zero
image. Consequently $[N:S]=\infty$.
\end{proof}

\begin{theorem}\label{thm-recon-commutatorreconstruction}
For Haar-almost every pair in $S^2$, its fixed field
$K=\overline\Q^H$ is henselian, contains $\mu_\infty$,
has the slim core-free rank-two group in
Proposition~\ref{prop-recon-commutatorgroup}, and satisfies
$\R(E)$ for every finite extension $E/K$.
Every finite extension of every subfield of $K$ also
satisfies $\R$.
\end{theorem}
\begin{proof}
The field $K$ is algebraic over the henselian fixed field
of $D$, hence henselian. Intersect the two full-measure
sets of the preceding propositions and apply
Theorem~\ref{thm-recon-henseliancriterion}.
The subfield assertion is the algebraic-descent argument
of Corollary~\ref{cor-recon-subfields}.
\end{proof}

This family is Haar-null in $N^2$ and has zero Frattini
image in $P$. The theorem therefore treats specified
families outside the original free-factor conclusion
without claiming a result for every pair in $S^2$.

\section{A kernel germ in the completed unramified field}

The small field containing the kernel germ need not be finite over
$\Q_p$. The following extension retains an explicit hypothesis on
its algebraic constants; this supplies one finite point field for
the continuity argument.

\begin{theorem}\label{thm-recon-completedunramified}
Let $C$ be the completion of $\Q_p^{\mathrm{nr}}$ in $\mathbf C_p$,
and put $B=C\cap\overline\Q$. Let $K\subset\overline\Q$ be henselian
and contain $B$. Suppose $\mathcal D\subset K^\times$ is a subgroup,
its sufficiently small germ at $1$ is contained in $C$, and some
$a\in K^\times$ satisfies, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D,\qquad \kappa_E(a)\ne0,\qquad
 \kappa_E(b)=\alpha\kappa_E(a)\Longrightarrow\alpha\in\Q
 \quad(b\in E^\times,\ \alpha\in\Q_p).
\]
Then $\R(E)$ holds for every finite $E/K$, and for every finite
extension of every subfield of $K$.
\end{theorem}

\begin{proof}
We verify all changes to the finite-local-germ proof. The field
$C$ is complete with value group $\Z$ and residue field
$\overline{\mathbf F}_p$. The field $B$ is dense: finite unramified
extensions of $\Q_p$ are generated by prime-to-$p$ roots of unity,
and their number fields are dense. It is henselian, since a Hensel
root in $C$ of a polynomial over $B$ is algebraic over $\Q$ and
hence lies in $B$.

Choose a finite Galois number field $F$ and put $M=CF$. This is a
finite Galois extension of $C$ and has a $C$-basis in $F$.
In fact
\[
 M\cap\overline\Q=BF.                                      \tag{\thesection.1}\label{eq-recon-legacy-19-1}
\]
For an algebraic basis $b_i$, every entry of its trace matrix is
both algebraic and in $C$, hence in $B$. The matrix is nonsingular,
so its trace-dual basis $b_i^\vee$ lies in $BF$. The coordinate
$\operatorname{Tr}_{M/C}(xb_i^\vee)$ of an algebraic $x\in M$
lies in $B$, proving \eqref{eq-recon-legacy-19-1}. It also proves that scalar coordinates
and basis multiplication constants of algebraic data are algebraic.
The field $BF$ is dense in $M$. Since $B\subset K$, a single finite
extension $EF/E$ contains every algebraic point of $M$ and of the
split analytic branches used below. We do not require a finite
number field to be dense in $C$.

There is no nontrivial unramified extension of $C$. Instead choose
a prime $\ell\ge3$ different from $p$, put $\theta=p^{1/\ell}$,
and use $L=C(\theta)$. Since $\mu_\ell\subset C$ and
$T^\ell-p$ is Eisenstein, $L/C$ is cyclic of degree $\ell$.
For degree $d$, choose $J\ge2d$ and the grid
\[
 \mathcal A=\{s+i+j\theta:0\le i,j\le J\},\qquad s\in\Q,
                                                               \tag{\thesection.2}\label{eq-recon-legacy-19-2}
\]
avoiding the finitely many forbidden values. For an automorphism
$\sigma$ nontrivial on $L$, the forms $s+i+j\theta$ and
$s+i+j\sigma\theta$ are independent. Thus the finite-grid lemma
still holds: cross multiplication has degree at most $2d-1$ in
each variable; interpolation gives an identity in two independent
variables; properness at infinity forces both tangent numerators
to be zero. There are at least two nonidentity restrictions to
$L$, so after excluding any one source block the off-diagonal
derivative argument still has a comparison block available.

Fix a finite $E/K$ and a pinned morphism from a regular connected
affine pointed $E$-scheme to $\Gm$. The stable kernel implies
$\mu_\infty\subset\mathcal D$; nonzero $\kappa_E(a)$ excludes
separably closed fields. The continuity lemma therefore applies
on every fixed finite extension. The rational-residue proof of
Theorem~\ref{thm-recon-generalgermcriterion} is unchanged: norm values
at $t_0,t_0a^n$ make each isolated boundary residue rational.
On a principal open of the affine parameter space the Picard group is zero. Hence every
finite projection gives actual normalized equations
\[
 P_t(c)^{N_c}/R_c(t)\in\mathcal D,\qquad
 R_c\in\overline\Q(T)^\times,\quad N_c>0,                       \tag{\thesection.3}\label{eq-recon-legacy-19-3}
\]
whose initial quotient is $1$, for every good algebraic $c$.

Choose $F$ containing all grid constants, coefficients, initial
values and split-branch data for these finitely many equations.
Then $M=CF$ contains $L$. By \eqref{eq-recon-legacy-19-1}, all algebraic points in a
small $M$-ball lie in one finite arithmetic extension. Continuity
and the small-germ hypothesis put the normalized quotients in
$C$. The unique nearby inverse of the power map, whose derivative
is nonzero, puts each actual $P_t(c)$ in $M$. Interpolation puts
all actual polynomial coefficients in $M$.

Express the non-scalar coordinates of \eqref{eq-recon-legacy-19-3} in an algebraic
$C$-basis of $M$ and clear denominators. The resulting polynomial
system has coefficients in $B$, by the trace argument. Its
vertical Jacobian is injective by \eqref{eq-recon-legacy-19-2}, exactly as in
Lemma~\ref{lem-recon-unitnorm}. A square nonsingular subsystem gives a
unique analytic branch over $C$. The implicit-function theorem
here uses completeness only: invert the constant Jacobian and
shrink the polydisk so the nonlinear remainder is a strict
contraction. The branch is algebraic over the scalar-coordinate
function field over $B$, since the relative Jacobian is invertible.
Uniqueness identifies it with the actual values at the dense
algebraic points; the remaining equations vanish identically.

Split the coordinates into the $\operatorname{Gal}(M/C)$ blocks.
For each off-diagonal block choose a distinct nonidentity block
nontrivial on $L$. Logarithmic differentiation cancels the common
scalar error in \eqref{eq-recon-legacy-19-3}. The grid \eqref{eq-recon-legacy-19-2} forces the off-diagonal
derivative of the output polynomial to vanish. Thus it is analytic
in the original coordinates. It is algebraic over
$\overline\Q(T)$: the scalar equations and the embedding-basis
change have algebraic coefficients; expand an algebraic relation
in the other independent blocks and take a nonzero coefficient.
This is stronger than algebraicity over $C(T)$.

For an additional algebraic $c$, enlarge $F$ and repeat. The new
original-coordinate germ agrees with the old on products of
infinite algebraic subsets accumulating at the basepoint, and
hence identically. Radii may shrink for each enlargement. Its
normalized quotient is now $M$-analytic with values in the closed
subfield $C$ on a dense subset, hence on the whole ball. Taking
directional difference quotients along $sv$, with $s\in\Q_p$
tending to zero, puts its differential in $C$. The differential
is $M$-linear; since $M\ne C$, it must vanish. The quotient is
therefore its initial value $1$. This gives all the exact power
relations needed by the monic-power descent lemma, and hence a
rational norm polynomial over $\overline\Q(T)$.

The residue, basepoint and normality argument of
Theorem~\ref{thm-recon-generalgermcriterion} extends the class equality
to the whole relevant open. At every good algebraic fibre it gives
$P_t(c)/P_g(t,c)\in\mathcal D$ for every good algebraic constant
$c$, with both polynomials monic of degree $d$. Their ratio tends
to $1$ at infinity. Choose a proper finite $M/C$ containing its
coefficients and $L$. The analytic function $P_t(1/w)/P_g(t,1/w)$
near zero takes dense algebraic points into $C$ by the small-germ
hypothesis. The same $M$-linear differential argument makes it
identically $1$. Thus all actual norm polynomials are recovered.

The complete second-projection argument of
Theorem~\ref{thm-recon-henseliancriterion} now gives a single rational
graph of degree one. Equivariance descends it; henselian curves
and continuity remove poles and recover all remaining point
values. The function is a unit because the target is $\Gm$.
The exact CHW criterion gives $\R(E)$. The proof holds after every
finite extension. Lemma~\ref{lem-recon-algebraicdescent} and compositum
with a finite extension give the subfield assertion.
\end{proof}

This theorem is a conditional geometric criterion. The next
section verifies its stable kernel and scalar test for two
specified infinite unramified radical families.

\section{Infinite unramified radical constraints}

Retain $D,P,N,C,B$ from the preceding sections, and let $I$ be
the inertia subgroup of $D$. We now impose
all algebraic unramified unit constraints at once. Put
\[
 T=\bigcap_{\substack{u\in B^\times\\v_p(u)=0}}
       \ker(\kappa_u|_N),\qquad
 T_0=T\cap\ker(\kappa_p|_N).
\]
The restrictions are integral Kummer homomorphisms: $N$ fixes $B$
and the Tate twist. Their integral and rational kernels agree.
Write
\[
 \mathcal D_\infty=\{b\in\overline\Q^\times:v_p(b)=0,
                       \ \log_p b\in C\},\qquad
 \mathcal D_0=\{b\in\overline\Q^\times:b^m\in B
                                      \text{ for some }m>0\}.
\]
The branch of logarithm is normalized by $\log_p p=0$.
The group $T_0$ is equivalently the annihilator of all classes
of $B^\times$, since every such element is $p^n$ times a unit.

For a finite local field $M/\Q_p$, Kummer theory identifies
\[
 H^1(G_M,\Q_p(1))\simeq\Q_p\oplus M
\]
by valuation and logarithm; the unit summand is $M$.
The precise completion description is
\cite[proof of Lemma8.3.9, p.125]{BC}; its convention on
$p$-adic fields even allows arbitrary perfect residue fields
\cite[Definition1.3.1, p.7]{BC}. Only finite local fields are
needed in the arithmetic proof below.

\begin{lemma}\label{lem-recon-infiniteunituniformizer}
The character $\kappa_p$ is nonzero on $T$. More precisely, after
choosing a basis of $\Z_p(1)$, its image is exactly $p^c\Z_p$,
where $c=0$ for odd $p$ and $c=1$ for $p=2$.
\end{lemma}
\begin{proof}
The quotient $I/N$ is abelian, since it embeds in
$(I/P)\times\chi_p(I)$. The cyclotomic tower over $\Q_p$ is
totally ramified, so $\chi_p(I)=\Z_p^\times$. Choose $s\in I$
with $v_p(\chi_p(s)-1)=c$. The commuting-cocycle identity shows
that $p^c$ kills $H^1(I/N,\mu_{p^n})$ for every $n$:
multiplication by $\chi_p(s)-1$ is a coboundary operation.
Inflation--restriction and Kummer theory over $\Q_p^{\rm nr}$
therefore show that a class of $b\in(\Q_p^{\rm nr})^\times$
vanishing on $N$ modulo $p^n$ satisfies
\[
                   p^n\mid p^c v_p(b).                    \tag{\thesection.1}\label{eq-recon-legacy-20-1}
\]
Here the value group is $\Z$; the bound is uniform in $n$.

Fix finitely many units $u_1,\ldots,u_r\in B$ and $n>c$.
Let $J$ be the common kernel of their characters modulo $p^n$
on $N$, and let $p^m$ be the order of the image of $\kappa_p$
on $J$. Then $p^m\kappa_p$ factors through the image of the
unit characters in $(\Z/p^n)^r$. A character of a subgroup of
this finite abelian group extends to the whole group: extend
first into $\Q/\Z$, whose divisibility permits adjoining one
cyclic generator at a time; its values automatically have
exponent dividing $p^n$. Thus $p^m\kappa_p$ is a linear
combination of the unit characters modulo $p^n$. With integer
coefficients $a_i$, the element
\[
                   b=p^{p^m}\prod_i u_i^{-a_i}
\]
has zero restricted character and valuation $p^m$.
Equation \eqref{eq-recon-legacy-20-1} gives $n\le m+c$. The image of $\kappa_p$
on $J$ therefore contains $p^c$ modulo $p^n$.

For every finite set of units and every precision there is
an element of $N$ killing those unit characters at that
precision and having $p$-character $p^c$ at the same precision.
These closed subsets of compact $N$ have the finite-intersection
property: enlarge the unit set and precision. Their intersection
gives an element of $T$ with $p$-character exactly $p^c$.
The uniform integral bound above, rather than rational
independence alone, justifies this limit. For odd $p$ the image
is already all $\Z_p$. For $p=2$, the element
$\sqrt2=\zeta_8+\zeta_8^{-1}$ is fixed by $N$, so the
character is zero modulo2 on $N$; its image is therefore
contained in $2\Z_2$. This proves equality in both cases.
\end{proof}

\begin{theorem}\label{thm-recon-infiniteunitkernel}
For every finite local $M/\Q_p$, the kernel of
\[
 H^1(G_M,\Q_p(1))\longrightarrow
              \Hom_{\rm cont}(T\cap G_M,\Q_p(1))
\]
is exactly $\{0\}\oplus(M\cap C)$ in valuation--logarithm
coordinates. For $T_0$ the kernel is
$\Q_p\oplus(M\cap C)$.
\end{theorem}
\begin{proof}
First consider $T$. It is normal in $I$ and contains $[N,N]$.
The quotient $A=N/T$ embeds in the product of its defining
unit-character copies of $\Z_p(1)$. Since inertia fixes each
unit, conjugation by $\tau\in I$ acts on $A$ as the scalar
$\chi_p(\tau)$; the defining characters detect this equality.

Suppose a local class $\xi$ vanishes on $T\cap G_M$. Its
character on $N\cap G_M$ factors through an open subgroup
$A_M\subset A$. It extends uniquely to a continuous
$\Q_p$-valued homomorphism on $A$: choose $k$ with
$p^kA\subset A_M$ and define $f(a)=p^{-k}f(p^ka)$.
Enlarge $M$ to a finite Galois local field. For every $\tau\in I$,
the conjugate of $\xi$ has restriction
\[
              n\longmapsto\chi_p(\tau)f(\tau^{-1}n\tau)=f(n).
\]
Restriction from the local Galois group to its wild cyclotomic
kernel is injective by Lemma~\ref{lem-recon-localkummer}. Thus the
conjugate class equals $\xi$. Its logarithm coordinate is
inertia-invariant, and consequently lies in the maximal
unramified subfield $M\cap C$. The valuation coordinate has
not yet been excluded.

Choose algebraic elements $a_1,\ldots,a_f$ forming a
$\Q_p$-basis of $M\cap C$. Such a basis can be chosen among
powers of an unramified root of unity. For sufficiently large
$k$, the logarithms of the $B$-units $1+p^ka_i$ form a basis:
after division by $p^k$ they tend to the original basis.
Hence every class with valuation zero and logarithm in
$M\cap C$ vanishes on $T$. Subtracting it from $\xi$ leaves
$v\kappa_p$. Lemma~\ref{lem-recon-infiniteunituniformizer} makes
$\kappa_p$ nonzero on $T$, and hence on its open subgroup
$T\cap G_M$. A homomorphism to $\Q_p$ cannot vanish on a
finite-index subgroup unless it vanishes everywhere. Thus
$v=0$, proving both inclusions.

Finally, a class vanishing on $T_0\cap G_M$ factors, on
$T\cap G_M$, through the nonzero compact lattice which is
the image of $\kappa_p$. A continuous homomorphism from this
lattice to $\Q_p$ is scalar multiplication. Subtracting that
multiple of $\kappa_p$ reduces to the first assertion. This
proves exactly the stated kernel for $T_0$.
\end{proof}

\begin{lemma}\label{lem-recon-unramifiedradicalgroups}
The groups $T,T_0$ are closed and normal in $D$. Every fixed
closed subgroup $T_0\subset J\subset N$ is free pro-$p$ of
countably infinite rank. Haar-almost every pair in $J^2$
generates a rank-two free factor $H$ of $J$, which is slim
and satisfies $\operatorname{Core}_{D'}(H\cap D')=1$ for
every open $D'\subset D$.
\end{lemma}
\begin{proof}
Conjugation by $D$ permutes the unramified algebraic units and
scales their Kummer characters. It also scales $\kappa_p$,
since $p$ is rational. This proves the normality of $T,T_0$;
closedness is immediate. The closed-subgroup theorem makes
$J$ free pro-$p$ \cite[Corollary3.12.5, p.13]{Ribes}.

Fix $e>1$ prime to $p$. For arbitrarily large $f$, take a tame
local field of ramification degree $e$ and residue degree $f$.
Wild inertia fixes it, so $J$ is contained in its Galois group.
Its local Kummer space has dimension $ef+1$. Restriction to $J$
has kernel contained in the $T_0$ kernel, of dimension $f+1$.
Thus $\Hom_{\rm cont}(J,\Q_p)$ contains a subspace of dimension
at least $(e-1)f$. These dimensions are unbounded; $J$ has
infinite rank, and countable basing makes that rank countable.

The primitive-pair proof of Proposition~\ref{prop-recon-wildfreefactor}
applies inside $J$: almost every pair has independent Frattini
images and extends to a convergent free basis. The resulting
rank-two free factor is malnormal. For every open $D'$, the
open subgroup $J\cap D'$ cannot lie in $H$, since that would
make $H$ open in $J$ and would make $J$ finitely generated.
Choose an element of $J\cap D'$ outside $H$. Malnormality
inside $J$ makes the displayed ambient core trivial.
Every open subgroup of $H$ is nonabelian free pro-$p$ and has
trivial centre. Normality of $J$ in $D$ is not needed, and no
free-factor assertion in the original $P$ is made.
\end{proof}

\begin{lemma}\label{lem-recon-tameanchor}
There is an algebraic unit $a$ fixed by $P$ whose class on $T_0$
is nonzero, with the following property. For a finite local
field containing $a,b$, if the logarithm coordinate of
$\kappa(b)-\alpha\kappa(a)$ lies in $C$, then $\alpha\in\Q$.
\end{lemma}
\begin{proof}
Choose a prime $\ell\ge5$ different from $p$, put
$\theta=p^{1/\ell}$, and choose $\zeta\in\mu_\ell\subset B$
primitive. The extension $L=C(\theta)/C$ is tame cyclic of
degree $\ell$, with $\sigma\theta=\zeta\theta$. For a
sufficiently large integer $k$, set
\[
          a=\frac{1+p^k\theta}{1+p^k\zeta\theta}.
\]
It is algebraic and lies in a tame local extension, so $P$
fixes it. Its logarithm $x$ is nonzero: its leading term is
$(1-\zeta)p^k\theta$, and all later terms have larger valuation.
Its trace to $C$ is zero, by the telescoping norm of $a$.
The minimal polynomial of $\sigma$ on the rational cyclic
module generated by $x$ is therefore $\Phi_\ell$. In particular
$x\notin C$, and the three numbers
\[
                 (\sigma^i-1)x,\qquad i=1,2,3,
\]
are linearly independent over $\Q$: a relation would give an
annihilating polynomial of degree at most3, smaller than
$\deg\Phi_\ell\ge4$. Irreducibility here is over $\Q$.

Enlarge the local field to a finite Galois one and lift
$\sigma$ to inertia. Subtract its first three conjugates from
the proposed class relation. The unramified logarithm term
is fixed, so
\[
       \log_p\frac{\sigma^i b}{b}
             =\alpha\log_p\frac{\sigma^i a}{a},\qquad i=1,2,3.
\]
All ratios are algebraic units. Take one common integer power
which kills their residue roots of unity, and then a sufficiently
large $p$-power so that all logarithms and products are in the
exponential disk. If $\alpha\notin\Q$, the three independent
logarithms and the independent scalars $1,\alpha$ contradict
Lang's six-exponentials theorem \cite[Theorem1, p.15-02]{LangSerre}:
all six exponentials are algebraic. Thus $\alpha\in\Q$.
The nonzero class assertion follows from
Theorem~\ref{thm-recon-infiniteunitkernel}, since $x\notin C$.
\end{proof}

\begin{theorem}\label{thm-recon-intermediateunramified}
Fix any closed subgroup $T_0\subset J\subset N$, and put
\[
 \mathcal D_J=\{b\in\overline\Q^\times:
   b^m=\beta\in B\text{ for some }m>0,
                       \ \kappa_\beta|_J=0\}.
\]
For Haar-almost every pair in $J^2$, its fixed field $K$ and
every finite $E/K$ have $\ker\kappa_E=\mathcal D_J$.
The unit $a$ of Lemma~\ref{lem-recon-tameanchor} has nonzero class
and only rational scalar relations over every such $E$.
Consequently $\R(E)$ holds for every finite $E/K$ and every
finite extension of every subfield of $K$. The generated
subgroup is a slim rank-two free factor of $J$ with trivial
core in every open ambient local group.
The measure-one set is chosen for the fixed $J$; no normality
of $J$ in $D$ is assumed.
\end{theorem}
\begin{proof}
First identify the actual algebraic kernel. If the character of
an algebraic $b$ vanishes on $J\cap G_F$ in a finite Galois
number-field model, it vanishes on $T_0\cap G_F$.
Theorem~\ref{thm-recon-infiniteunitkernel} implies $\log_p b\in C$.
In a finite Galois local field, its inertia-conjugate ratios
have valuation and logarithm zero, hence are roots of unity.
A common exponent makes $\beta=b^m$ belong to $B$.
Since $J$ fixes $B$, the integral character of $\beta$ is
defined on all $J$. It is zero on the open subgroup
$J\cap G_F$, and hence everywhere by torsion-freeness.
Thus $b\in\mathcal D_J$.

Conversely, if $b\in\mathcal D_J$, integral Kummer vanishing
makes $J$ fix every $p$-power root of $\beta=b^m$. The group
$J$ is pro-$p$ and fixes all roots of unity, so it also fixes
every prime-to-$p$ root. It therefore fixes $b$ and every
radical of $b$. Thus $\mathcal D_J$ is actually fixed pointwise
and divisible. It contains $\mu_\infty$ and is contained in
$\mathcal D_0$.

For each algebraic $b\notin\mathcal D_J$, the calculation
above gives a nonzero character on $J\cap G_F$. This subgroup
is open and normal in $J$ because $F/\Q$ is Galois; normality
of $J$ in $D$ is unnecessary. Lemma~\ref{lem-recon-affinecomplements}
and the countable intersection over these fields and elements
give the exact kernel for almost every pair. If a class vanished
over a finite $E/K$, its character would vanish on a finite-index
subgroup of the relevant intersection with $H$, hence everywhere
there by torsion-freeness. Fixed divisibility gives the reverse
inclusion. This proves every finite extension simultaneously.

The tame anchor $a$ is fixed by $P$, so is fixed by $J$, and its
class is nonzero already on $T_0$. The two-character determinant
argument of Proposition~\ref{prop-recon-wildarithmetic}, now on
$J\cap G_F$, preserves every global scalar relation with this
anchor as a relation on that subgroup. Restrict further to
$T_0\cap G_F$. Theorem~\ref{thm-recon-infiniteunitkernel} and
Lemma~\ref{lem-recon-tameanchor} make the same coefficient rational.
Only algebraic $b$ and finite fields are enumerated, not the
$p$-adic scalars. For finite $E/K$, norm and corestriction
multiply the coefficient by $[E:K]$, giving its rationality.
The stable kernel keeps the anchor nonzero.

The fixed field contains $B$ and is henselian. The kernel has
small germ in $C$: it lies in $\mathcal D_0$, and for $b$
sufficiently close to1, $b=\exp(\log_p b)$ with the exponential
converging in $C$. Theorem~\ref{thm-recon-completedunramified} now
proves full reconstruction and the subfield consequence.
Intersect with the full-measure set of
Lemma~\ref{lem-recon-unramifiedradicalgroups} for the group assertions.
\end{proof}

\begin{corollary}\label{thm-recon-infiniteunitreconstruction}
For Haar-almost every pair in $T^2$, the stable rational Kummer
kernel of its fixed field is $\mathcal D_\infty$; the class of
$p$ is nonzero and has only rational scalar relations over every
finite extension. For Haar-almost every pair in $T_0^2$, the
stable kernel is $\mathcal D_0$. Both families have all the
reconstruction, subfield, slimness and ambient-core conclusions
of Theorem~\ref{thm-recon-intermediateunramified}, with free factors
inside $T$ and $T_0$, respectively.
\end{corollary}
\begin{proof}
The exact local kernels identify $\mathcal D_T=\mathcal D_\infty$
and $\mathcal D_{T_0}=\mathcal D_0$. Apply the theorem to these
two fixed choices of $J$. For $T$, apply the determinant
argument also to $b,p$; the local valuation gives
$\alpha=v_p(b)\in\Q$. Norm and corestriction give the same
conclusion over finite extensions, and the stable kernel
excludes vanishing of $\kappa(p)$.
\end{proof}

The unit subgroup $\mathcal D_\infty$ has small algebraic
points of unbounded unramified degree, so its germ lies in no
single finite local field. Thus the finite-local-germ criterion
alone does not cover these cases. The subgroup $T_0$ has Haar
measure zero in $T$, because $\kappa_p(T)$ is infinite. Its
fields contain every radical of $p$, whereas the generic
$T$ fields have nonzero $p$-class. Each theorem retains its own
Haar quantifier; specified exceptional pairs in both groups
remain open.

\section{A stable kernel criterion without a separate germ hypothesis}

The completion of the henselian field itself supplies the scalar field
needed by the norm argument. This removes the additional germ hypothesis
from the sufficient criterion; it does not supply its arithmetic
hypotheses for every henselian field.

\begin{theorem}\label{thm-recon-nogermcriterion}
Let $K\subset\overline\Q$ be henselian for the chosen $p$-adic valuation.
Suppose a subgroup $\mathcal D\subset K^\times$ and an element
$a\in K^\times$ satisfy, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D,\qquad \kappa_E(a)\ne0,\qquad
 \kappa_E(b)=\alpha\kappa_E(a)\Longrightarrow\alpha\in\Q
 \quad(b\in E^\times,\ \alpha\in\Q_p).
\]
Then $\R(E)$ holds for every finite $E/K$. Every finite extension
of every subfield of $K$ also satisfies $\R$.
No separate hypothesis on a small germ of $\mathcal D$ is required.
\end{theorem}

\begin{proof}
We give all the completion-sensitive steps and the norm-to-graph join.
Stability first forces $\mu_\infty\subset\mathcal D\subset K$:
place a root of unity in a finite extension and apply the kernel equality.
It also forces every radical of an element of $\mathcal D$ to lie in
$\mathcal D$, because rational cohomology has no integer torsion.
Every finite extension is henselian and is not separably closed, by
the nonzero anchor.

\emph{1. Algebraic points of the completion.}
For any finite $E/K$, let $F$ be its completion in $\mathbb C_p$. Then
\[
                         F\cap\overline\Q=E.                 \tag{\thesection.1}\label{eq-recon-legacy-21-1}
\]
Indeed henselianity gives a unique extension of its valuation to
$\overline\Q$. Every element of $G_E$ is therefore an isometry,
extends to the completion, and fixes the closure $F$ of $E$ pointwise.
An algebraic element of $F$ is fixed by $G_E$ and belongs to $E$.
The unique-extension characterization, or equivalently the henselian
approximation proof, is the usual form of Hensel's lemma
\cite[Theorem9.1 and proof, pp.215--218]{Kuhlmann}.

If $E'/E$ is finite Galois, its primitive-element polynomial stays
irreducible over $F$: every monic factor has coefficients algebraic
over $\Q$, and thus in $F\cap\overline\Q=E$. Consequently
\[
 M=FE',\qquad [M:F]=[E':E],\qquad
 \operatorname{Gal}(M/F)=\operatorname{Gal}(E'/E).
                                                               \tag{\thesection.2}\label{eq-recon-legacy-21-2}
\]
An $E$-basis of $E'$ is an algebraic $F$-basis of $M$.
The field $M$ is complete, and $E'$ is dense in it, so $M$ is
the completion of $E'$. Applying \eqref{eq-recon-legacy-21-1} to $E'$ gives
$M\cap\overline\Q=E'$. In particular one finite point field
contains \emph{all} algebraic points in each chosen $M$-analytic ball.
The scalar coordinates and multiplication constants of algebraic
data in this basis lie in $E$, not merely in $F$.

\emph{2. A comparison extension and finite grid.}
The integral Kummer class of $a$ is a nonzero homomorphism
$G_E\to\Z_p(1)$, since all roots of unity lie in $E$.
Its image is $p^s\Z_p(1)$ for some finite $s$.
The cyclic Kummer extensions $E(a^{1/p^n})/E$ therefore have
unbounded degree. By \eqref{eq-recon-legacy-21-2} their completions retain their degree.
Choose one whose degree is at least3, and let $L_0/F$ be its
completion, generated by an algebraic primitive element $\theta$.
At $p=2$ one may take degree at least4. No unramified comparison
extension or discrete value group is assumed.

For norm degree $d$ choose an integer $B\ge2d$ and a rational
shift $s_0$, avoiding a finite forbidden set, and take
\[
                  \mathcal C=\{s_0+i+j\theta:0\le i,j\le B\}.
                                                               \tag{\thesection.3}\label{eq-recon-legacy-21-3}
\]
If $\sigma$ is nontrivial on $L_0$, the affine forms $c$ and
$\sigma c$ in $i,j$ are independent. For monic degree-$d$
polynomials $P,Q$ and degree-less-than-$d$ polynomials $U,V$,
the equalities
\[
                U(c)/P(c)=V(\sigma c)/Q(\sigma c)
                       \quad(c\in\mathcal C)
\]
imply $U=V=0$, when the denominators are nonzero. Cross
multiplication has degree at most $2d-1$ in each grid variable;
interpolation makes it an identity in two independent variables.
The two proper rational functions are constant and vanish at infinity.
There are at least two nonidentity restrictions to $L_0$, so after
excluding one source block a nonidentity comparison block remains.

\emph{3. Actual norm equations.}
It suffices, by the exact point-function criterion
\cite[Theorem4.18(5)]{CHW}, to realize a pinned map from any
regular connected affine pointed $E$-scheme to $\Gm$.
After a finite extension and componentwise descent, its source
is smooth and geometrically integral. Write $f$ for its actual
point function. Lemma~\ref{lem-recon-henseliancontinuity} applies on
every finite point field.

The residue argument of Lemma~\ref{lem-recon-rationalresidues} works
with the anchor $a$: after isolating one residue by a curve trace,
the class is $\beta+\rho\kappa(T)$. Choose good parameters
$t_0,t_0a^m$; the ratio of their actual norm evaluations has
class $m\rho\kappa(a)$. The hypothesis makes $\rho$ rational.
Transverse curves give every higher-dimensional boundary residue.
On a principal open of affine \emph{parameter space}, the coordinate
ring is a localized polynomial UFD, so its Picard group is zero.
Evaluating the arithmetic part at a basepoint and clearing rational
residues gives the same norm identities as in
Lemma~\ref{lem-recon-unitnorm}.
Explicitly, for a finite generically \'etale normalization
$g:X\to\mathbb A^r$ of degree $d$, put
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
\]
For each good algebraic $c$ there are $N_c>0$ and
$R_c\in\overline\Q(T)^\times$, regular and nonzero near a
chosen $t_0$, such that
\[
 R_c(t_0)=P_{t_0}(c)^{N_c},\qquad
                 P_t(c)^{N_c}/R_c(t)\in\mathcal D.             \tag{\thesection.4}\label{eq-recon-legacy-21-4}
\]
These are identities of actual norm values on every required finite
extension, not approximations to a cohomology identity.

\emph{4. Implicit algebraization over the completion.}
Enlarge $E$ finitely to contain $t_0$, its split fibre and their
actual values. Keep $F=\widehat E$, and choose $L_0/F$ by step2 for this
enlarged $E$. Choose a finite Galois $E'/E$ containing the
data for the grid \eqref{eq-recon-legacy-21-3} and the algebraic extension defining
$L_0$, and put $M=FE'$. The \'etale branches in a sufficiently small
$M$-ball are analytic. At every algebraic parameter their
coordinates lie in $M\cap\overline\Q=E'$, and their actual
values lie in $E'$ by the relative point property.
Thus every actual coefficient of $P_t$ lies in $M$.

Use an algebraic $F$-basis of $M$ beginning with1. Express the
parameters and the coefficients of an unknown monic $P$ in
scalar coordinates, and impose
\[
                  P(c)^{N_c}/R_c(T)\in F\quad(c\in\mathcal C).
                                                               \tag{\thesection.5}\label{eq-recon-legacy-21-5}
\]
The nonscalar coordinates give polynomial equations over $E$
after clearing denominators. They hold at actual points because
$\mathcal D\subset K\subset F$. Their vertical Jacobian is
injective: a tangent polynomial $U$ satisfies
$U(c)/P_{t_0}(c)\in F$ after dividing by the nonzero integer
$N_c$; conjugation and the grid calculation force $U=0$.
Select a square nonsingular subsystem. The implicit-function
theorem over complete $F$ gives a unique analytic coefficient
vector near the basepoint, algebraic over the scalar-coordinate
function field over $E$. Its elementary proof inverts the
Jacobian and shrinks until the nonlinear remainder is a strict
contraction; neither local compactness nor discreteness is used.
Continuity on the single field $E'$ identifies the branch with
actual values on the dense algebraic parameter set. All the
remaining equations consequently hold identically.

\emph{5. Original coordinates and exact powers.}
Split the scalar coordinates over $\mathbb C_p$ into the independent
blocks indexed by $G=\operatorname{Gal}(M/F)$. The conjugate-basis
matrix has algebraic entries. If $P_\sigma$ denotes the output
in block $\sigma$, \eqref{eq-recon-legacy-21-5} reads
\[
 P_\sigma(\sigma c)^{N_c}
       =\sigma(R_c)(T_\sigma)q_c,
\]
with the same analytic scalar error $q_c$ in every block.
For an off-diagonal block $\tau$, choose $\sigma\ne1,\tau$
nontrivial on $L_0$. Differentiate the identity and $\sigma$
equations with respect to a coordinate of $T_\tau$.
The rational terms disappear, and logarithmic differentiation
cancels $q_c$ and $N_c$. The grid calculation makes
$\partial_\tau P_1=0$. Thus $P_1$ is analytic in the original
$M$-coordinates. It is algebraic over $\overline\Q(T)$:
expand an algebraic relation in the unused independent blocks
and take a nonzero coefficient. All coefficients and coordinate
changes used here are globally algebraic.

For any further algebraic $c$, enlarge $E'/E$ finitely and repeat.
The germs agree on products of infinite algebraic subsets
accumulating at the basepoint, hence agree identically. The
radius may depend on the extension. The quotient
$P(T,c)^{N_c}/R_c(T)$ is now $M$-analytic and takes its dense
algebraic points into the closed proper subfield $F$.
Its differential has image in $F$: use difference quotients
along increments $sv$, $s\in\Q_p$ tending to0. But that
differential is $M$-linear, so a nonzero one would have image
all of $M$. It vanishes, and characteristic zero makes the
quotient constant at its initial value1. We have proved
\[
                     P(T,c)^{N_c}=R_c(T)
\]
for every good algebraic $c$. Lemma~\ref{lem-recon-powerdescent}
therefore gives a rational monic polynomial
$P_g(T,Z)\in\overline\Q(T)[Z]$.

\emph{6. Every actual fibre and the degree-one graph.}
For each $c$, equality of residues and the basepoint value makes
$\kappa(P_g(T,c))$ equal to the traced class on its initial
principal open. At every codimension-one point of the larger
open where that class is defined, unramifiedness forces order0.
Normality makes $P_g(T,c)$ a unit there, and dense-open
injectivity of $H^1$ extends the class equality. Interpolation
at $d+1$ good constants makes its coefficients regular at any
good parameter $t$. Thus
\[
                       P_t(c)/P_g(t,c)\in\mathcal D             \tag{\thesection.6}\label{eq-recon-legacy-21-6}
\]
for every good algebraic $c$.

Fix $t$ and place both polynomials in a finite $E_1/K$.
Let $F_1=\widehat{E_1}$ and choose a proper cyclic completion
$M_1/F_1$ from the anchor. The ratio of the two monic
polynomials, written at $c=1/w$, is analytic near0 and equals1
there. Equation \eqref{eq-recon-legacy-21-6} puts its dense algebraic values in
$\mathcal D\subset F_1$. The same $M_1$-linear differential
argument makes the ratio identically1. Hence $P_g(t,Z)=P_t(Z)$
as actual monic polynomials, with multiplicities, at every good fibre.

For clarity, the remaining graph argument uses all finite projections.
One monic norm equation makes the reduced graph closure finite over
a dense source open. Discard nondominating components. A component
on which the output is constant makes $f$ constant, by closedness
of that fibre. Otherwise a second generic finite linear projection
$g'$ makes $(g',y)$ birational on each component and distinguishes
their images: over $\overline\Q(y)$, equality of $r$ generic
linear coordinates lowers the double-point dimension below the
source dimension. Clearing denominators admits algebraic constant
coefficients for this projection. If its degree is $d'$ and the
graph-component degrees are $e_i$, their distinct minimal
polynomials in $y$ have total degree $d'\sum e_i$ and divide
the actual degree-$d'$ norm polynomial. Thus $\sum e_i\le1$.
There is a single rational graph of degree1.

Equivariance descends its function to $E(X)$. A pole on a prime
divisor contradicts continuity along a transverse henselian curve
with parameter tending to0; normality makes the function regular.
A curve through each remaining point identifies its actual value
by continuity. Since the target is $\Gm$, the function is a unit.
The CHW criterion gives the full relative pinned morphism,
including its structural isomorphism and all \'etale slices.
Every step applies after any finite extension. Finally
Lemma~\ref{lem-recon-algebraicdescent} gives the subfield assertion.
\end{proof}

Theorems~\ref{thm-recon-unitcriterion}, \ref{thm-recon-generalgermcriterion}
and~\ref{thm-recon-completedunramified} are special cases. Their separate arithmetic constructions remain useful:
they verify the stable kernel and anchor, which are the substantive
unresolved inputs for a specified exceptional subgroup. The abstract
criterion alone does not decide those inputs.

\section{Finite overgroups and kernels that grow after extension}

The stable-kernel condition is sufficient for reconstruction, but need
not hold at the ground field. A finite extension can supply it.
We retain the finite local model $M_0$, number field $F$, subspace $V$,
annihilator $N_V$ and subgroup $\mathcal D_V$ of
\eqref{eq-recon-generalsubspace} and Theorem~\ref{thm-recon-generalsubspace}.

\begin{theorem}[Finite overgroups of local annihilators]\label{thm-recon-finiteovergroup}
Let $J\subset N$ be a fixed closed subgroup containing $N_V$ with
finite index. For Haar-almost every pair in $J^2$, its closed generated
subgroup $H$ is a rank-two free factor of the original $P$, is slim,
and satisfies $\operatorname{Core}_{D'}(H\cap D')=1$ for every open
ambient local subgroup $D'$. Every finite extension of every subfield
of $K=\overline\Q^H$ satisfies $\R$.

If $N_V$ is normal in $J$, then, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D_V\cap E^\times.
\]
The extension $K_0=\overline\Q^{H\cap N_V}$ has degree at most
$[J:N_V]$ over $K$ and has the stable kernel $\mathcal D_V$ over
all its finite extensions. Neither $\mathcal D_V\subset K$ nor
normality of $J$ in the ambient local group is assumed.
\end{theorem}
\begin{proof}
First assume $N_V$ normal in $J$. For each algebraic
$b\notin\mathcal D_V$, choose a finite Galois number field $M$
containing $F,b$ and the data defining the local class. Then
$J_1=N_V\cap G_M$ is open normal in $J$, and the character of $b$
on $J_1$ is nonzero by \eqref{eq-recon-generalrestrictionkernel}.
Lemma~\ref{lem-recon-affinecomplements}, applied with ambient group $J$,
makes it nonzero on $H\cap J_1$ almost surely. Intersect these
full-measure sets over the countably many algebraic elements and
finite Galois models. This uses the original pair in $J$; it does
not treat the Schreier generators of $H\cap N_V$ as independent
Haar elements.

If $b\in E^\times$ for a finite $E/K$ and $\kappa_E(b)=0$,
enlarge the finite model to contain generators of $E/K$. Then
$H\cap G_M\subset G_E$, so the preceding detection forces
$b\in\mathcal D_V$. Conversely, $N_V$ fixes every radical of every
element of $\mathcal D_V$. For $b\in\mathcal D_V\cap E$, its
Kummer homomorphism vanishes on $G_E\cap N_V$, a finite-index
subgroup of $G_E$. The cyclotomic action is trivial on $H\subset N$;
a homomorphism to the torsion-free group $\Q_p(1)$ vanishing on a
finite-index subgroup is zero. This proves the exact formula.

Choose the scalar-testing unit $a$ of
Lemma~\ref{lem-recon-unramifiedanchor} in the algebraic maximal unramified
extension of $\Q_p$, as its proof permits. Thus $P$, and hence $J$,
fixes $a$. Its class is nonzero on $N_V$ and is not in
$\mathcal D_V$, because its three conjugate logarithms are independent.
It follows from the exact formula that $\kappa_E(a)\ne0$ for every
finite $E/K$.

For each algebraic $b$, condition on the two generators fixing $b$;
this is the square of the open subgroup $J_b=J\cap G_{\Q(a,b)}$.
Both Kummer classes are homomorphisms there. If their restrictions
to $N_V\cap J_b$ are independent, their joint image is a full compact
lattice in $\Q_p^2$, and two independent Haar evaluations have
nonzero determinant almost surely. Countably many $b$ suffice;
scalars in $\Q_p$ are not enumerated. On the resulting full-measure
set, a relation
$\kappa_K(b)=\alpha\kappa_K(a)$ therefore makes the local restrictions
dependent. Their unique proportionality scalar is some $\beta$,
since the anchor is nonzero on every open subgroup of $N_V$.
The difference character vanishes on the finite-index subgroup
$N_V\cap J_b$, and hence on $J_b$. Restricting to $H$ gives
$\beta=\alpha$. Thus the exact local kernel gives
\[
 \kappa_M(b)-\alpha\kappa_M(a)\in
       \operatorname{res}_{M/M_0}V
\]
over a finite Galois local model. Lemma~\ref{lem-recon-unramifiedanchor}
makes $\alpha$ rational. The field $F$ defining $V$ need not be
fixed by the pair in this argument.

For a finite $E/K$, norm and corestriction transform a relation
$\kappa_E(b)=\alpha\kappa_E(a)$ into
\[
 \kappa_K(\operatorname{Norm}_{E/K}b)
       =[E:K]\alpha\kappa_K(a).
\]
Hence the scalar is rational over every finite extension as well.
Now $K_0$ contains $\mathcal D_V$ and is henselian. Its stable
kernel and this anchor satisfy Theorem~\ref{thm-recon-nogermcriterion}.
Every finite extension of $K_0$ reconstructs. For finite $E/K$,
apply Lemma~\ref{lem-recon-algebraicdescent} to $EK_0/E$; apply it again
for the asserted subfields and their finite extensions.

The image of $N_V$ in $P/\Phi(P)$ has finite codimension and is
infinite-dimensional, by Theorem~\ref{thm-recon-generalsubspace}.
The image of $J$ contains it. Haar pairs in this image are independent
almost surely, as is seen in finite quotients of arbitrarily large
dimension. Proposition~\ref{prop-recon-wildfreefactor} gives a rank-two
free factor of the original $P$, slimness and every ambient core
assertion.

Finally remove the normality assumption. There are finitely many
conjugates $j_iN_Vj_i^{-1}$ in $J$. Let $F'$ be the compositum of
the fields $j_i(F)$, and let $V'$ be the span, over its completion,
of the restrictions of the conjugate local classes $j_i(V)$.
Here the span is a $\Q_p$-span in local $H^1$. Directly from the
kernel definitions,
\[
 \operatorname{Core}_J(N_V)=N_{V'}.
\]
This is a finite-local annihilator, normal and open in $J$.
The already proved case applies to it. No assertion about arbitrary
open subgroups of $N_V$ is needed.
\end{proof}

\begin{proposition}[A nonstable actual kernel in a reconstructing field]
\label{prop-recon-nonstablekernel}
For every prime $p$ there are primitive pairs in $N^2$ whose generated
group $H$ is a rank-two free factor of the original $P$, is slim and
has zero core in every ambient open local group, such that all finite
extensions of $K=\overline\Q^H$ reconstruct, but a cyclic extension
$E/K$ of degree $p$ contains $b\notin K$ with every $p$-power radical
of $b$ in $E$. Thus $K$ has no single actual rational Kummer kernel
over all its finite extensions.
\end{proposition}
\begin{proof}
Choose a finite tame extension $F_0/\Q_p$ containing $\mu_p$ and
of degree at least two. For $p=2$, an unramified quadratic extension
suffices. Local multiplicative structure and Kummer theory give
\[
 \dim_{\Fp}H^1(G_{F_0},\Fp)=[F_0:\Q_p]+2;
\]
see \cite[p.~2, Theorems~3.2--3.3, pp.~4--5]{Snowden}.
The subspace of characters vanishing on $N$ has dimension at most
three: $P/N=\chi_p(P)$ needs at most two pro-$p$ generators,
including $p=2$, and the tame quotient contributes at most one
unramified pro-$p$ character. Inflation--restriction gives this bound.
Thus some cyclic degree-$p$ character is nonzero on $N$ and is the
restriction of a character of $P$. Its nontrivial lifts have nonzero
image in $P/\Phi(P)$.

The tame field is generated locally by globally algebraic constants,
and local $p$-power classes are open. Choose a globally algebraic
Kummer representative $u\in F_0$ for this character and write
$\theta^p=u$. Let $q$ generate the cyclic extension over $F_0$.
For a rational $t$ of sufficiently large valuation, put
\[
 b=\frac{1+t\theta}{1+tq(\theta)}.
\]
One can choose $t$ so that $q(b)\ne b$: otherwise equality for
infinitely many $t$ would give an identity of rational functions;
comparison of their first two coefficients would force
$q(\theta)=\theta$. The element $b$ has norm one and orbit $p$.
Write $b_j=q^j(b)$ and choose compatible $p$-power roots of all
$b_j$ with product one at every level. Since $N$ fixes all roots
of unity, its action is a continuous homomorphism
\[
 \rho:N\longrightarrow A\rtimes C_p,
 \qquad A=\{(v_j)\in\Z_p^p:\textstyle\sum_jv_j=0\},
\]
where the head is the chosen cyclic character and the action is
cyclic permutation. Every element with nontrivial head has order
$p$ in this quotient, since its $p$th power has translation
$\sum_{j=0}^{p-1}q^jv=0$.

Choose one such image element and its cyclic subgroup $C$; put
$J=\rho^{-1}(C)$ and $A_0=\ker\rho$. The kernel $A_0$ is a
finite-local annihilator. Indeed, choose the finite number field
from constants already fixed by $N$, the cyclic generator $\theta$
and the finitely many $b_j$. Fixing that field kills precisely the
head; the remaining coordinates are the finitely many Kummer
characters of the $b_j$. Their rational and integral kernels agree
because $\Z_p$ is torsion-free. Thus $A_0=N_W$ for their span $W$
over that finite local model. It is normal of index $p$ in $J$.

Theorem~\ref{thm-recon-finiteovergroup} gives reconstruction and all stated
group properties for almost every pair in $J^2$. The event that its
two heads generate $C_p$ has measure $1-p^{-2}>0$. On this event
the image of $H$ is exactly $C$, the orbit of $b$ has size $p$,
and its stabilizer is $\ker(\rho|_H)$. Therefore $E=K(b)$ is cyclic
of degree $p$, its absolute group fixes every selected $p$-power
root of $b$, and $b\notin K$. This proves all assertions, including
$p=2$. It is a failure of a sufficient arithmetic hypothesis at
$K$, not a failure of reconstruction.
\end{proof}

\begin{theorem}[Failure of stability after every finite extension]
\label{thm-recon-persistentkernel}
For every prime $p$ there is one pair in $N^2$ generating a rank-two
free factor $H$ of the original $P$, slim and with trivial core in
every open ambient local group, with the following property. For
$K=\overline\Q^H$ and every finite $K'/K$, there is a cyclic
extension $E/K'$ of degree $p$ and $b\in E^\times\setminus K'^\times$
such that every $p$-power root of $b$ belongs to $E$.
Thus no finite extension of $K$ has a single actual rational
$p$-Kummer kernel over all its finite extensions.
No failure of pinned reconstruction is asserted.
\end{theorem}
\begin{proof}
We construct a single procyclic quotient of the pair that remains
infinite after every open subgroup.
Let $M_0=\Q_p(\mu_p)$ for odd $p$, and $M_0=\Q_2$ for $p=2$.
This is a tame extension, so its wild inertia is the original $P$.
Put $D_0=G_{M_0}$, let
\[
 \pi:D_0\longrightarrow Q=D_0(p)
\]
be its maximal pro-$p$ quotient, and set $R=\ker\pi$,
$J_0=R\cap P$, and $\mathcal F=\overline\Q^R$.
The base fixed by $D_0$ is henselian with completion $M_0$;
all references to its finite local extensions use the chosen
local/global decomposition-group identification.
The $p$-power cyclotomic tower is pro-$p$ over this base, including
when $p=2$. Hence $J_0\subset N$ and $\mu_{p^\infty}\subset\mathcal F$.

The field $\mathcal F$ contains every $p$-power root of each of its
nonzero elements. To see this, take an element in a finite Galois
$p$-subextension, enlarge it to contain the required roots of unity,
and adjoin $p^n$th roots of all conjugates of the element.
Kummer theory makes the extension over that finite field an abelian
$p$-extension. Its splitting field over the original base is Galois
with a group that is an extension of two finite $p$-groups. It is
therefore still inside the maximal pro-$p$ field $\mathcal F$.

We next prove that $J_0$ has infinite-dimensional image in the
Frattini quotient of the original $P$. The quotient $R/J_0$ is
pro-prime-to-$p$. Indeed $R$ kills the unramified $\Z_p$ quotient
of $D_0$, and the kernel of
\[
 D_0/P\longrightarrow\Z_p
\]
is an extension of tame inertia, which is pro-prime-to-$p$, by
$\prod_{\ell\ne p}\Z_\ell$. Every finite quotient of this kernel
has order prime to $p$, and the same holds for $R/J_0$.

Fix a prime $\ell\ne p$ and let $M_n/M_0$ be unramified of degree
$\ell^n$, with $D_n=G_{M_n}$. These groups all contain $P$ and
$\pi(D_n)=Q$, since the index of their image is a $p$-power
dividing $\ell^n$. A character $D_n\to\Fp$ vanishing on $J_0$
vanishes on $R\cap D_n$: its restriction factors through a subgroup
of the pro-prime-to-$p$ group $R/J_0$. It therefore factors through
$Q$. If the image of $J_0$ in $P/\Phi(P)$ had finite dimension $v$,
restriction would give
\[
 \dim H^1(D_n,\Fp)\le \dim H^1(Q,\Fp)+v.
\]
The right side is fixed, because
$H^1(Q,\Fp)=H^1(D_0,\Fp)$. The local dimension formula used in
Proposition~\ref{prop-recon-nonstablekernel}, however, gives
\[
 \dim H^1(D_n,\Fp)=[M_0:\Q_p]\ell^n+2,
\]
a contradiction. This includes $p=2$; one may then choose $\ell=3$.
There is no infinite-intersection argument in this step.

The rational Kummer class of $p$ is nonzero on $N$ by
Lemma~\ref{lem-recon-localkummer}. Choose $g_0\in N$ on which it is nonzero.
The cocycle and cyclotomic character factor through $Q$, since
$\mathcal F$ contains all the required roots of $p$ and roots of
unity. Thus $\gamma=\pi(g_0)$ has infinite order: on its powers
the Kummer character takes nonzero integer multiples of its value,
since its cyclotomic character is one. Consequently
$C=\overline{\langle\gamma\rangle}\simeq\Z_p$.

Choose $j_0,j_1\in J_0$ so that the Frattini images of
$g=g_0j_0$ and $h=j_1$ in $P/\Phi(P)$ are independent. This is
possible by the infinite-dimensional image just proved.
The group $H=\overline{\langle g,h\rangle}$ is a rank-two free
factor of original $P$ by Proposition~\ref{prop-recon-wildfreefactor},
while $\pi(H)=C$. The pair is now fixed once and for all.

We use the following elementary fact. Suppose a group $C\simeq\Z_p$ acts continuously and faithfully on a characteristic-zero
field $\mathcal F$, fixes $\mu_{p^\infty}$, and $\mathcal F$ contains
all $p$-power radicals. For an open $C'\subset C$, set
$C''=pC'$, $L_0=\mathcal F^{C'}$ and $L=\mathcal F^{C''}$.
The extension $L/L_0$ is cyclic of degree $p$. A topological
generator $\sigma$ of $C'$ has a nontrivial eigenvector
$\theta\in L$ with $\sigma(\theta)=\zeta\theta$,
$1\ne\zeta\in\mu_p$; diagonalizability follows from
characteristic zero and $\mu_p\subset L_0$.
Put
\[
 u=1+\theta,\qquad b=\frac{\sigma(u)}u
                  =\frac{1+\zeta\theta}{1+\theta}.
\]
Both numerator and denominator are nonzero. If $b$ belonged to
$L_0$, comparison of the independent coefficients of $1,\theta$
would give $b=1=\zeta$, a contradiction.
Choose compatible roots $u_{n+1}^p=u_n$, $u_0=u$, in $\mathcal F$
and put $b_n=\sigma(u_n)/u_n$. For $\tau\in C''$, since it fixes
$u$, write $\tau(u_n)=\epsilon u_n$ with
$\epsilon\in\mu_{p^n}$. Commutativity and fixed roots of unity give
\[
 \tau(b_n)=\frac{\sigma(\tau u_n)}{\tau u_n}
          =\frac{\sigma(\epsilon)\sigma(u_n)}{\epsilon u_n}=b_n.
\]
Thus every $b_n$ lies in $L$, and $b_{n+1}^p=b_n$. Every other
$p^n$th root differs by a root of unity in $L_0$, so it also lies
in $L$. For $p=2$ this uses $\zeta=-1$ and is unchanged.

Here $C$ is an infinite procyclic subgroup of a pro-$p$ group, hence is isomorphic to $\Z_p$. Apply this fact to the faithful subgroup $C\subset
\operatorname{Gal}(\mathcal F/\overline\Q^{D_0})=Q$.
For an arbitrary finite $K'/K$, its absolute group $H'$ is open
in $H$, so $C'=\pi(H')$ is open and infinite in $C$. Put
\[
 H''=H'\cap\pi^{-1}(pC'),\qquad E=\overline\Q^{H''}.
\]
Then $E/K'$ is cyclic of degree $p$, and the exact fixed-field
identities give
\[
 K'\cap\mathcal F=\mathcal F^{C'}=L_0,
 \qquad L=\mathcal F^{pC'}\subset E.
\]
The element $b\in L\setminus L_0$ just constructed therefore
lies outside $K'$, while every $p$-power root belongs to $E$.
Its compatible roots make even its integral Kummer class zero.
The group $H$ has the required slimness and ambient core properties
by the same free-factor argument as before.

Finally, if a subgroup of $K'^\times$ were the actual rational
Kummer kernel over all finite extensions of $K'$, it would contain
this $b$ because its class vanishes over $E$. This contradicts
$b\notin K'$. The argument applies to every open $H'$, with no
normality assumption and without changing the original pair.
\end{proof}

\section{Rational residues before an algebraic extension}

The two arithmetic hypotheses in the completion argument can be
imposed over different fields. Scalar rationality is used before
the extension, while the stable kernel is used to identify actual
norm values after the extension.

\begin{theorem}\label{thm-recon-mixedbase}
Let $K\subset\overline\Q$ be henselian for the chosen $p$-adic
valuation, and let $L/K$ be algebraic. Suppose
$\mathcal D\subset L^\times$ satisfies
\[
 \ker\kappa_E=\mathcal D\qquad\text{for every finite }E/L.
\]
Suppose $a\in K^\times$ has $\kappa_L(a)\ne0$ and, for every
finite $K'/K$,
\[
 \kappa_{K'}(b)=\alpha\kappa_{K'}(a)
 \ \Longrightarrow\ \alpha\in\Q
 \qquad(b\in K'^\times,\ \alpha\in\Q_p).
\]
Then every finite extension of every subfield of $K$ satisfies
$\R$. No scalar condition for arbitrary elements of $L$, or
reconstruction assertion for $L$, is required.
\end{theorem}
\begin{proof}
Fix a finite $K'/K$ and a pinned morphism from a regular connected
affine pointed $K'$-scheme $X$ to $\Gm$. We verify the actual
point-function criterion of \cite[Theorem 4.18(5)]{CHW}.
Write $f$ for its geometric-point function. Every individual
translated target coordinate, finite projection, boundary
component, transverse curve and finite cover in the residue
argument has finitely many algebraic coefficients. It is defined
over a finite extension of $K$. The original pinned morphism
base-changes to each such field.

Isolate a residue by the curve-and-trace construction of
Lemma~\ref{lem-recon-rationalresidues}. Its traced class on a punctured
parameter line is $\beta+\rho\kappa(T)$. Choose good parameters
$t_0,t_0a^m$ with $m\ne0$. The anchor remains nonzero over every
finite extension of $K$: otherwise restriction to its compositum
with $L$ would contradict $\kappa_L(a)\ne0$ and rational
restriction--corestriction. In particular the powers of $a$ are
distinct, so they avoid the finitely many forbidden parameters.
The ratio $b$ of the two actual norm values satisfies
\[
 \kappa(b)=m\rho\kappa(a).
\]
The scalar hypothesis at this finite original ground field makes
$\rho$ rational. Transverse curves give the same conclusion for
each boundary residue in higher dimension. This proves rational
residues for every translated class and projection attached to
the given morphism.

Put $L'=LK'$ and base-change that morphism to $L'$. This uses
constant étale slices and the finite-presentation limit argument
in Lemma~\ref{lem-recon-algebraicdescent}; it does not descend an arbitrary
topos morphism from $L'$. Rational geometric residues are preserved
by this base change. On a principal open of an affine parameter
space the coordinate ring is a localized polynomial UFD, so its
Picard group is zero. Clear the rational residues of each traced
class. The remaining class is arithmetic, and evaluation at one
actual basepoint identifies it with the Kummer class of the
actual norm there. Thus, for a generically finite projection
$g:X\to\mathbf A^r$ of degree $d$, its actual norm polynomial
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x))
\]
satisfies, for every good algebraic $c$, exact identities
\[
 P_t(c)^{N_c}/R_c(t)\in\mathcal D,\qquad
 R_c\in\overline\Q(T)^\times,\quad N_c>0.                 \tag{\thesection.1}\label{eq-recon-legacy-23-1}
\]
The initial quotient is one. All data and actual basepoint values
lie in a finite extension of $L$, where the same kernel hypothesis
applies. No arithmetic class is discarded merely because its
geometric residues vanish.

We now apply the completion-sensitive steps of
Theorem~\ref{thm-recon-nogermcriterion}, giving their precise interfaces.
The field $L'$ is henselian. Its completion $C$ has
$C\cap\overline\Q=L'$. A finite Galois extension $E/L'$ retains
its degree and Galois group in $CE/C$, and
$CE\cap\overline\Q=E$, by the monic-factor and isometry arguments
in that theorem. Stability forces all roots of unity and every
radical of an element of $\mathcal D$ into $\mathcal D$.
The anchor remains nonzero over $L'$ and its finite extensions;
its cyclic Kummer extensions therefore supply a comparison
extension of degree at least three.

For a finite grid of algebraic constants in that extension,
\eqref{eq-recon-legacy-23-1} gives scalar-coordinate algebraic equations for the
coefficients of $P_t$. Interpolation makes their vertical
Jacobian injective. The implicit-function argument and continuity
on one finite point field identify the actual norm values with
the resulting analytic coefficient functions. Splitting into
Galois-conjugate coordinate blocks and differentiating kills the
off-diagonal derivatives, so the coefficients are algebraic in
the original coordinates over $\overline\Q(T)$.
For each additional algebraic $c$, enlarge the finite point
field and compare on dense products of algebraic points. The
error in \eqref{eq-recon-legacy-23-1} is analytic with values in the proper closed
subfield $C$; its differential is linear over the larger field
and $C$-valued, hence zero. Initial normalization makes it one.
The monic specialization-power lemma now gives a rational norm
polynomial over $\overline\Q(T)$.

At each actual good fibre, compare this polynomial with its
actual norm at every algebraic $c$. Near infinity their monic
ratio is analytic, initially one, and takes values in
$\mathcal D\subset C$ on a dense set. The same derivative
argument makes it identically one. All actual norm polynomials
are therefore recovered, with multiplicities. The second
projection argument bounds the graph degree by one; continuity
on transverse henselian curves removes poles and recovers every
remaining point value. These steps are precisely the latter
steps of Theorem~\ref{thm-recon-nogermcriterion}. They use the stable
kernel and the surviving anchor, but no further scalar
rationality over $L'$.

We have obtained a regular unit over $L'$ with the original
geometric-point function. That function is $G_{K'}$-equivariant.
All conjugates of the unit therefore agree on geometric points
of the reduced source and are equal. Its finitely many
coefficients descend to $K'$. The point-function criterion gives
$\R(K')$. This holds for every finite $K'/K$; algebraic descent
and composita give the subfield assertion.
\end{proof}

\section{Reconstruction despite persistent kernel growth}

Keep the notation $M_0,D_0,Q,\pi,R,J_0,\mathcal F$ from
Theorem~\ref{thm-recon-persistentkernel}. In particular
$J_0=R\cap P\subset N$ and $\mathcal F=\overline\Q^R$ is
$p$-radically closed. Set
\[
 \mathcal D=\{b\in\overline\Q^\times:
                  b^n\in\mathcal F\text{ for some }n>0\}.
\]

\begin{lemma}\label{lem-recon-maxpropkernel}
Let $M/M_0$ be a finite Galois local extension and put
$M_1=M\cap M_0(p)$, where $M_0(p)$ is the maximal pro-$p$
extension inside the local algebraic closure. Then
\[
 \ker\!\left(H^1(G_M,\Q_p(1))\longrightarrow
       \Hom(J_0\cap G_M,\Q_p(1))\right)
   =\operatorname{res}_{M/M_1}H^1(G_{M_1},\Q_p(1)).       \tag{\thesection.1}\label{eq-recon-legacy-24-1}
\]
For a globally algebraic $b$, the corresponding restricted
Kummer character is zero exactly when $b\in\mathcal D$.
The group $J_0$ fixes $\mathcal D$ and all its radicals.
\end{lemma}
\begin{proof}
The field $M_1/M_0$ is finite Galois of $p$-power degree.
Every finite Galois $p$-extension of $M_1$ has a $p$-power
normal closure over $M_0$, so $\pi(G_M)$ is the maximal
pro-$p$ quotient of $G_{M_1}$. The quotient $R/J_0$ is
pro-prime-to-$p$, as proved in Theorem~\ref{thm-recon-persistentkernel},
and $R$ fixes $\Q_p(1)$. A cocycle vanishing on $J_0\cap G_M$
therefore vanishes on $R\cap G_M$: its restriction factors as a
homomorphism through a pro-prime-to-$p$ group. Inflation--restriction
reduces it to the indicated maximal pro-$p$ quotient.
Every rational local Kummer cocycle over $M_1$ factors through
that quotient. Indeed, after multiplication by a power of $p$,
its affine representation lies in the compact pro-$p$ group
$\Z_p(1)\rtimes\chi_p(G_{M_1})$. This proves \eqref{eq-recon-legacy-24-1}, including
$p=2$.

Finite-local Kummer theory identifies the right side with
arbitrary valuation coordinate and logarithm in $M_1$.
If a globally algebraic $b\in M$ has its class there, each
conjugate ratio over $M_1$ has valuation and logarithm zero,
hence is a root of unity. A common exponent gives
$b^n\in M_1\cap\overline\Q\subset\mathcal F$.
Here $M_1$ is a complete local field; only its globally
algebraic part is being included in $\mathcal F$.
Conversely, if $b^n\in\mathcal F$, absorb the $p$-part of $n$
using $p$-radical closedness. The remaining radical has order
prime to $p$. The pro-$p$ group $J_0$ fixes all roots of unity,
so its action on that radical is trivial. It fixes every
further radical by the same argument. This proves the assertions.
\end{proof}

\begin{lemma}[Detection on a normal closure]\label{lem-recon-normalclosuredetection}
Fix $g_0\in N$ normalizing $J_0$, and let $\eta$ be a nonzero
algebraic Kummer character on $J_1=J_0\cap G_M$, for a finite
Galois local model $M/M_0$. Choose independently Haar elements
$j,h\in J_0$ and put $g=g_0j$. Almost surely $\eta$ does not
vanish on an open subgroup of the intersection of $J_1$ with
the closed normal subgroup generated by $h$ in
$\overline{\langle g,h\rangle}$.
\end{lemma}
\begin{proof}
Condition on the finitely many heads of $g,h$ modulo $G_M$,
and let $\Delta$ be the finite group they generate. Use only
the $\Delta$-orbit of the algebraic element defining $\eta$.
Choosing compatible roots of these finitely many elements
gives their simultaneous affine Kummer representation, with
finite permutation head. The translation image of $J_1$
spans a nonzero $\Q_p$-space $V$, of dimension $r$.
It is a full compact lattice in $V$. Both heads preserve $V$.
Conditional on the heads, the two translation variables are
independent translates of full Haar lattices in $V$.

If $\eta$ vanishes on an open subgroup of the stated normal
closure, all its $\Delta$-conjugates vanish on a common open
subgroup: conjugate by words in $g,h$ and intersect the finitely
many resulting subgroups. The affine image $S$ of that normal
closure is consequently finite. A finite affine group injects
into its linear head, because a vector group has no torsion.
Its head is the fixed subgroup $F$ normally generated by the
head of $h$ in $\Delta$.

Modulo $V$, the two generators and all their words are fixed
by the conditioning. If no finite lift $S$ with these data
exists, the event is empty. Otherwise choose one lift $S_0$.
The translation cocycles of any other lift and $S_0$ differ
by a $V$-valued cocycle of the finite group $F$. Averaging
over $F$ makes it a coboundary. Thus all lifts are conjugate
by translations in $V$, with parameter space $V/V^F$.
Write $s=\dim V^F$. For each such parameter, the translation
of $h\in S$ is fixed. The condition that $g$ normalize $S$
allows its translation to vary by at most $V^F$.
The exceptional pairs therefore lie in an affine-linear
image of dimension at most
\[
 (r-s)+s=r<2r.
\]
It has Haar measure zero in the two translation variables.
This also covers $F=1$, when the image of $h$ is the identity.
A finite union over heads proves the assertion.
Only the orbit of the two sampled heads was used: the normal
closure need not be normal in the ambient local group.
\end{proof}

\begin{theorem}\label{thm-recon-persistentreconstruction}
Fix $g_0\in N$ with $\kappa_p(g_0)\ne0$. For Haar-almost every
$(j,h)\in J_0^2$, put
\[
 g=g_0j,\qquad H=\overline{\langle g,h\rangle},\qquad
 K=\overline\Q^H.
\]
Then $H$ is a rank-two free factor of the original $P$, is slim,
and has trivial core after intersection with every open ambient
local group. Every finite extension of every subfield of $K$
satisfies $\R$. Nevertheless, for every finite $K'/K$, there
is a cyclic degree-$p$ extension $E/K'$ containing
$b\notin K'$ and all its $p$-power radicals. Thus no finite
extension of $K$ has a stable actual rational Kummer kernel.
\end{theorem}
\begin{proof}
The image of $J_0$ in $P/\Phi(P)$ is infinite-dimensional by
Theorem~\ref{thm-recon-persistentkernel}. Two independent Haar images,
one shifted by $g_0$, are independent almost surely.
Proposition~\ref{prop-recon-wildfreefactor} gives the original-$P$
free factor, slimness and every ambient-core assertion.
Also $\pi(g)=\pi(g_0)=\gamma$ generates an infinite
procyclic group $C$, whereas $\pi(h)=1$.
As $H$ is free on $g,h$, its quotient by the closed normal
closure of $h$ is free procyclic on $g$ and maps isomorphically
to $C$. Therefore that normal closure is
\[
 H_0=H\cap R=H\cap J_0,\qquad
 L=K\mathcal F=\overline\Q^{H_0}.
\]

For each algebraic $b\notin\mathcal D$,
Lemma~\ref{lem-recon-maxpropkernel} supplies a nonzero character
on $J_0\cap G_M$. Lemma~\ref{lem-recon-normalclosuredetection}
makes it nonzero on $H_0$ even after restriction to any
open subgroup of its domain, almost surely. Intersect these
full-measure sets over the countably many algebraic $b$ and
finite models. A zero class over a finite extension of $L$
would vanish on such an open subgroup and is therefore
excluded. Conversely $J_0$ fixes every radical of each
element of $\mathcal D$. Hence
\[
 \ker\kappa_E=\mathcal D\qquad\text{for every finite }E/L. \tag{\thesection.2}\label{eq-recon-legacy-24-2}
\]
This stability is over the infinite compositum $L$, not over
a finite extension of $K$.

Choose a prime $\ell\ge5$ different from $p$ and an unramified
extension $U/\Q_p$ of degree $\ell$, with generator $\tau$.
Choose an algebraic $\theta\in U$ not fixed by $\tau$ and
take $m$ large. Put
\[
 a=\frac{1+p^m\theta}{1+p^m\tau(\theta)}.
\]
The original $P$ fixes $a$, so $a\in K$ for every pair.
Its nonzero logarithm $z$ has trace zero and minimal
$\Q[\tau]$-polynomial $\Phi_\ell$. Thus
$(\tau^i-1)z$, $i=1,2,3$, are linearly independent over $\Q$.
Every finite $M_1/M_0$ in the maximal pro-$p$ extension
has residue degree a power of $p$. Consequently $U$ is
disjoint from it. Lemma~\ref{lem-recon-maxpropkernel} and the
three-logarithm argument of Lemma~\ref{lem-recon-unramifiedanchor}
give the exact scalar implication on $J_0$:
\[
 \kappa_b|_{J_0\cap G_M}
   =\alpha\kappa_a|_{J_0\cap G_M}\quad\Longrightarrow\quad
 \alpha\in\Q.                                          \tag{\thesection.3}\label{eq-recon-legacy-24-3}
\]
Indeed the logarithmic difference is in $M_1$; subtract
three conjugates fixing $M_1$ and apply Lang's theorem.
A common integer first kills the residue roots of unity,
and then a sufficiently large $p$-power puts all logarithms
in their exponential disks. The character of $a$ on $J_0$
is nonzero, because its logarithm is not in $M_1$.

Fix algebraic $b$ and condition on $g,h$ fixing it.
Their Kummer evaluations vary in independent full lattice
cosets on the common open subgroup of $J_0$. If the two
restricted classes of $a,b$ are independent, their
evaluation determinant is a nonzero polynomial and
vanishes only on a Haar-null set. Thus a relation
$\kappa_K(b)=\alpha\kappa_K(a)$ forces local dependence
almost surely. Let $\beta$ be its local scalar. The
difference vanishes on $J_0\cap G_b$, since vanishing on
an open subgroup of a rational homomorphism forces
vanishing everywhere. Almost surely
$\kappa_a(h)\ne0$; evaluation on $h$ gives $\beta=\alpha$.
Equation \eqref{eq-recon-legacy-24-3} makes this scalar rational. A countable
union over $b$ suffices; no enumeration of $\Q_p$ is used.

For every finite $K'/K$, norm and corestriction give
\[
 \kappa_K(\operatorname{Norm}_{K'/K}b)
       =[K':K]\alpha\kappa_K(a),
\]
so the same scalar condition holds over all finite
extensions. Moreover $h\in H_0$ and $\kappa_a(h)\ne0$,
so $\kappa_L(a)\ne0$. Theorem~\ref{thm-recon-mixedbase}
applied to \eqref{eq-recon-legacy-24-2} now proves all reconstruction assertions.

Finally the persistent radical-ratio construction in
Theorem~\ref{thm-recon-persistentkernel} applies to this same
fixed pair: its faithful procyclic image is $C$.
For every open $H'\subset H$, the next index-$p$ subgroup
of its image supplies the stated cyclic extension and
infinitely divisible element outside the ground field.
This proves the simultaneous kernel-instability assertion.
\end{proof}

\section{Field faithfulness and further cases}
For a specified pair in $G_\Q^2$, the proof above reduces reconstruction to Kummer-faithfulness and one scalar test. It does not determine which exceptional pairs satisfy either condition. For one generator, Corollary~\ref{cor-recon-one-generator-negative} settles reconstruction negatively over every finite extension almost surely, by the central obstruction. For a specified wild pair the local problem is to obtain enough control of rational residues and their norm values. Persistent growth shows exactly why passing to an unspecified finite extension need not give a stable kernel.

Grothendieck stated faithfulness over $\Q$ and proposed it over an arbitrary ground field. His comparison square requires the identity on the identified algebraic closures of the constants \cite[scan~22, folio~21]{Groth149}. He also proposed using prime-to-$p$ fundamental groups in characteristic $p$ \cite[scan~36, folio~35]{Groth149}. Hua's edition of this folder treats its reconstruction statement, with the theorems of Voevodsky and of Carlson, Haine and Wolf \cite[section `A statement the literature has largely settled']{Hua}, and records, marked there as not verified, that a lemma of Grothendieck's geometric route to Th\'eor\`eme~2 (his p.~36, scan~37) fails for hyperbolic curves of types $(1,1)$ and $(1,2)$ \cite[version~1, part~23]{Hua}. The proof of Theorem~\ref{thm-recon-fieldfaithful} below does not use that lemma. In that theorem a single elementary abelian quotient of the geometric kernel suffices, also at the characteristic prime. For regular function fields over a sub-$p$-adic field, Corry and Pop prove the open Hom bijection with a pro-$p$ geometric kernel \cite[Theorem~1 and \S2]{CorryPop}. When $\ell=p=\operatorname{char} k$, the field assertion also follows from Achinger--Stix \cite[Theorem~A(2)]{AchingerStix}. Over $\bar k$ one spreads the two images of a transcendental element to maps from a common normal affine model to $\mathbf A^1$. Restriction of $H^1_{\et}(-,\mathbf F_p)$ to its function field is injective by normality. Their theorem gives equality up to powers of Frobenius, and agreement on $\bar k$ forces the two powers to coincide.

Write $\Pi_F$ for the profinite Galois groupoid of $F$. For a field $F/k$, write $\Pi_{F/k}^{[\ell]}$ for its quotient over $\Pi_k$ obtained at any geometric point by replacing $N_F=\ker(G_F\to G_k)$ by $N_F/\overline{[N_F,N_F]N_F^\ell}$, its maximal elementary abelian $\ell$-quotient. The killed subgroup is characteristic in $N_F$; the structural map and its arithmetic image are retained.

\begin{theorem}[Grothendieck's field faithfulness assertion]\label{thm-recon-fieldfaithful}
Let $k$ be any field, $L/k$ a finitely generated field extension, $K/k$ a field extension, and $\ell$ any prime. If two $k$-embeddings $f,g:K\to L$ induce isomorphic maps $\Pi_{L/k}^{[\ell]}\to\Pi_{K/k}^{[\ell]}$ over $\Pi_k$, then $f=g$. In particular the assertion holds for the full relative profinite groupoids.
\end{theorem}
\begin{proof}
The relative isomorphism respects objects pulled back from $k$. For a separable algebraic $x\in K$, the inclusion $k(x)\hookrightarrow K$ marks a section of $(\Spec k(x))_K$. Naturality identifies its pullbacks under $f$ and $g$ as the same section over $L$, so $f(x)=g(x)$. In characteristic $p>0$, any algebraic element has a $p$-power separable over $k$, whose $p$-power root is unique. This covers algebraic source fields.

Suppose now that $x\in K$ is transcendental and that $a=f(x)$ and $b=g(x)$ differ. By restriction we may take the source field to be $k(x)$. Fix an algebraic closure $\bar k$ of $k$ inside an algebraic closure of $L$ and set $M=L\bar k$. Both $a$ and $b$ are nonconstant in the finitely generated field $M/\bar k$. In characteristic zero put $a_0=a$ and $e=1$. In characteristic $p>0$ write $a=a_0^e$, $e=p^r$, with $r$ maximal in $M$. To see it is bounded, extend $a$ to a transcendence basis and let $B=\bar k(a,t_2,\ldots,t_d)$. From $a=w^{p^j}$, the norm to $B$ and the order at $a=0$ give $p^j\mid[M:B]$. Over the perfect field $\bar k$, the kernel of the differential $M\to\Omega^1_{M/\bar k}$ is $M^p$ in characteristic $p$ and $\bar k$ in characteristic zero, as follows from a separating transcendence basis. In either case $da_0\ne0$.

On a smooth model of $M/\bar k$, choose a closed point $P$ where $a_0,b$ are regular, $da_0$ is nonzero and $a(P)\ne b(P)$. These are nonempty open conditions. A local component of the smooth fibre $a_0=a_0(P)$ through $P$ defines a prime divisor $D$ with $\operatorname{ord}_D(a_0-a_0(P))=1$. Put $c=a(P)$. Then $\operatorname{ord}_D(a-c)=e$ and $\operatorname{ord}_D(b-c)=0$.

Choose $q=1$ in characteristic zero, or a $p$-power in characteristic $p$, with $k'=k(c^q)$ finite separable over $k$. Slice the relative isomorphism at the finite \'{e}tale constant object $\Spec k'$. On the rational source this gives $k'(x)$; on the other side take the component $Lk'$ singled out by the chosen inclusion of $k'$. Both sliced embeddings fix $k'$. The geometric kernels are the same on these components: at compatible base points $G_{Lk'}=G_L\cap G_{k'}$ contains $N_L$, and likewise for $k(x)$. Thus the slice retains the same elementary abelian quotients. We may compare the resulting torsors over $Lk'$ and then extend scalars to $M$.

If $\ell$ is invertible in $k$, use $Y^\ell=x^q-c^q$ over $k'(x)$. Its group $\mu_\ell$ comes from $k'$, and the geometric kernel acts by translations in $\mu_\ell$. The torsor and its action therefore factor through the retained quotient. The relative isomorphism would identify its pullbacks equivariantly and make $(a^q-c^q)/(b^q-c^q)$ an $\ell$-th power in $M$. Its order at $D$ is $qe$, which is prime to $\ell$.

If $\ell=p=\operatorname{char}k$, use $Y^p-Y=1/(x^q-c^q)$. Its group is the constant translation group $\mathbf F_p$, so this torsor and its action also survive. Write $h=1/(a_0-a_0(P))$. The pullback parameter under $f$ is $h^{qe}$, congruent to $h$ modulo $\{z^p-z:z\in M\}$, since $qe$ is a $p$-power. The parameter under $g$ is regular at $D$. Their difference thus represents a class with a simple pole. A coboundary $z^p-z$ with a pole has pole order divisible by $p$. The two Artin--Schreier classes differ, again contradicting the relative isomorphism.
\end{proof}

The retention of some geometric information and the finite-generation hypothesis both matter. Over an algebraically closed $k$, forgetting the geometric kernel identifies $t\mapsto t$ and $t\mapsto t+1$ on $k(t)$. Taking $L=\overline{k(t)}$ instead makes these two embeddings indistinguishable even by the full groupoids: $\Pi_L$ is trivial and $\Pi_{k(t)}$ is connected.

\begin{remark}[Frobenius over the base topos]\label{rem-recon-relativefrobenius}
The identity and $t\mapsto t^p$ on $\Fp(t)$ do not give a counterexample to Theorem~\ref{thm-recon-fieldfaithful}. A relative isomorphism would persist on the slice for $k=\mathbf F_{p^2}$, where both maps fix $k$. For $\alpha\in k\setminus\Fp$ and a prime $s\ne p$, the finite \'etale field cover $y^s=t-\alpha$ pulls back to itself under the identity and to $y^s=(t-\alpha^{1/p})^p$ under the other map. The respective finite ramification places $t=\alpha$ and $t=\alpha^{1/p}$ differ: their orders $1$ and $p$ are prime to $s$. Thus these pullbacks are nonisomorphic over $k(t)$. On $\mathbf A^1$ the same slice distinguishes the inverse images of the closed point $\alpha$; Carlson--Stix's finite-presentation scheme result applies there \cite[Lemma~5.4]{CS}.
\end{remark}

\section{Henselian reconstruction from a conjugate orbit}

Theorem~\ref{thm-recon-mixedbase} was proved for algebraic subfields of $\overline\Q$ using completions. A second argument uses the conjugates of one evaluation constant to recover a norm polynomial by algebraic differentiation. It applies to any nontrivially valued henselian field of characteristic zero. In this section $p$ denotes a fixed prime and $\kappa_E:E^\times\to H^1(G_E,\Q_p(1))$ is rational Kummer theory.

\begin{theorem}[Henselian reconstruction]\label{thm-recon-orbitcriterion}
Let $K$ be a characteristic-zero field with a nontrivial henselian valuation, let $\Omega$ be an algebraic closure of $K$, and let $K\subset L\subset\Omega$. Assume that $\mathcal D\subset L^\times$ is the kernel of $\kappa_E$ inside $\Omega^\times$ for every finite $E/L$. Suppose $a\in K^\times$ has $\kappa_L(a)\ne0$ and that for every finite $K'/K$,
\[
 b\in K'^\times,\quad \alpha\in\Q_p,\quad
 \kappa_{K'}(b)=\alpha\kappa_{K'}(a)\quad\Longrightarrow\quad \alpha\in\Q.
\]
Then $\R(k)$ holds for every finite extension $k$ of every subfield $k_0\subset K$ for which $K/k_0$ is algebraic. In particular it holds for every finite extension of $K$.
\end{theorem}

\begin{proof}
Embed $k$ in $\Omega$, which is also an algebraic closure of $k$. Stability places every root of unity in $\mathcal D$: apply the kernel equality in a finite extension containing the root. The anchor therefore gives a nonzero continuous homomorphism $G_L\to\Q_p(1)$, nonzero on every open subgroup. Its compact infinite image on any such subgroup is a scaled copy of $\Z_p$. Consequently every finite $E/L$ has cyclic extensions in $\Omega$ of arbitrarily large degree.

By Carlson--Haine--Wolf \cite[Theorem~4.18(4)]{CHW}, it suffices to realize the point function $f:X(\Omega)\to\Omega$ of a pinned relative morphism to the affine line, with $X$ smooth, connected, affine and pointed over $k$. Its geometric components are disjoint, and the component containing the rational point is Galois-invariant, so $X$ is geometrically integral. We may assume $m=\dim X>0$ and $f$ nonconstant. The relative point property makes $f$ equivariant and maps points rational over an algebraic extension into that extension \cite[Proposition~3.6]{CHW}. Slices give finite separable base change; finite-presentation descent of the quasi-compact separated \'etale sites gives algebraic base change as in Lemma~\ref{lem-recon-algebraicdescent}. Each set $f^{-1}(c)$ of geometric points is proper closed, by pulling back the complement of $c$ after adjoining $c$. On each finite $E/L$ containing $k$, the inverse image of an \'etale image on $E$-points is an \'etale image: pull back its representing \'etale scheme and take rational points in the fibres \cite[Appendix~A]{CHW}. Such $E$ is henselian and not separably closed, by the anchor. Thus $f$ is continuous for the valuation topology \cite[Theorem~6.5, Corollary~6.13]{JTWY}. Each neighbourhood at a smooth $E$-point is Zariski dense by \'etale coordinates. Indeed their image contains a valuation ball whereas the image of any proper closed subset has dimension less than $m$.

\emph{Transfer to affine parameter space.}
Choose a dominant generically finite rational projection $h:X_\Omega\dashrightarrow\mathbf A^m$ of degree $d$. On suitable dense opens it is finite \'etale. For a geometric parameter $t$ there put
\[
                       B_t(Z)=\prod_{h(x)=t}(Z-f(x)).
\]
The monic polynomial $B_t$ has coefficients in any field over which $t$ and the data are defined. Fix $z\in\Omega$. The finite projection sends the proper closed fibre $f^{-1}(z)$ on this open to a proper closed subset. Avoid it by choosing a dense principal open $U$ in parameter space; let $g_1,\ldots,g_r$ be its distinct geometrically irreducible boundary equations. Over a finite extension $K_0/K$ defining $k$, $z$, this cover and its boundary, transfer the pullback Kummer class of $z-Y$ along the cover. Its value at each $t$ is $\kappa(B_t(z))$: after splitting the fibre, transfer is the sum of its point evaluations, and restriction to a finite splitting field is injective in rational cohomology.

The coordinate ring of $U$ is a localization of a polynomial ring, with zero Picard group and units generated by constants and the $g_i$. The finite Kummer sequences followed by inverse limit and rationalization express the transferred class as an arithmetic constant plus $\sum_i\lambda_i\kappa(g_i)$ for $\lambda_i\in\Q_p$. Here the class is the rationalization of the integral transferred class, and the finite roots-of-unity groups in degree zero satisfy the Mittag--Leffler condition.

Write $g=(g_1,\ldots,g_r)$. The ratios $g(t)/g(s)$ for $t,s\in U(\Omega)$ generate $(\Omega^\times)^r$. Indeed their constructible image is irreducible, symmetric and contains $1$. The closures of its successive products are irreducible and increase until dimension stabilizes. Once they coincide, multiplication by the image preserves the stable closure, which is the closed subgroup generated by the image. A proper connected subtorus would impose a nonzero character relation making a monomial in the $g_i$ constant, contrary to their distinct divisors. A finite product thus contains a dense open of the torus, and the quotients of pairs in that open give all its points. Express $(1,\ldots,a,\ldots,1)$ using finitely many ratios. Put their points and values in a finite $K'/K$. Subtracting and summing the evaluations cancels the arithmetic class, yielding $\kappa_{K'}(b)=\lambda_i\kappa_{K'}(a)$ for the corresponding product $b$ of norm ratios. Thus each $\lambda_i$ is rational.

Clear denominators with $N>0$ and choose $t_0\in U(\Omega)$. For
\[
 H(t)=B_{t_0}(z)^N\prod_i\bigl(g_i(t)/g_i(t_0)\bigr)^{N\lambda_i}
\]
the arithmetic evaluation at $t_0$ gives $B_t(z)^N/H(t)\in\mathcal D$ on $U(\Omega)$. Indeed for each $t$ the quotient has zero Kummer class over a finite extension of $L$ containing that point and the data. The scalar test was applied only over finite extensions of $K$.

\emph{Recovering the coefficients.}
Fix a finite extension $E/L$ containing $k$ and the projection data. Choose $z\in\Omega$ of degree $s>2d$ over $E$, with distinct conjugates $z_i=\sigma_i z$, $\sigma_i\in G_E$. Use $N,H$ just constructed for this single $z$. For $t\in E^m$ in a common dense open, $B_t$ has coefficients in $E$ and the error lies in $\mathcal D\subset E$. Conjugating the same identity gives
\[
 [B_t(z_1)^N:\cdots:B_t(z_s)^N]
       =[ (\sigma_1H)(t):\cdots:(\sigma_sH)(t)].
\]
In the space $\mathbf P^d$ of polynomials of degree at most $d$ up to scalar, evaluation at these $s$ points is a projective linear embedding. Coordinatewise $N$th power is a finite map. Thus the closure over $\Omega$ of the graph of the actual coefficient vectors on these $E$-points is finite over a dense parameter open: it lies in the pullback of this finite map along the displayed right hand side. The $E$-points are Zariski dense since $E$ is infinite. Every dominant component meets the monic chart densely.

Take two of the monic geometric generic polynomials $B,B'$ of that closure, over an algebraic closure of $\Omega(t)$. The $N$th powers of the ratios $B(z_i)/B'(z_i)$ are independent of $i$ and are nonzero. For each coordinate derivation $\partial$ on $\Omega(t)$, extended uniquely to the algebraic closure, the function
\[
            \frac{\partial B(Z)}{B(Z)}-\frac{\partial B'(Z)}{B'(Z)}
\]
has the same value at the $s$ constants. Subtract this value and clear denominators. The numerator has degree at most $2d$. It vanishes identically, and monicity makes the common value zero by evaluation at infinity. The common constant field of the extended coordinate derivations is $\Omega$ in characteristic zero. The constants after adjoining the independent variable $Z$ are $\Omega(Z)$, by writing a fraction in lowest terms with monic denominator. Hence $B/B'\in\Omega(Z)$.

No generic polynomial has a constant root $c\in\Omega$: the actual graph points on its component project densely, whereas their parameters with $B_t(c)=0$ belong to the proper closed image of $f^{-1}(c)$ on the finite open. The fraction $B/B'$ therefore has no finite constant zero or pole and equals one at infinity. Thus $B=B'$. This compares different components and all geometric branches of each one. Separability in characteristic zero now gives a single component of degree one. Hence $B_t$ equals a monic $P_{h,E}(t,Z)\in\Omega(t)[Z]$ on the $E$-points of a dense open. For nested fields these rational polynomials agree by density of the smaller field's points on a common open; finite composita compare all of them. Write $P_h$ for their common value.

Shrink to the fixed open where $h$ is finite \'etale and $P_h$ is regular. At any geometric parameter $t_*$ there, enlarge $E/L$ finitely to contain $t_*$ and the points of its fibre. By henselianity the $d$ points extend to disjoint local continuous sections on $E$-points and exhaust each nearby fibre. Then $B_t$ is continuous there, and the $E$-points avoiding its exceptional closed subset are dense in that neighbourhood. Thus $B_{t_*}=P_h(t_*,Z)$ on every geometric fibre of the fixed open.

\emph{Recovering the point graph.}
The equation $P_h(h(x),Y)=0$ makes the closure of the actual graph over a dense source open finite there. Discard components not dominating $X_\Omega$ by shrinking again. Write $\Gamma$ for the resulting reduced union. Every component dominates the output line, since otherwise its dense set of actual graph points would project inside a proper closed fibre of $f$.

Embed a dense affine source open with coordinates $x_1,\ldots,x_n$. Over the output function field $\Omega(Y)$, each component of $\Gamma$ has dimension $m-1$. Take $m-1$ general linear combinations of the $x_i$ so that projection on them is generically finite on each component. The resulting finite product of generic fields is separable; one further general linear combination distinguishes all its geometric points, since the $x_i$ generate that algebra over the parameter field. For $m=1$ the last combination suffices. These nonempty open conditions on coefficients over $\Omega(Y)$ admit choices in the infinite field $\Omega$. Impose at the same time the nonempty open condition that the resulting projection $h'$ of $X_\Omega$ is dominant and generically finite. Then $(h',Y)$ is generically one-to-one on the union: its component images are distinct and its function fields on each component agree.

Put $d'=[\Omega(X):\Omega(h')]$. Applying the norm-polynomial argument to $h'$ gives a monic polynomial of degree $d'$ in $Y$. It vanishes on every graph component by density of actual points. The distinct minimal polynomials of $Y$ over $\Omega(h')$ on these components therefore have total degree at most $d'$. Their degree sum is also $d'\sum_i[\Omega(\Gamma_i):\Omega(X)]$. Thus there is a single component of degree one. On a dense source open the point function equals one rational function.

At a general smooth point of a proposed pole divisor this rational function is a unit times a negative power of a local parameter. Place the point and data in a finite extension of $L$. On a valuation neighbourhood the continuous point function is bounded and the valuation of the unit is fixed. In \'etale coordinates every sufficiently small neighbourhood still has points of the dense source open at which the parameter has arbitrarily large valuation. This contradicts the bound, in any valuation rank. Normality now gives a regular function everywhere. Continuity on a finite point field containing each remaining geometric point identifies its value there. Galois equivariance descends the regular function to $k$. The point-function criterion gives $\R(k)$.
\end{proof}

For a quadratic example, take $x^2=t$ and output $x+t$. The fibre polynomial is $B(Z)=(Z-t)^2-t$. Its square has degree four, so its values at the five conjugates of $2^{1/5}$ determine it and give cubic coefficient $-4t$. The need to exclude constant roots is visible in $(Z-1)(Z-t)$ and $(Z-3)(Z-t)$: their logarithmic derivatives in $t$ agree.

\begin{proposition}[Residue characteristic]\label{prop-recon-residueprime}
The hypotheses of Theorem~\ref{thm-recon-orbitcriterion} force the residue characteristic of $K$ to be $p$. The positive multiples of $v(p)$ are cofinal in the value groups of $K$ and $L$.
\end{proposition}
\begin{proof}
Otherwise $p$ is a unit in every valuation ring under consideration. Hensel's lemma makes every principal unit in every finite $E/L$ indefinitely $p$-divisible by taking the root congruent to one. Such a unit has zero rational Kummer class. Choose a proper finite $E/L$ using the anchor, and choose $b\in E\setminus L$. The value group of $L$ is cofinal in that of $E$ by its finite index and nontriviality. Hence some $t\in L^\times$ has $v(tb)>0$. Then $1+tb\in\mathcal D\subset L$, forcing $b\in L$, a contradiction. If multiples of $v(p)$ were not cofinal in $v(K^\times)$, the convex subgroup they generate would be proper. Coarsening by it gives a nontrivial henselian valuation in which $p$ is a unit. The same argument applies because the Kummer hypotheses are field-theoretic. Cofinality passes to $L$ since its value group modulo that of $K$ is torsion.
\end{proof}

Theorem~\ref{thm-recon-orbitcriterion} also applies to fields that are not algebraic over $\Q$. The following application starts with a finite extension of the complete local field $\Q_p$.
\begin{corollary}[Maximal abelian extensions of local fields]\label{cor-recon-cyclotomiclocal}
Let $F/\Q_p$ be finite, let $T/F$ be a Galois algebraic extension in $\overline F$ with $\chi_p(G_T)$ infinite, and put $B=F^{\rm ab}T$, where $F^{\rm ab}$ is the maximal abelian extension. Every finite extension of every intermediate field $F\subset C\subset B$ satisfies $\R$. In particular this holds with $B=F^{\rm ab}$ and with $B$ the compositum of $F^{\rm ab}$ and the maximal tame extension of $F$. The fields $F^{\rm ab}$ and $\Q_p(\mu_\infty)$ are uncountable and are not sub-$q$-adic for any prime $q$.
\end{corollary}
\begin{proof}
Take $K=L=B$, $a=p$ and $\mathcal D=\mu_\infty\subset F^{\rm ab}$. All these upper fields are henselian. The group $\Gal(B/F)$ embeds in $\Gal(F^{\rm ab}/F)\times\Gal(T/F)$. Choose $g\in G_T$ with $\chi_p(g)$ of infinite order, using the finite torsion subgroup of $\Z_p^\times$. The image of $g$ in this product is central, since its second coordinate is one. Its cyclotomic character remains the same since $B$ contains the roots of unity.

For a finite $E/B$ and $b\in E^\times$, choose a finite extension $M/F$ containing $b$ and a primitive element of $E/B$, so $E\subset MB$. The restriction of $A=\Gal(MB/M)$ to $B$ identifies it with a finite-index subgroup of $\Gal(B/F)$. Thus $A$ contains a power $s$ of the central image just chosen with $\chi_p(s)\ne1$. Any continuous cocycle $c:A\to\Q_p(1)$ satisfies
\[
       (\chi_p(s)-1)c(u)=(\chi_p(u)-1)c(s)\qquad(u\in A),
\]
by evaluating $c(su)=c(us)$. It is a coboundary. Since $MB$ contains $\mu_{p^\infty}$, inflation--restriction makes the restriction from $H^1(G_M,\Q_p(1))$ to $H^1(G_{MB},\Q_p(1))$ injective.

If $\kappa_E(b)=0$, restrict further to $MB$ and use this injection to deduce $\kappa_M(b)=0$. Over a finite local field the rational Kummer kernel consists of the roots of unity, by the decomposition of $M^\times$ \cite[pp.~2, 4--5]{Snowden}. Conversely every root of unity lies in $E$ and has zero rational class. A relation $\kappa_E(b)=\alpha\kappa_E(p)$ holds over $M$ by the same injection. Applying the normalized valuation coordinate of local Kummer theory yields $v_M(b)=\alpha v_M(p)$, hence $\alpha\in\Q$. The valuation also shows that $p$ has nonzero class after restriction to $B$. Theorem~\ref{thm-recon-orbitcriterion} gives the assertion for all the indicated fields.

For $T=F$ the cyclotomic image is infinite. For the maximal tame extension it is still infinite: the ramification indices of $F(\mu_{p^n})/F$ have unbounded $p$-part, since $\Phi_{p^n}(1+X)$ is Eisenstein over $\Q_p$ and $[F:\Q_p]$ is fixed. The prime-to-$p$ tame inertia quotient leaves this entire $p$-part in the wild inertia image. Finally $\Q_p(\mu_\infty)\subset\Q_p^{\rm ab}$. Both it and $F^{\rm ab}$ contain the uncountable field $\Q_p$. In a finitely generated extension of $\Q_q$, the relative algebraic closure of $\Q_q$ is finite over $\Q_q$ and hence contains only finitely many roots of unity. An embedding of either field would place all its roots of unity in that finite extension, which is impossible.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the paper in November and December 2026. Separate instances of the same model proved the principal arithmetic theorems again from their statements before reading the proofs, proved Theorem~\ref{thm-recon-mixedintro} independently by the conjugate-orbit argument of Theorem~\ref{thm-recon-orbitcriterion}, checked the geometric argument, the field-faithfulness proof and the comparison with Grothendieck's manuscript, gave Lemma~\ref{lem-recon-finite-extension}, Proposition~\ref{prop-recon-central-obstruction} and Corollary~\ref{cor-recon-one-generator-negative} a separate targeted check, and read every proof against the cited sources. Three programs check finite instances: the probabilities of Proposition~\ref{prop-recon-separation}, the commutators of Lemma~\ref{lem-recon-two-commutator}, the powered translations of Proposition~\ref{prop-recon-powerseparation} and the example of Remark~\ref{rem-recon-nonclosed}; the Kummer and Artin--Schreier torsors in the proof of Theorem~\ref{thm-recon-fieldfaithful} over small finite fields; and the norm polynomials of the example after Theorem~\ref{thm-recon-orbitcriterion}. The proofs do not depend on them. Claude Opus~5.5 (Anthropic) at effort max read the whole paper, read the cited statements of Asayama, Asayama--Taguchi, Carlson--Haine--Wolf and Carlson--Stix at the source, and recomputed the probabilities of Proposition~\ref{prop-recon-separation}. The programs and records are in the \href{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench}{workbench}, indexed at \url{https://github.com/KokunoYumeto/mathematics-workbenches}. No human has checked this paper, and none of it is formalized. The text and computations are dedicated to the public domain under CC0~1.0.

\end{document}